\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=19mm,top=18mm,bottom=20mm,footskip=10mm]{geometry}
\usepackage[hidelinks,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={High-degree vertices and long cycles in 2-connected graphs},
	pdfsubject={The exact number of high-degree vertices forcing a long cycle},
	pdfkeywords={circumference, prescribed ends, 2-connected graph}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{claim}{Claim}[section]
\numberwithin{equation}{section}
\newcommand{\excep}{\mathcal{S}}
\newcommand{\indep}{\overline{K}}
\allowdisplaybreaks[3]
\usepackage{authblk}

\begin{document}
 
		\title{High-degree vertices and long cycles
		\thanks{Leilei Zhang's work was supported by the National Natural Science Foundation of China (Grant Nos. 12601664, 12571365), JSPS KAKENHI (Grant No.~25KF0036), the Hubei Provincial Natural Science Foundation of China (Grant No.~2025AFB309), the China Postdoctoral Science Foundation (Grant No.~2025M773113), and the Fundamental Research Funds for the Central Universities, Central China Normal University (Grant No.~CCNU24XJ026).}}
	
	\author[1, 2]{Leilei Zhang\footnote{Email: \texttt{mathdzhang@163.com}}}
	
	\affil[1]{\footnotesize School of Mathematics and Statistics, Key Laboratory of Nonlinear Analysis \& Applications (Ministry of Education), Central China Normal University, Wuhan 430079, China}
	\affil[2]{\small Faculty of Environment and Information Sciences, Yokohama National University, Yokohama, Japan}
	
	\maketitle
	\date{}
	
	\vspace{-2.71828em}
	\begin{abstract}
		For $n\ge 2k$, let $T(n,k)$ be the least number of vertices of degree at
		least $k$ that forces a cycle of length at least $2k$ in a $2$-connected
		graph of order $n$. We determine $T(n,k)$ for every $k\ge2$ and $n\ge2k$.
		For $k\ge4$, the value is $2k-1$ precisely when $2k\le n\le3k-2$.
		For fixed odd $k\ge5$ we have $T(n,k)=n/2+O_k(1)$, whereas for fixed
		even $k\ge6$ we have $T(n,k)=(k-1)n/(2k-1)+O_k(1)$.
		We also solve the corresponding problem for paths with prescribed ends.
		For each even $k\ge10$ there is exactly one order at which the optimal
		path construction falls short by one high-degree vertex.
	\end{abstract}
	
	\noindent\textbf{Keywords.} Long cycle, degree condition, path with prescribed ends.\\
	\textbf{2020 Mathematics Subject Classification.} 05C38, 05C35, 05C40.
	
	\section{Introduction}
	\subsection{The problem and earlier results}
	All graphs are finite and simple. We follow Bondy and Murty~\cite{BM}
	for standard terminology. The length of a path or cycle is its
	number of edges. Let $G$ be a $2$-connected graph of order $n$ and let
	$c(G)$ be its circumference, that is, the length of a longest cycle.
	Dirac~\cite{Dirac} proved that $c(G)\ge\min\{n,2\delta(G)\}$, where
	$\delta(G)$ is the minimum degree of $G$. Bondy~\cite{Bondy} showed that
	$c(G)\ge\min\{n,2k\}$ still holds if one vertex has degree less than $k$ and
	all others have degree at least $k$. How many vertices of degree less
	than $k$ can we allow?
	
	We call a vertex \emph{high} if it has degree at least $k$, and denote
	the number of high vertices by $h_k(G)$. For integers $k\ge2$ and
	$n\ge2k$, let $T(n,k)$ be the least nonnegative integer $j$ such that
	every $2$-connected graph $G$ of order $n$ satisfies
	\[
	h_k(G)\ge j\ \Longrightarrow\ c(G)\ge2k.
	\]
	For $k\ge3$, this is one more than the maximum of $h_k(G)$ over all
	such graphs with $c(G)\le2k-1$.
	
	In 1975 Woodall~\cite{Woodall} conjectured that one can allow
	$\lfloor n/2\rfloor-k$ vertices of degree less than $k$.
	Equivalently, $T(n,k)\le\lceil n/2\rceil+k$.
	The conjecture also appears as Problem~7 in Appendix~IV of
	Bondy and Murty~\cite{BM}. In 1985 H\"aggkvist and Jackson~\cite{HJ}
	proved that either of the following conditions implies $c(G)\ge2k$.
	\[
	\begin{array}{ll}
		2k\le n\le3k-2 &\text{and }\ h_k(G)\ge2k,\\
		n\ge3k-2 &\text{and }\ h_k(G)\ge n-(k-1)/2.
	\end{array}
	\]
	Under Woodall's degree condition, H.~Li~\cite{Li02} proved that
	$c(G)\ge2k-13$. He reported a proof of the conjecture for $k\ge683$
	in~\cite{Li01}, also recorded in~\cite[Theorem~4.13]{Li13}.
	H\"aggkvist and Li~\cite{HL} proved it for $3$-connected graphs when $k\ge25$.
	
	In 2021 B.~Li and Ning~\cite{LN} proved Woodall's conjecture in full.
	Their key result extends a theorem of Erd\H{o}s and Gallai~\cite{EG}.
	For distinct vertices $x,y$ of a $2$-connected graph of order $N$, it
	suffices that at least $(N-1)/2$ vertices other than $x,y$ have degree
	at least $k$ to ensure an $x,y$-path of length at least $k$.
	They also showed that if $C$ is a longest cycle and more than half the
	vertices of some component of $G-V(C)$ are high, then $|C|\ge2k$.
	To see why this suffices, suppose that
	$2h_k(G)-n\ge2k$ and $|C|<2k$. Then
	$2(h_k(G)-|C|)>n-|C|$.
	Thus more than half the vertices outside $C$ are high, and the same
	holds in at least one component.
	
	H\"aggkvist and Jackson~\cite{HJ} had proposed a stronger bound.
	Recently He, Li and Yang~\cite[Theorem~1.1]{HLY} proved their conjecture
	that
	\begin{equation}\label{known}
		T(n,k)\le\max\left\{2k-1,\left\lceil\frac{n+k+2}{2}\right\rceil\right\}.
	\end{equation}
	Two constructions of H\"aggkvist and Jackson~\cite{HJ,LN,HLY} explain
	the two terms in \eqref{known}. We describe them since both occur in
	our lower bound.
	
	First, for $k\ge3$, fix an edge $xy$ of $K_{2k-2}$ and add $n-2k+2$
	vertices with neighbourhood $\{x,y\}$. This $2$-connected graph has
	$2k-2$ high vertices and circumference $2k-1$. Consequently
	\eqref{known} determines $T(n,k)$ for $2k\le n\le3k-4$.
	
	Second, let $k=2s+1\ge5$ and fix an edge $xy$ of $K_{k+1}$.
	Take $t\ge2$ disjoint copies of a clique of order $s$ joined to an
	independent set of order $s$. In each copy join the clique to both
	$x$ and $y$. The resulting $2$-connected graph has circumference
	$2k-1$ and
	\[
	n=k+1+t(k-1),\qquad h_k(G)=k+1+ts=(n+k+1)/2.
	\]
	Hence $T(n,k)=(n+k+3)/2$ at these orders. As B.~Li and Ning~\cite{LN}
	observed, this example also disproves the conjecture of
	H.~Li~\cite[Conjecture~4.14]{Li13} that $(n+k)/2$ high vertices suffice.
	For $n\ge3k-4$, \eqref{known} shows that one more suffices.
	
	A related question asks how many high vertices lie on one cycle.
	Shi~\cite{Shi} proved that some cycle contains every vertex of degree
	at least $n/2$. Veldman~\cite{Veldman} proved that some cycle misses at
	most $\max\{0,n-2k\}$ high vertices. He also showed that if $n\le3k-2$,
	then some cycle contains all high vertices or has length at least $2k$.
	Li, Li and Yang~\cite{LLY} obtained another extension. If every three
	pairwise nonadjacent vertices in a nonempty set $S$ have degree sum
	at least $n+2$, then $c(G)\ge\min\{|S|,2\min_{v\in S}d_G(v)\}$.
	Taking $S$ to be the high vertices and using $3k\ge n+2$ recovers
	the first result of H\"aggkvist and Jackson above. Under Bondy's
	condition $h_k(G)\ge n-1$, Ning and Yuan~\cite{NY} described the
	possible structure of a nonhamiltonian graph with $c(G)\le2k+1$.
	
	\subsection{The main result}
	The second construction shows that for each odd $k\ge5$ the
	coefficient $1/2$ in \eqref{known} is best possible.
	For even $k$ the coefficient can be reduced. We determine the
	threshold at every order, including the orders between successive
	examples of equality. Unless stated otherwise, $m=k-1$, $M=2k-1$ and
	$\mathbf1_A$ equals $1$ if $A$ holds and $0$ otherwise.
	
	\begin{thm}\label{main}
		Let $k\ge2$ and $n\ge2k$ be integers. Then $T(n,k)$ has the following values.
		\smallskip
		
		\noindent\textup{(i)} For $2\le k\le5$,
		\[
		\begin{array}{c|cccc}
			k &2&3&4&5\\ \hline
			T(n,k)&0&5&6+\lfloor(n-5)/3\rfloor&7+2\lfloor(n-6)/4\rfloor .
		\end{array}
		\]
		\noindent\textup{(ii)} For $k=2s+1\ge7$, let $n=k+1+tm+r$,
		where $0\le r<m$. Then
		\begin{equation}\label{O:target}
			T(n,k)=\max\{M,\ k+2+ts+\mathbf1_{\{r\ge s+1\}}\}.
		\end{equation}
		
		\noindent\textup{(iii)} For $k=2s\ge6$, let $a=s-1$ and
		$\varepsilon=\mathbf1_{\{s=3\}}$. Let
		\[
		n=k+1+tM+bm+v,\qquad 0\le bm+v<M,\qquad 0\le v<m .
		\]
		Then $b=0,1,2$, with $v=0$ when $b=2$. Define
		\begin{equation}\label{E:correction}
			\begin{aligned}
				C(t,b,v)=\max\big\{&0,\ (v-s)\mathbf1_{\{t+v\ge m\}},
				\ \mathbf1_{\{b=1,\,v\ge a+\varepsilon\}},\\
				&\mathbf1_{\{b=0,\,t\ge1,\,v\ge s+2\}},
				\ \mathbf1_{\{b=0,\,t=1,\,v=s+1\}}\big\}.
			\end{aligned}
		\end{equation}
		Then
		\begin{equation}\label{E:target}
			T(n,k)=\max\{M,\ k+2+tm+ba+C(t,b,v)\}.
		\end{equation}
	\end{thm}
	
	For $k=6,8$, let $r=bm+v$. Part~(iii) takes the form
	$T(n,k)=\max\{M,k+2+tm+A_r\}$, where the two rows below list $A_r$.
	\[
	\begin{array}{c|rrrrrrrrrrrrrrr}
		k\backslash r&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14\\\hline
		6&0&0&0&0&1&2&2&2&3&3&4\\
		8&0&0&0&0&0&1&2&3&3&3&4&4&4&5&6
	\end{array}
	\]
	For $t\ge1$ the rows follow by substituting $s=3,4$ in
	\eqref{E:correction}. For $t=0$ we have $r\ge m$, and any difference
	between $A_r$ and $ba+C(t,b,v)$ disappears on taking the maximum with $M$.
	
	To see why paths with prescribed ends arise, fix an edge $xy$ of
	$K_{k+1}$ and attach a graph at $x,y$. Since the clique contains
	an $x,y$-path of length $k$, a path of length at least $k$ between
	the same ends in the attached graph would produce a cycle of length
	at least $2k$. We must therefore count high vertices subject to an
	upper bound on the length of an $x,y$-path. Section~\ref{sec:lemmas}
	develops the required bounds. For $k\ge4$, comparing the best such
	construction with the first example above suffices at every order
	except $n=3k+k/2+1$ for even $k\ge10$. There a clique of order
	$k+2$ allows one more high vertex, as shown in Corollary~\ref{E:bridge}.
	
	In Section~\ref{sec:proof} we mark the high vertices of a smallest
	counterexample. If a pair of vertices separates two marks, we choose
	such a pair for which the longest path between its ends is as short
	as possible. We then apply the path bounds to components outside this
	path. If no such pair exists, we study how the components outside a
	longest cycle meet the cycle. For each marked component we weight each pair of its neighbours
	on the cycle by the length of a longest path through the component
	between them. We use minimum spanning trees to compare these
	lengths with the arcs of the cycle. When two components have common
	neighbours, we construct their trees together.
	Section~\ref{discussion} compares the two extremal problems and
	determines the first orders at which the recurrences in
	Corollaries~\ref{O:cor:period} and~\ref{E:cutoff} hold from then on.
	
	\section{Lemmas on paths and attachments}\label{sec:lemmas}
	\subsection{A weighted bound for prescribed ends}\label{W:app:path}
	For distinct vertices $x,y$ in a $2$-connected graph, suppose that
	among the other vertices we choose $h\ge1$ of degree at least $K$ and
	leave $\ell$ unchosen. He, Li and Yang~\cite[Lemma~2.1]{HLY} proved
	that there is an $x,y$-path of length at least
	$K-\max\{0,\ell-h+1\}$. We shall need to know when the last unit
	can be saved. Corollary~\ref{W:global} identifies the equality
	cases that prevent this improvement. We also count vertices of degree $K-1$.
	
	A \emph{piece} is a $2$-connected graph $F$ with distinct terminals
	$x,y$. Its interior $D=F-\{x,y\}$ need not be connected.
	An $x,y$-path, or \emph{terminal path}, has ends $x,y$.
	Let $b_F(x,y)$ be the maximum length of such a path. Adding $xy$ changes
	neither this length nor the degrees in $D$, so we assume $xy\in E(F)$.
	If a pair separates a $2$-connected graph, each component with
	the pair and its edge forms a piece \cite[Lemma~3.2(iv)]{LN}.
	We often identify a graph with its vertex set. For $U\subseteq V(G)$,
	$N(U)$ is the set of vertices outside $U$ adjacent to a vertex in $U$.
	For a vertex $v$, let $N_A(v)=N(v)\cap A$, $d_A(v)=|N_A(v)|$ and
	$N[v]=N(v)\cup\{v\}$. Two vertices \emph{see} each other if they are adjacent.
	For a subgraph $J$, $|J|$ denotes its order. In particular, $|C|$
	is also the length of a cycle $C$.
	
	At threshold $K$ designate $h$ internal vertices of degree at
	least $K$ as marks, $w$ others of degree at least $K-1$ as
	medium, and the remainder as low. A set is marked if it contains
	a mark. For $U\subseteq D$ let $h,w$ count only marks and medium
	vertices in $U$. Define the deficit $\Delta$ and weights $P_K,Q_K$ by
	\[
	\Delta=|U|-2h,\quad P_K=(K-2)\Delta-2(h+w),\quad Q_K=(K-1)\Delta-h-w.
	\]
	Thus $P_K=2Q_K-K\Delta$. A mark, a medium vertex and a low
	vertex contribute $-K,K-4,K-2$ to $P_K$, respectively. We omit
	$U$ when clear.
	
	\begin{thm}\label{W:ao-thm:path}
		Suppose $D$ is nonempty and connected, $K\ge3$, $b_F(x,y)\le K-1-p$,
		where $p\ge0$ is an integer and $h>0$ if $p>0$. Let $R=K-p$ and $d=\Delta-p$.
		Then
		\begin{equation}\label{W:ao-eq:weighted}
			d\ge0,\qquad 2(h+w)\le(R-2)d+R.
		\end{equation}
		If $p,w>0$, then $d\ge2w$ and one may replace $d$ on the
		right by $d+1-2w$. If $d>0$, then $h+w\le(R-1)d$ and $Q_K\ge pK$.
		If $d=0$, we have a \emph{split}
		\[
		|D|=K-1,\qquad R=2h+1,\qquad h\ge2,\qquad
		D=K_h\vee\indep_{h+p},
		\]
		where $\vee$ denotes the join. The marks form the clique,
		both ends see just the clique inside, and $w=0$. Thus
		$b_F(x,y)=2h$ and $Q_K=p(K-1)-h$. We denote this piece by $\excep_K$ when $p=0$. At $p=0$ and even $K\ge6$, equality in
		\eqref{W:ao-eq:weighted} is attained for every integer $\Delta\ge1$.
	\end{thm}
	\begin{proof}
		Let $b=b_F(x,y)$. We use the bounds of Li and
		Ning~\cite[Theorem~1.1]{LN} and Fan~\cite{Fan}, respectively,
		\[
		2h>|D|\ \Longrightarrow\ b\ge K,\qquad
		b\ge \frac1{|D|}\sum_{v\in D}d_F(v).
		\]
		We prove \eqref{W:ao-eq:weighted} and the split description
		by induction on $K$. When $b=2$, $D$ is a singleton. When $b=3$,
		$D$ is an edge or a star \cite[proof of Theorem~1.1, Claim~2]{LN}.
		If the star has at least two leaves, each leaf sees a terminal
		by $2$-connectivity. Two leaves seeing different terminals
		would yield length four. Hence each leaf has degree two.
		For $K=3,4$ these facts exclude $p>0$. For $K=3$ we have
		$h=0,w\le1$. For $K=4$ either $h=0$, or the centre is the
		only mark and $w=0$. In each case $d\ge1$ and
		\eqref{W:ao-eq:weighted} follows.
		
		Let $K\ge5$. At $p=0$, the first bound yields $\Delta\ge0$.
		Assume for the moment that
		$P_K\ge-K$, equivalently $Q_K\ge K(\Delta-1)/2$.
		If $\Delta=0$, the degree of a mark and the inequality $P_K\ge-K$ imply
		$K-1\le |D|=2h\le K$. At order $K-1$ all marks are universal.
		An edge from a terminal to a nonmark or between nonmarks
		yields length $2h+1$ by alternating through the marks, with
		the extra nonmark at an end or in one gap. Thus the nonmarks
		are independent, each of degree $h<K-1$, as required.
		At order $K=2h$ each mark misses at most one vertex. If $x$
		sees no mark, all marks see $y$ and every nonmark. Starting
		with an internal neighbour of $x$ and alternating through
		all $h$ marks yields length $2h+1$. The same holds at $y$.
		Otherwise order the marks $v_1,\ldots,v_h$ with $xv_1,yv_h\in E(F)$,
		possible since each mark sees a terminal and $h\ge3$.
		Let $A$ be the internal nonmarks and $A_i=A\cap N(v_i)\cap N(v_{i+1})$.
		We apply Hall's theorem~\cite{BM}. Since $|A_i|\ge h-2$,
		Hall's condition holds for each proper
		subfamily. Indeed, a proper subfamily has at most $h-2$ members. The condition
		fails for the whole family only if all $A_i$
		are the same $(h-2)$-set. In this case successive marks
		alternately miss the same two nonmarks and see both terminals.
		Since $h\ge3$, two marks miss the same vertex. Placing them
		together makes one $|A_i|=h-1$, so Hall's condition holds.
		Distinct representatives in the $h-1$ gaps yield a path of
		length $2h=K$, a contradiction.
		
		For $p>0$ a mark excludes a singleton, so $R\ge4$.
		We reduce to threshold $R$ by the contractions in
		\cite[Lemma~2.1]{HLY}. Let $F_i,D_i$ be the graph and its
		interior after $i$ steps. For $i<p$, Fan's bound yields
		$\min_{v\in D_i}d_{F_i}(v)\le b_{F_i}(x,y)\le R-1<K-1-i$,
		so a minimizer is low, since remaining marks and medium vertices
		have degree at least $K-1-i$. Let $v$ be this minimizer. We need the contraction
		in~\cite[Lemma~2.1]{HLY} to keep the interior connected, so we
		choose its other end in $D_i$. If $F_i-v$ is $2$-connected, any
		internal neighbour works. Such a neighbour exists since $D_i$ is
		connected and still contains a mark distinct from $v$. Otherwise,
		choose an end-block of $F_i-v$ not containing the edge $xy$.
		Neither terminal is in this block outside its cut vertex $z$.
		Since $F_i-z$ is connected, $v$ has a neighbour in the block
		other than $z$. Contract this edge, keeping the neighbour's
		designation. The contraction preserves $2$-connectivity by the cited
		argument and preserves interior connectivity since its ends are
		internal. Each remaining vertex loses at most one neighbour, and
		each new terminal path lifts to an old one of at least the same length. At threshold $R$,
		$(|D_p|,\Delta_p,h_p,w_p)=(|D|-p,d,h,w)$, so induction gives
		\eqref{W:ao-eq:weighted}. For $d=0$, $|D_p|=R-1$ gives
		$|D|=K-1$ and $R=2h+1$. All marks are universal. The same
		alternating paths exclude any edge between nonmarks or from
		a nonmark to a terminal, since $2h+1=R$.
		
		It remains to prove $P=P_K\ge-K$ at $p=0$ for $K\ge5$.
		We use one induction estimate throughout. Let $U$ be a connected
		interior with designations valid at $3\le j\le K$, terminal length
		at most $j-1-p$, and a mark if $p>0$. Whenever $j-p<K$,
		substitution of $\Delta(U)=p+d$ in $P_K(U)$ and application of
		\eqref{W:ao-eq:weighted} at $j$ yield the following estimate.
		For $d=0$ the split saves one, since $2(h+w)=j-p-1$.
		\begin{equation}\label{W:induct}
			P(U)\ge (K-2)p-(j-p)+(K-j+p)d+\mathbf1_{\{d=0\}} .
		\end{equation}
		The last two terms sum to at least one. Hence $P(U)\ge1-j$
		for $p=0$, and $P(U)\ge(p-1)(K-1)$ for $p\ge1$. At $p=2$
		equality in the latter requires $j=K$ and a split.
		
		Among counterexamples choose one with fewest vertices, then
		fewest edges, then lexicographically largest nonincreasing
		degree sequence. Mark all eligible vertices and count all other
		vertices of degree $K-1$ as medium. These choices can only
		decrease $P$. A negative value requires a mark,
		so $|D|\ge K-1$. If $N(x)\cap D=\{v\}$, each component $C$
		of $D-v$ forms a piece at $v,y$. Since prepending $xv$ adds
		one edge, \eqref{W:induct} at $j=K,p=1$ yields $P(C)\ge0$
		if $C$ is marked. Otherwise each term is nonnegative.
		Hence $P(D)=P(v)+\sum_C P(C)\ge-K$, a contradiction.
		By symmetry both terminals have at least two internal neighbours.
		
		We next bound $P(D)$ in two cases where deletion leaves a
		cut vertex. For $e=0$ delete $x$ and let $r=x$. For $e=1$
		delete $x$ and a neighbour $z\in D$, and let $r=z$.
		In the latter case we will know that $F-x$ is $2$-connected and
		that all internal neighbours of
		either terminal are marks of degree $K$. Assume that the
		remaining graph is connected and has a cut vertex, that $y$
		is not a cut vertex, and that the unique block $B$ containing
		$y$ has at least three vertices. Let $v_1,\ldots,v_t$ be the
		cut vertices in $B$. For each $i$ let $S_i$ be the union of
		the components outside $B$ attached at $v_i$, and let
		$q_i=b_B(v_i,y)\ge2$.
		Each component of $S_i$ forms a piece at $r,v_i$ with threshold
		$j=K-e$. Its terminal length is at most $j-1-q_i$ by extending
		to $y$ in $B$ and prepending $xz$ if $e=1$. In the
		second application we will know that $K\ge6$, that $z$ sees
		$y$ and all $v_i$, that each $v_i$ is marked, and that every
		component contains a low vertex adjacent to $z,v_i$.
		
		For $|S_i|=1,2$ we have $P(S_i)=(K-2)|S_i|$ by degree
		(in the second application use $K\ge6$). For $|S_i|\ge3$,
		\[
		P(S_i)\ge K-1,\qquad P(S_i)\ge 2K-2\quad(q_i\ge3).
		\]
		For marked components use \eqref{W:induct} with $p=\min\{3,q_i\}$.
		If there are no marks, three low vertices suffice. A medium
		vertex requires $|S_i|\ge K-2$, since it sees at most $r,v_i$
		outside its component (for $e=1$ it misses $x$).
		Hence $P(S_i)\ge(K-2)(K-4)$.
		This suffices for $K\ge6$ in the first bound and $K\ge7$
		in the second.
		For $K=5$ and also for $K=6,q_i\ge3$, the terminal length
		is at most two in each component, forcing singletons.
		
		If $q_i=2$, every vertex of $B-\{v_i,y\}$ lies on a
		$v_i,y$-path in $B$, so its only neighbours in $B$ are $v_i,y$.
		For $e=0$ each such mark needs at least $K-3$ neighbours
		in its attached set. This set has weight at least $K$.
		Indeed two low vertices suffice, and the only possibility
		for weight $K-1$ above is a single split at $p=2$, with
		just $(K-3)/2$ neighbours at each end. Each such mark
		together with its set therefore has nonnegative weight,
		leaving only $P(v_i)\ge-K$ to account for.
		
		For $e=1$ all vertices of $B-\{v_i,y\}$ see $y$, so they are
		marks. Each needs at least $K-4\ge2$ neighbours in its attached
		set. Two low vertices contribute $2K-4\ge K+2$. If a medium
		vertex occurs in an unmarked set, $(K-2)(K-4)\ge K+2$.
		For a marked component, a low vertex seeing both ends excludes
		a split. Thus \eqref{W:induct} at $j=K-1,p=2$ yields
		$K-1+3d\ge K+2$. Each mark with its set therefore contributes
		at least two. Since $P(v_i)+P(S_i)\ge-2$ and $P(z)=-K$,
		this again proves $P(D)\ge-K$.
		
		Let all $q_i\ge3$. At $e=0$, or if a singleton set occurs,
		adjoin to $B$ a terminal seeing $y$ and all $v_i$.
		The new piece with second end $y$ has connected interior and
		maximum length $K-2-e$ or less by lifting its first edge through
		$S_i$. Use threshold $K-1-e$. Each $v_i$ loses at most
		$|S_i|+e$ neighbours. Keep its status if $|S_i|=1$, lower
		it by one level if $|S_i|=2$, and count it as low otherwise.
		This increases its weight by at most $0,2K-4,2K-2$, respectively.
		The bounds on $P(S_i)$ cover these increases. By \eqref{W:induct}
		the new interior has weight at least $2-K+e$. When $e=1$,
		including a singleton and $z$ adds $K-2-K=-2$,
		so $P(D)\ge-K$ in both cases.
		In the remaining case $e=1$ use terminals $v_1,y$ in $B$.
		Since $q_1\le K-4$ by the three-edge prefix through $S_1$,
		each component at this pair has nonnegative weight at threshold
		$K-2$ by \eqref{W:induct} with $p=1$ or directly if unmarked.
		Here count all $v_i$ for $i>1$ as low, losing at most two
		per doubleton after including $S_i$. Since $z$ sees both
		terminals, every $v_i$ and a distinct low vertex at each,
		$2t+2\le K$ for $t$ cut vertices by $d(z)=K$.
		Thus $P(D)\ge-2K+2K-4-2(t-1)\ge-K$.
		
		We first apply this argument to $F-x$. Since $D$ is connected
		and $y$ has at least two internal neighbours, $y$ is not a cut
		vertex and its block has order at least three. A cut vertex
		would therefore imply $P(D)\ge-K$ by the case $e=0$.
		By symmetry both $F-x$ and $F-y$ are $2$-connected.
		If $v$ were a cut vertex of $D$, each component of $D-v$
		would then see both terminals. At $v,y$ in $F-x$ its paths
		extend by at least two edges through another component.
		Thus \eqref{W:induct} at $j=K-1,p=1$ yields nonnegative
		weight for each marked component. This would leave only
		$P(v)\ge-K$, so $D$ is $2$-connected.
		
		If $a\in N(x)\cap D$ is unmarked, use terminals $a,y$ in
		$F-x$. Since $D-a$ is connected and $xa$ adds one edge,
		\eqref{W:induct} at $j=K-1$ yields
		$P(D)=P(a)+P(D-a)\ge(K-4)+(2-K)=-2$.
		Thus $v\in (N(x)\cup N(y))\cap D$ implies $v$ is marked
		and $d(v)=K$. Indeed, if $v$ sees $x$ and has larger degree,
		deleting $xv$ leaves $x$ with two neighbours in the $2$-connected
		graph $F-x$ and preserves every designation.
		
		\begin{claim}\label{W:ao-cl:simp}
			Every low vertex is simplicial, that is, its neighbourhood
			is a clique.
		\end{claim}
		\begin{proof}
			Let $a$ be nonsimplicial and low. We use the reductions of
			\cite[proof of Theorem 1.1, Claim 3]{LN}. Protect all marks and
			medium vertices. The argument uses only that protected vertices
			have degree greater than $d(a)$ and that we keep the terminals
			without protecting their degrees.
			
			If $d(a)=2$, replace $a$ by an edge between its nonadjacent
			neighbours. This preserves their degrees and $2$-connectivity,
			and every terminal path lifts. For $d(a)\ge3$ we either delete
			an edge $av$ to an unprotected neighbour, or replace each
			$au$ with $u\in N(a)\setminus N[v]$ by $vu$.
			By \cite[Lemma~3.1]{LN} this transfer cannot increase the
			maximum terminal length. When $N[a],N[v]$ are incomparable,
			it strictly increases the nonincreasing degree sequence.
			
			If $F-a$ is $2$-connected, delete $av$ for any unprotected
			neighbour $v$. If all are protected, choose $v$ missing another
			neighbour of $a$ and transfer to $v$. The closed neighbourhoods
			are incomparable since $d(v)>d(a)$. In either case $F-a$
			remains a $2$-connected subgraph.
			
			If $F-a$ has a cut vertex, each end-block contains a non-cut
			neighbour of $a$ by $2$-connectivity of $F$. If an end-block
			is not contained in $N(a)$, choose such a neighbour $v$ next
			to a missed vertex. To find $v$, follow a path within the block
			to a missed vertex, avoiding the cut vertex until possibly the
			last step. Since $a$ also sees another end-block, the closed
			neighbourhoods are incomparable. Transfer to $v$. It now sees
			a non-cut vertex of every other end-block. In either transfer remove $a$ if pendant.
			For an end-block $B\subseteq N(a)$ of order at least three, delete
			$av$ at a non-cut vertex of $B$, since $d(v)\le |B|<d(a)$.
			The remaining non-cut neighbour of $a$ in $B$ and those in
			all other end-blocks ensure $2$-connectivity. In both transfer
			cases $v$ gains at least one neighbour before any pendant
			deletion. These connectivity statements follow from
			\cite[Lemma~3.2]{LN}.
			
			It remains that all end-blocks of $F-a$ are edges in
			$N(a)$. In the block-cut tree remove the leaf blocks and
			choose a remaining leaf $v$ with the fewest removed leaves,
			say $t$. If $F-a$ is a star then $a$ is universal, excluded by
			$d(a)<K$ and the presence of a mark. Thus there is another
			such leaf. Delete $av$ if $v$ is unprotected.
			Otherwise each of the $t$ original leaves at $v$ has neighbours
			$a,v$ only. None is a terminal since $xy$ is present and $v$
			is protected. Transfer to $v$. The closed neighbourhoods are
			incomparable by degree and the presence of a distant end-block.
			Deleting $a$ and these $t$ leaves now leaves a $2$-connected
			graph \cite[proof of Theorem~1.1, Claim~3, Subcase~B.2]{LN}.
			If $a,v$ have another common neighbour, restore $a$ and then
			the leaves. Each restored vertex has two neighbours already
			present. Otherwise take another leaf of the pruned tree.
			It and its at least $t$ original leaves saw $a$ and missed $v$.
			Thus $v$ gains at least $t+1$ edges, covering the entire loss.
			
			Only low vertices are lost, and protected degrees do not decrease.
			Since $a$ misses the terminals and $D$ is $2$-connected, deleting
			an edge at $a$ or removing $a$ preserves interior connectivity.
			Any further deleted leaves meet the remaining interior only at $v$.
			The new graph still violates the bound on $P$. It has fewer
			vertices or fewer edges, or its degree sequence is larger.
			Each possibility contradicts our choice.
		\end{proof}
		
		For every low $a$ and $t\in\{x,y\}$ we have $|N(a)\cap N(t)|\ge2$.
		Otherwise by symmetry choose $z\in N(x)\cap D$ with
		$N(a)\cap N(x)\subseteq\{z\}$. Since $a$ is simplicial,
		deleting it from $F-x$ preserves $2$-connectivity and deleting
		it from $D-z$ preserves connectivity. Thus $F'=F-\{x,a\}$
		is a piece at $z,y$ with connected interior. No internal
		vertex sees both $a,x$, so each loses at most one neighbour.
		Prepending $xz$ yields $b_{F'}(z,y)\le K-2$. By \eqref{W:induct},
		$P(D)\ge2-K+P(z)+P(a)=-K$.
		
		We now apply the block estimate with $e=1$. Choose
		$z\in N(x)\cap D$ with a low neighbour $a$.
		In $F-\{x,z\}$, the vertex $y$ is not a cut vertex since
		$D-z$ is connected. If this graph is $2$-connected, use ends
		$a,y$. Simpliciality of $a$ ensures that the interior is
		connected. Since $xza$ adds two edges, \eqref{W:induct}
		at $j=K-2$ yields $P(D)\ge3-K-K+(K-2)=1-K$.
		Thus the graph has a cut vertex.
		Every component attached at $v_i$ has terminal length at
		most $K-3$ at $z,v_i$ in $F-x$, since $xz$ and the path in
		$B$ add at least two edges. Fan's bound yields a vertex of
		degree at most $K-3$ there, hence at most $K-2$ in $F$.
		Its two common neighbours with $y$ must be $z,v_i$. Both
		are marked since they see $y$, and they are adjacent by
		simpliciality. Thus if $|B|\ge3$
		then $K\ge6$ by prepending three edges to a $v_i,y$-path,
		and the block calculation applies. Hence $B$ is an edge,
		and $y$ sees exactly two internal vertices, including $z$.
		
		Because $b\le K-1$ and some degree is at least $K$, Fan's
		bound forces a low vertex. Apply the preceding conclusion
		at its two common neighbours with $x$, then interchange $x,y$.
		Thus for every low $a$,
		$N(x)\cap D=N(y)\cap D=\{u,v\}\subseteq N(a)$.
		Each component of $D-\{u,v\}$ has maximum $u,v$-length
		at most $K-3$, since we may add $xu,vy$. By Fan's bound
		it contains a low vertex. This vertex sees both $u,v$,
		excluding a split. Thus a marked component has weight at
		least $K$ by \eqref{W:induct} with $j=K,p=2$.
		If none is marked, $|D|\ge K-1$ implies
		$P(D-\{u,v\})\ge(K-3)(K-4)\ge K$ for $K\ge6$.
		For $K=5$ each component is a singleton and at least two
		contribute three each.
		Hence $P(D)\ge-2K+K=-K$, completing the induction.
		
		For $d\ge1$, $(R-2)d+R\le2(R-1)d$ implies
		$Q_K\ge (K-1)\Delta-(R-1)d=p(d+K-1)\ge pK$.
		When $p,w>0$, count all $h+w$ vertices as marks at threshold
		$K-1$ with shortening $p-1$. This keeps $R$ and replaces $d$
		by $d+1-2w$, which is positive since a split would require
		$|D|=K-2$ whereas an original mark needs $|D|\ge K-1$.
		
		For equality take $K=2a+2\ge6$. An \emph{arm} has interior
		$K_a\vee\indep_{a+1}$ with both terminals joined just to its
		clique inside. Its clique vertices have degree $K$ and its
		terminal length is $2a$. Keep $xy$, join $z$ to $x,y$ and
		place $\Delta+1$ disjoint arms at $z,y$. Then
		$d(z)=2+a(\Delta+1)\ge K$ and $b_F(x,y)=1+2a=K-1$.
		Each arm contributes one to the deficit and zero to $P_K$,
		while $z$ contributes $-1$ and $-K$, respectively.
	\end{proof}
	
	\begin{cor}\label{W:global}
		For a piece with $N$ interior vertices, let $h$ have degree at
		least $K\ge4$ and $w$ have degree $K-1$. Let $\Delta=N-2h$.
		\begin{enumerate}
			\item If $h>0$ and $\Delta\ge0$, then $b_F(x,y)\ge K-\Delta$,
			except when the interior is a split with $p=\Delta>0$ or,
			for $\Delta=0$, each component with its terminals is $\excep_K$.
			In both exceptions $b_F(x,y)=K-\Delta-1$.
			\item If $b_F(x,y)\le K-2$, then $2(K-1)h+Kw\le(K-2)N$.
			Equality holds at infinitely many orders for each even $K\ge6$.
		\end{enumerate}
	\end{cor}
	\begin{proof}
		Apply Theorem~\ref{W:ao-thm:path} separately at each component.
		For (1), if $b_F(x,y)\le K-1-\Delta$, each marked component
		has deficit at least $\Delta$, with equality only in a split.
		Every unmarked component has positive deficit. Since these
		deficits sum to $\Delta$, no unmarked component occurs. For
		$\Delta>0$ there is just one marked component, and for $\Delta=0$
		every component is a split. In each split a terminal path alternates
		between clique vertices and independent vertices to attain length
		$K-\Delta-1$.
		
		For (2) use local counts. If $h=0$, the deficit bound at
		$K-1$ implies $Kw\le KN/2\le(K-2)N$. If $h>0$ and $w=0$,
		\eqref{W:induct} at $j=K,p=1$ yields $P_K\ge0$.
		Otherwise $p=1$ and $d=N-2h-1\ge2w$, so
		$t=N-2(h+w)\ge1$. Since $t+(K-2)w\ge K-1$, the strengthened bound yields $2(h+w)\le(K-3)t+K-1\le(K-2)(t+w)$,
		which is equivalent to (2) after substituting $t=N-2(h+w)$. Any number of arms at the same pair
		attains equality.
	\end{proof}
	
	\subsection{Components and their attachments}\label{E:app:tools}
	We follow the attachment argument of He, Li and Yang~\cite{HLY}.
	Let $G$ be $2$-connected, $k\ge5$, $M=2k-1$. A \emph{contact} or \emph{attachment} of a set is an
	external neighbour. A \emph{passage} through the set has both
	ends outside and a nonempty interior entirely inside. A mark is a vertex
	designated for the degree count. All vertices in the set $H$ of
	marks have degree at least $k$, with no restriction on the others.
	We write $h(X)=|X\cap H|$, $\ell(X)=|X|-h(X)$, and use two choices
	of the weight
	\[
	F(X)=\Delta(X)-uh(X)=\ell(X)-\beta h(X),\quad
	u\in\{0,1/(k-1)\},\quad\beta=1+u .
	\]
	The first choice yields $\Delta$. We denote the second weight by
	$E$. We also use $P_k=(k-2)\Delta-2h$, without medium
	designations.
	
	For a connected interior with $h>0$ marks at threshold $K\le k$
	and $w$ medium vertices, let $b$ be its maximum terminal length
	and let $p=K-1-b\ge0$. In the case $d=\Delta-p\ge1$,
	Theorem~\ref{W:ao-thm:path} yields $h+w\le bd$. Since
	$1-ub\ge u(k-K+p)$, we have
	\begin{equation}\label{E:ao-normal}
		F=p+d-uh\ge p+(1-ub)d+uw\ge\beta p+u(k-K+w).
	\end{equation}
	In the split case $b=2h$ and $F=p-ub/2$.
	For $0\le e\le p$, \eqref{W:ao-eq:weighted} also gives
	\begin{equation}\label{E:wk:short}
		P_k\ge(k-2)e-(K-e)+\mathbf1_{\{e>0\}} .
	\end{equation}
	Indeed, use $e$ in place of $p$. The difference between
	the resulting bound and $(k-2)e-(K-e)$ is at least
	$(k-K+e)(\Delta-e)$. If $\Delta=e$, the split improves the
	bound by one.
	In particular the bounds at $e=1,2,3$ are at least
	$0,k-1,2k-2$, respectively.
	
	The next lemma combines the two-vertex count
	in \cite[Lemma~2.5]{HLY} and the three-vertex count needed
	below. For a path or cycle $C$, let $d_C(v)=|N(v)\cap V(C)|$.
	On an oriented cycle, $[a,b]$ denotes the arc from $a$ to $b$
	in the chosen direction, and $(a,b)$ omits its ends. We use
	the same notation on an oriented path. The predecessor and
	successor of $v$ are $v^-$ and $v^+$. A \emph{gap} between
	successive contacts is the arc or subpath between them. An
	offset of $i$ means a distance of $i$ edges from its first end.
	
	\begin{lem}\label{shift}
		Let $x_1,u_1,\ldots,x_d,u_d$ be distinct vertices in that
		cyclic order on $C$, where $d\ge2$. Let $S_i=[u_i,x_{i+1}]$
		with cyclic indices. For every pair $a,b$ take a passage
		$P_{ab}$ between $x_a,x_b$ internally disjoint from $C$.
		Form the path
		\[
		H_{ab}=u_a\,\overrightarrow C\, x_b P_{ab} x_a
		\,\overleftarrow C\,u_b .
		\]
		Suppose no cycle covers all of $H_{ab}$ even if we allow
		the omission of at most $d-2$ consecutive vertices within
		one $S_i$. Then
		\[
		\sum_{i=1}^d d_C(u_i)\le |C|+d(d-2).
		\]
		A run of $w$ consecutive vertices in one $S_i$ missed by
		all $u_j$ saves a further $\max(0,w-d+1)$.
	\end{lem}
	\begin{proof}
		Fix $i$ and list $S_i=(v_1,\ldots,v_m)$. Assign the ranks
		$1,\ldots,d$ to $u_i,u_{i-1},\ldots,u_{i+1}$ in this order.
		An edge $u_au_b$ would close $H_{ab}$, so the $u_a$ are
		independent. In particular $v_1=u_i$ contributes no incidence.
		For each remaining incidence consider the map
		\[
		(j,a)\longmapsto j+r_a\in[3,m+d]\quad(v_ju_a\in E(G)),
		\qquad r_a=\operatorname{rank}(u_a).
		\]
		Suppose two incidences have the same image, say $j+r_b=l+r_a$
		with $j<l$. Then $1\le l-j=r_b-r_a\le d-1$. By the order of
		the ranks, $S_i$ lies on the forward arc of $H_{ab}$. The cycle
		$u_a\overrightarrow H_{ab}v_j u_b\overleftarrow H_{ab}v_l u_a$
		omits only $v_{j+1},\ldots,v_{l-1}$, a contradiction.
		Hence there are at most $m+d-2$ incidences. A missed run
		$[j,j+w-1]$ excludes all images in $[j+d,j+w]$.
		Finally a position in $(x_i,u_i)$ sees at most $u_i$ among
		the chosen vertices, since an edge to $u_b$, $b\ne i$, would
		close $H_{ib}$ after extending it backwards from $u_i$.
		Since these open arcs and the $S_i$ partition $C$, summing
		the incidence bounds yields both assertions.
	\end{proof}
	
	For a connected set $D$ let $S=N(D)$ be its external neighbourhood,
	$s=|S|\ge2$. For distinct $x,y$ in $S$ let $b_D(x,y)$ be the maximum
	length of a path with ends $x,y$ and nonempty interior in $D$. We will
	have a circular order on $S$ in which, for any subsequence of at least
	two distinct vertices $x_1,\ldots,x_a$,
	\begin{equation}\label{E:ao-gaps}
		\sum_{i=1}^{a} b_D(x_i,x_{i+1})\le M,\qquad x_{a+1}=x_1 .
	\end{equation}
	Off a longest cycle of length at most $M$, compare each term
	with its arc. Off a longest path $P$ with prescribed ends in a
	graph of circumference at most $M$, path maximality and the
	circumference bound give, respectively,
	\[
	b_D(x_i,x_{i+1})\le d_P(x_i,x_{i+1})\ (i<a),\qquad
	b_D(x_a,x_1)\le M-d_P(x_1,x_a).
	\]
	For a tree $T$ with leaves $x_1,\ldots,x_a\in S$ in cyclic order
	and nonempty interior in $D$, deleting any edge splits the
	leaves into two nonempty sets. The cyclic list moves between
	these sets at least twice, so
	$2|E(T)|\le\sum_i d_T(x_i,x_{i+1})\le M$.
	Start with a longest $x,y$-passage and join each unused
	contact by a shortest path to the current tree through $D$.
	Each step adds at least one edge and keeps every contact a leaf.
	Consequently $b_D(x,y)+s-2\le |E(T)|\le k-1$.
	
	Suppose now that each such tree has at most $k-1-c$ edges,
	where $c\ge0$, and let
	$t=\max_{v\in D}|N(v)\cap S|$. Use the auxiliary graph of
	Li and Ning~\cite[proof of Theorem~2.1]{LN} in the form of
	\cite[proof of Lemma~2.2]{HLY}. For $t=1$ take one contact
	as terminal $x$ and merge the others into $y$. For $t\ge2$ take
	$N(x)\cap D=\{v\in D:|N(v)\cap S|=t\}$ and
	$N(y)\cap D=\{v\in D:|N(v)\cap S|\ge1\}$.
	Add $xy$. As proved there, this graph is $2$-connected and
	each mark has degree at least $K=k-\max(0,t-2)$.
	Let $b$ be the maximum terminal length there. For $t=1$ any
	terminal path of length at least two lifts to a passage with distinct ends in $S$.
	For $t\ge2$ choose the last contact first, then a different
	one at the first internal vertex. That vertex still has at least
	$t-2$ unused contacts, which we add as leaves. The tree bound
	now yields $b+\max(0,t-2)\le k-1-c$, so $b\le K-1-c$.
	
	\begin{lem}\label{O:tree:odd}
		Suppose $D$ contains a mark. The tree bound $k-1-c$ implies $\Delta(D)\ge c$.
		Equality requires $D=K_z\vee\indep_{z+c}$, where $z\ge2$, with the clique
		marked and all its vertices seeing the same $t\ge2$ attachments, the
		independent set seeing none, and $k=2z+t-1+c$.
		In particular, under~\eqref{E:ao-gaps}, $\Delta(D)\ge0$, with equality
		only when $t=|S|=2$ and $z=(k-1)/2$. Also $|S|\le k-2$ under
		\eqref{E:ao-gaps}.
	\end{lem}
	\begin{proof}
		Since $b\ge2$ and $b\le K-1-c$, we have $K\ge3$.
		Apply Theorem~\ref{W:ao-thm:path} in the auxiliary graph with $p=K-1-b\ge c$.
		It follows that $\Delta(D)\ge p\ge c$.
		Equality gives $p=c$ and the split, so $t\ne1$ since the two
		terminals would have disjoint neighbourhoods in $D$.
		Only clique vertices have contacts, $t$ each. If two contact
		sets differ, join the two clique vertices by an alternating path
		through all $z$ clique vertices and $z-1$ independent vertices.
		Attach all $t$ contacts of the first vertex and one further
		contact of the last vertex as leaves.
		The tree has $(2z-2)+t+1=k-c$ edges, a contradiction.
		Under~\eqref{E:ao-gaps} take $c=0$. If $\Delta(D)=0$ and $t\ge3$,
		the sum for all attachments is at least $2zt>4z+2t-3=M$.
		A marked singleton would form a star with at least $k$ edges.
		Hence $|D|\ge2$. If there were no two disjoint contact edges,
		all contact edges would share one end, a cut vertex since $s\ge2$.
		Joining two disjoint edges through $D$ proves
		$3\le\max_{x\ne y}b_D(x,y)\le k-s+1$.
	\end{proof}
	
	For $D\cap H\ne\varnothing$ and $u=1/(k-1)$ the same construction
	and \eqref{E:ao-normal}
	give $F(D)\ge\beta c$ unless a split occurs, in which case
	$F(D)=p-ub/2$ with $p\ge c$. Under \eqref{E:ao-gaps}, if $k$
	is even the split with $p=0$ is excluded by
	Lemma~\ref{O:tree:odd}. Thus under \eqref{E:ao-gaps},
	$E(D)\ge0$ for even $k$, also immediate when $D$ has no mark.
	
	To apply these bounds inside $D$, let $U\subseteq D$ be
	connected and meet $H$. Let $A=N(U)$
	and $r=|A|\ge3$. Assume every tree with leaves in $A$ and internal
	vertices in $U$ has at most $k-1$ edges. Initially $U=D$.
	Take $x,y\in A$ minimizing $b=b_U(x,y)$, and set $K=k-r+2, J=K-1-b\ge0$.
	The last inequality follows by extending the path to a tree.
	In $G[U\cup\{x,y\}]+xy$ let $B$ be the block containing $xy$,
	and let $I=V(B)\setminus\{x,y\}$. The block $B$ is $2$-connected as
	$xy$ is on a cycle. Each component $T$ of $U-I$ has a unique
	neighbour $v$ in $I$ and
	\begin{equation}\label{E:ao-branch}
		v\in N(T)\subseteq\{v\}\cup(A\setminus\{x,y\}).
	\end{equation}
	Indeed two contacts with the block would enlarge it, and connectivity
	of $U$ gives an internal contact. In particular $I$ and $U-T$ are
	connected, since a simple path in $U$ between remaining vertices
	cannot traverse a discarded component. Every $x,y$-path through $U$
	is in $B$.
	
	There is an $x,y$-path through $v$ in $B$, of length at least
	three if $|I|\ge2$. Indeed if the path is $xvy$, start from
	$v$ through a neighbour in $I$ and continue in $B-v$ to the
	first terminal, using the other edge at $v$. Thus the tree
	bound drops by at least $c=2+\mathbf1_{\{|I|\ge2\}}$ on $T$.
	Extend any tree through $T$ by this path, first joining $v$
	to the tree through $T$ if needed. For a marked $T$ the
	auxiliary terminals, Lemma~\ref{O:tree:odd} and
	\eqref{E:wk:short} now give
	\begin{align}
		\Delta(T)&\ge c,\qquad P_k(T)\ge(c-1)(k-1),\label{O:ao-cost3}\\
		F(T)&\ge2-u(k-3)/2>1 &&(|I|=1),\label{E:ao-cost2}\\
		F(T)&\ge3-u(k-4)/2\ge2+u &&(|I|\ge2).\label{E:ao-cost3}
	\end{align}
	
	\begin{lem}\label{E:ao-block}
		Let $J\ge1$, with $J\ge2$ if $u>0$ and $b\ge3$.
		At least one of the following holds.
		\begin{enumerate}
			\item $F(U)\ge\beta J$ and $\Delta(U)\ge J+1$.
			\item $b$ is even, $F(U)\ge J-ub/2$ and $\Delta(U)\ge J$.
			\item Some marked component $T$ of \eqref{E:ao-branch}
			satisfies $F(U)\ge F(T)-\beta$ and $\Delta(U)\ge\Delta(T)-1$.
		\end{enumerate}
		For $u>0$ the same choice satisfies
		\begin{equation}\label{E:wk:return}
			P_k(U)\ge
			\begin{cases}
				(k-2)J-(b+1) &\text{in (1) and (2)},\\
				P_k(T)-k+(k-2)\mathbf1_{\{|U-T|>1\}} &\text{in (3)}.
			\end{cases}
		\end{equation}
	\end{lem}
	\begin{proof}
		If $|I|=1$, then $b=2$. For a marked component $T$ outside
		$I$, every other component has nonnegative weights by
		\eqref{O:ao-cost3} and \eqref{E:ao-cost2}. The vertex of $I$
		contributes at least $-1,-\beta,-k$ to $\Delta,F,P_k$.
		If another component occurs it contributes at least $k-2$ to
		$P_k$. Thus (3) holds. If no component is marked,
		the vertex of $I$ is marked and has at least $k-r=J+1$
		neighbours in $U$. Hence $\Delta(U)\ge J$, $F(U)\ge J-u$
		and $P_k(U)\ge(k-2)J-2$, as required in (2).
		
		Suppose $|I|\ge2$. For $v\in I\cap H$ let $A_v$ be the union
		of its attached components. Let $\lambda_v=|A_v|$ if $A_v$ contains
		no mark and $\lambda_v=\infty$ otherwise. For $\lambda_v\ge d=\lceil2+u\rceil$,
		\eqref{O:ao-cost3}--\eqref{E:ao-cost3} or direct counting give
		\[
		\Delta(A_v)\ge2,\qquad F(A_v)\ge2+u,\qquad
		P_k(A_v)\ge2k-2\quad(u>0).
		\]
		Indeed, when $u>0$ three unmarked vertices contribute
		$3(k-2)\ge2k-2$ to $P_k$. Counting $v$ as unmarked instead
		of marked increases $\Delta,F,P_k$ by $2,2+u,2k-2$, respectively.
		The preceding inequalities cover these increases.
		
		If any $\lambda_v<d$, let $a$ be the largest such value.
		Otherwise suppose a component $T$ outside $I$ contains a mark.
		Every vertex of $I$ except its contact, together with the
		components attached there, contributes at least one to
		$\Delta,F$ and at least $k-2$ to $P_k$ when $u>0$.
		The contact itself contributes at least $-1,-\beta,-k$,
		so (3) holds. If all components are unmarked and every
		$\lambda_v\ge d$, let $a=\min_v\lambda_v$.
		Should $a>J$, a mark with its components contributes at least
		$J-u$ to $F$, $J$ to $\Delta$ and $(k-2)J-2$ to $P_k$.
		A second vertex contributes at least one to both $F,\Delta$,
		so $u(J+1)\le1$ implies (1).
		
		We may therefore assume $a\le J$. Retain in $I$ precisely
		the marks with $\lambda_v\le a$. Each discarded mark has
		$\lambda_v\ge d$. A retained mark loses at most $r-2+a$
		neighbours, hence has degree at least $K-a$ in $B$.
		Since one retained mark satisfies $\lambda_v=a$, the attached
		components of the retained marks contain at least $a$ unmarked
		vertices in total.
		Apply Theorem~\ref{W:ao-thm:path} at threshold $K-a$
		with parameter $J-a$. By \eqref{E:wk:short}, restoring these
		$a$ vertices yields
		$P_k(U)\ge(k-2)(J-a)-(b+1)+(k-2)a$.
		In the ordinary case $\Delta(U)\ge J-a+1+a=J+1$ and
		\eqref{E:ao-normal} yields
		$F(U)\ge\beta(J-a)+u(r-2+a)+a\ge\beta J$.
		In the split case $b$ is even and all $b/2\ge2$ retained
		marks have degree exactly $K-a$ in $B$. To reach degree $k$
		each must have all $r-2+a$ possible external neighbours, so
		$\lambda_v=a$. Restoring at least $2a$ vertices yields
		$\Delta(U)\ge J+a$ and $F(U)\ge J+a-ub/2$, which proves
		(2) at $a=0$ and (1) otherwise since $J+b/2\le k-1$.
	\end{proof}
	
	\subsection{Pieces with prescribed ends}\label{pieces}
	We describe the pieces used to attain the local bounds. Join
	pieces by identifying their terminals $x,y$ and retaining $xy$.
	A path between the terminals uses at most one piece. A cycle
	meeting two interiors consists of two terminal paths. The
	union is $2$-connected, since the pieces share both ends.
	We call such a union a \emph{packing} and count only its internal
	vertices. In a pair of numbers describing a piece, the first
	counts internal vertices and the second counts marks. Here
	$m=k-1$ and $M=2k-1$.
	
	We shall use the inequality $c(F)\le2b_F(x,y)$ for any piece.
	Indeed, for each cycle $C$ of $F$, Menger's theorem~\cite{BM}
	supplies disjoint paths from $x,y$ to distinct vertices of $C$.
	Stop at the first vertices on $C$, allowing paths of length zero.
	The two paths together with the longer arc of $C$ form an
	$x,y$-path of length at least $|C|/2$.
	
	First let $k=2s+1\ge5$. A singleton sees just $x,y$.
	The ordinary piece is $\excep_k$, of order $m$ with $s$ marks.
	For $s\ge3$ we also use a piece of order $m+s+1$ with $s+1$ marks.
	Partition a clique of order $s+1$ into $A,B$ of sizes $2,s-1$.
	Both terminals see just $A$ in the piece. Add $s-1$ vertices
	with neighbourhood $A$ and $s+1$ with neighbourhood $B$.
	Here $|D|=3s+1=m+s+1$ and each clique vertex has degree $k$.
	A terminal path meeting $B$ uses both vertices of $A$ to enter
	and leave, so only the $s-2$ gaps in $B$ can take extra vertices.
	A path avoiding $B$ has at most four edges. Thus
	$b_F(x,y)\le\max\{1+(s+1)+(s-2),4\}=2s$.
	
	All these pieces are $2$-connected. In the last graph both terminals
	have two neighbours in the clique and every added vertex has at
	least two since $s-1\ge2$. Thus deleting any one vertex leaves
	all remaining vertices connected to the remaining clique.
	
	Now let $k=2s\ge8$ and $a=s-1$. We use the following five pieces.
	\begin{enumerate}
		\item A singleton sees just $x,y$.
		\item The arm of Theorem~\ref{W:ao-thm:path} has $m$ interior
		vertices, $a$ marks and maximum terminal length $2a=k-2$.
		\item A full piece is the equality construction of that theorem
		at $\Delta=1$, with two arms at $x,z$ and $z$ joined to $x,y$.
		Thus $(|D|,h)=(2m+1,2a+1)=(M,m)$.
		\item Join a clique of order $s$ to $x,y$. Partition it
		into groups of sizes $2,s-2$. Add $s-1$ independent vertices
		for each group, adjacent exactly to that group. Then
		$(|D|,h)=(m+a,a+1)$. Added vertices occupy gaps between
		successive clique vertices in the same group, at most
		$(2-1)+(s-2-1)=s-2$ in total. Thus the maximum terminal
		length is at most $1+s+(s-2)=k-1$.
		\item To construct the last piece we first need a \emph{special arm}. Split
		a clique of order $s$ into groups $A,B$ of sizes $s-2,2$.
		Join the two terminals just to $A$ in the clique. Add $s-1$
		independent vertices seeing just $A$ and $s+1$ seeing just
		$B$. Here $(|D|,h)=(3s,s)$. A terminal path meeting $B$
		visits $A$ both before and after $B$, leaving at most
		$(|A|-2)+(|B|-1)=s-3$ gaps within groups. Avoiding $B$
		leaves at most $|A|-1=s-3$. Thus $b_F(x,y)\le1+s+(s-3)=k-2$.
		Now take $z$ joined to $x,y$, one arm, one special arm
		and one singleton, all three at $x,z$. Since $d(z)=2+a+(s-2)+1=k$,
		$(|D|,h)=(1+m+3s+1,1+a+s)=(M+s+2,m+1)$.
	\end{enumerate}
	Each arm and the fourth piece are $2$-connected by the same
	clique argument, since $s-2\ge2$. In (3) and (5) the arms and
	singletons share the edge $xz$ with the triangle $xyz$. Hence
	the union is $2$-connected. Any terminal path other than $xy$
	ends in $zy$ and reaches $z$ in at most $k-2$ edges. Thus all
	five pieces satisfy $b_F(x,y)\le k-1$.
	At $k=6$ use the first three pieces with $s=3$. For the
	fourth piece take a vertex $z$ adjacent to $x,y$, an arm and
	two singletons at $x,z$. The degree of $z$ is six. This gives
	eight new vertices and three marks, with maximum terminal
	length five.
	
	One further construction is needed for even $k\ge8$.
	Take a clique $K_{k+2}$ and attach one arm
	and one special arm at $x,y$. A cycle crossing pieces has length
	at most $(k+1)+(k-2)=M$. The order is
	$(k+2)+m+3s=k+1+M+s+1$ and the number of high vertices is
	$(k+2)+a+s=2k+1$, giving the last term in \eqref{E:correction}.
	
	\subsection{Prescribed paths at small orders}
	Let $F$ be a piece with ends $x,y$, including the edge $xy$.
	Mark $h$ interior vertices of degree at least $K$ and let $\ell$
	count the remaining interior vertices.
	
	\begin{lem}\label{E:bipath}
		Let $K\ge6$ and $p\ge0$ be integers, $R=K-p$ and $u=2h-R$.
		Suppose $R/2\le h\le R-2$ and $x,y$ see distinct marks.
		Then $b_F(x,y)\ge R$ provided
		\[
		\ell\le
		\begin{cases}
			K+p-3+u & u=0,1,\\
			2K-3-h & u\ge2 .
		\end{cases}
		\]
		At $u=0$ no connectivity assumption is needed. For $u>0$ we assume that $F$ is $2$-connected.
		In a $2$-connected piece the contact condition is automatic if the unmarked interior
		vertices are independent and simplicial.
	\end{lem}
	\begin{proof}
		We first check the last assertion. In a $2$-connected piece,
		deleting independent simplicial
		vertices preserves $2$-connectivity by \cite[Lemma~3.2(v)]{LN}.
		Since $h\ge2$, the remaining graph has at least four vertices.
		Each terminal still sees a mark. If both saw only the same
		mark, its deletion would separate them from the other marks.
		
		Our first aim is to allow edges between all pairs of marks.
		For $u\le1$, the assumptions imply $R\ge4$ and
		$|F|\le(3K+p+3u-2)/2\le2K-1$.
		For $u\ge2$ the same order bound follows from $\ell\le2K-3-h$.
		Add a vertex adjacent just to $x,y$ in the original graph.
		Any terminal path in the completion of the marks closes
		through this vertex to a cyclic list in the augmented graph.
		Every consecutive pair is an edge or has degree sum at least
		$2K\ge |F|+1$, the order of the augmented graph. By the
		Ore-cycle lemma \cite[Lemma~2.2]{LRWZ}, a cycle contains
		all vertices of the list. Removing the new vertex yields a
		terminal path at least as long in the original graph.
		
		Use the bipartite graph with rows the marks and an extra vertex
		$z$, and columns the unmarked interior vertices, the terminals
		and $u$ dummy columns. Retain the original edges between marks
		and columns, join each dummy to all marks, and join $z$ just
		to $x,y$. Let $N,m$ be the numbers of rows and columns.
		A mark has at most $h-1$ neighbours among the marks, so its
		degree in the bipartite graph is at least $\delta$, where
		\[
		N=h+1,\qquad m=\ell+u+2,\qquad
		\delta=K-h+1+u=N+p .
		\]
		For distinct marks $a,b$ incident to $x,y$ respectively, take
		the cycle $z x a c b y z$ with $c$ a dummy if $u>0$.
		For $u=0$, use $|N(a)\cap N(b)|\ge2\delta-m\ge3$ to choose
		$c\ne x,y$. If a cycle contains all rows, deleting $z$ leaves
		an $x,y$-path. Each dummy between two marks may be replaced,
		together with its two edges, by the edge between those marks
		in the completion. This yields length at least $2N-2-u=R$.
		
		Suppose a longest cycle $C$ through $z$ misses a mark $w$.
		As in \cite[Section~2]{KLZ}, maximize $t=d_C(w)$ over such
		pairs, counting column neighbours on $C$. Write
		$C=y_1x_1\cdots y_lx_ly_1$, with columns $y_i$ and rows
		$x_i$, so $l<N$. First, for $u\ge2$ every dummy lies on
		$C$. Otherwise, if $d$ lies on $C$ and $d'$ does not,
		replace $da$ by $dwd'a$ at a neighbouring mark $a$. If
		both $d,d'$ are unused, replace a segment $acb$ between
		marks by $adwd'b$. Either change lengthens $C$ through $z$.
		For $u=1$ and $t=0$, replacing an interior column by the dummy
		increases $t$. For $u=t=0$, each pair of marks has at least
		three common columns. Hence a segment $acb$ between marks
		can be replaced by $ac_1wc_2b$ with distinct
		$c_1\in N(a)\cap N(w)$ and $c_2\in N(b)\cap N(w)$.
		Both columns lie off $C$ since $t=0$.
		
		Let $\eta=1$ if $w$ sees both terminals and $\eta=0$ otherwise.
		Orient $C$ so that exactly $\eta$ of the neighbours of $w$
		immediately precede $z$. If $w$ sees a terminal, any unused
		dummy could be inserted with $w$ between that terminal and its
		neighbouring mark. Thus
		\[
		t\ge\max(1,u+2\eta),\qquad
		I=\{i:y_iw\in E,\ x_i\ne z\},\quad
		S=\{x_i:i\in I\},\quad r=|S|=t-\eta .
		\]
		For each row its outside columns are its neighbours off $C$.
		As in \cite[Claims~2.2 and~2.3]{KLZ}, the rows in $S\cup\{w\}$
		have pairwise disjoint sets of outside columns. Indeed, if
		$w,x_i$ share $c$, replace $y_ix_i$ by $y_iwc x_i$.
		If $x_i,x_j$ share $c$, use the longer cycle
		$y_i w y_j\overleftarrow C x_i c x_j\overrightarrow C y_i$.
		Both retain $z$. Hence
		\begin{equation}\label{E:bipath:count}
			m\ge l+\delta-t+\sum_{v\in S}(\delta-d_C(v)).
		\end{equation}
		If $a\in S$ sees all columns of $C$, consider any $b\in S-\{a\}$.
		With $c,d$ preceding $a,b$ and $f$ following $b$, the cycle
		$c w d\overleftarrow C a f\overrightarrow C c$
		exchanges $b$ for $w$ and retains $z$ and all columns.
		Thus $d_C(b)\le t$ by maximality.
		
		We next show how to finish when $l=N-1$, $t\ge l-1$,
		$u>0$ and every dummy lies on $C$. Deleting $z$ and suppressing
		the dummies yields a path $P$ of length $2l-2-u=R-2$ containing
		all marks except $w$. Since $\delta>l$ and all dummies occur,
		$w$ sees an original column off $P$. By $2$-connectivity,
		$F-w$ contains a path from this column to $P$. Stop at its
		first vertex $v$ on $P$ and add the edge from $w$ to the column.
		The resulting $w,v$-path $Q$ has length at least two and meets
		$P$ only at $v$. In the completion $w$ misses at most one
		vertex of $P$. Hence a path neighbour $a$ of $v$ sees $w$,
		since at an end of $P$ that neighbour is a mark.
		Replacing $av$ by $awQv$ yields length $R-2+|E(Q)|\ge R$.
		
		For $u=0,1$, use $d_C(v)\le l$ and $t=r+\eta$ in
		\eqref{E:bipath:count} to obtain
		\[
		2\delta-3+u\ge m\ge
		2\delta-1-\eta+(r-1)(\delta-1-l).
		\]
		Since $r\ge1$ and $l\le N-1\le\delta-1$, the two inequalities
		force $u=\eta=1$. Hence $t\ge3$, the dummy lies on $C$ and
		$r\ge2$. Equality now requires $l=\delta-1=N-1$ and
		$d_C(v)=l$ for each $v\in S$. The exchange above yields
		$t=l$, so we can insert $w$.
		
		For $u\ge2$, the bound on $\ell$ implies
		$m\le3\delta-u-4-p\le3\delta-6$.
		If $t=l$, then $S$ contains every mark on $C$. Unless we can
		already insert $w$, the two terminals and the dummies imply
		$4\le l\le N-2$. By \eqref{E:bipath:count},
		\[
		m\ge l(1+\delta-l)=3\delta-6+(l-3)(\delta-2-l).
		\]
		Since $l\le\delta-2$, equality holds throughout. Thus all
		$l$ rows of $S\cup\{w\}$ see every column of $C$, and their
		neighbourhoods cover all columns. Another missing mark $w'$
		exists since $l\le N-2$. Since $\delta>l$, it has an outside
		neighbour $b$ shared with one of these $l$ rows. Choose that
		row and $l-2$ others to occupy the mark positions on $C$,
		placing the chosen row next to a dummy. Inserting $b,w'$
		between this row and the dummy lengthens the cycle through $z$.
		
		Suppose $t<l$. If one row of $S$ sees every column of $C$,
		the exchange bounds the other $r-1$ degrees on $C$ by $t$.
		Substitution in \eqref{E:bipath:count} yields
		\[
		m\ge\delta+r(\delta-t)
		=3\delta+(r-2)(\delta-t)-2t\ge3\delta-4-2\eta ,
		\]
		since $r\ge2$ and $\delta-t\ge2$. Thus $\eta=1$, so $r\ge3$
		and equality forces $\delta-t=2$. Then $l=N-1=t+1$ and
		the insertion applies.
		
		It remains that every row in $S$ misses a column on $C$.
		Fix two distinct indices $i,j\in I$. Call an index $k$
		strictly between $i$ and $j$ in cyclic order a crossing
		if $x_k\ne z$ and $x_iy_{k+1},x_jy_k$ are edges.
		Allow also the reverse choice of $i,j$.
		Without a crossing, pair $x_i y_{k+1},x_j y_k$ on each arc
		(interchanging $i,j$ on the other) as in \cite[Lemma~2.5]{KLZ}.
		The $l-2$ pairs use distinct incidences. Only the pair at
		$z$ can contribute twice, and $2l-2(l-2)=4$ incidences are
		unpaired. Thus $d_C(x_i)+d_C(x_j)\le(l-2)+1+4=l+3$, and
		\eqref{E:bipath:count} yields
		\[
		m\ge3\delta-t-3+(r-2)(\delta-l+1)
		\ge3\delta+r-\eta-7\ge3\delta-5
		\]
		since $\delta-l+1\ge2$, $t=r+\eta$ and $r\ge2+\eta$.
		This contradicts $m\le3\delta-6$.
		
		For a crossing rotate the indices so $i<k<j$. Use the
		exchanges of \cite[Lemma~2.6, proof of Case~2]{KLZ}, with
		their outside row $x$ equal to $w$. They give
		$d_C(x_k)\le t$ and disjointness of the outside columns
		at $x_k$ from those at every other row of $S\cup\{w\}$.
		To check the restriction to cycles through $z$, the equal-length
		exchange replaces only $x_k$ by $w$, keeping all columns.
		The longer cycles obtained from a shared outside column
		retain every old row, whether the shared row is $w$ or a
		successor $x_q$ with $q\ne k$. Thus each exchange retains
		$z$ and uses only our maximizing choice.
		Counting $w,x_k$ and $r-1$ other rows of $S$ now gives
		\[
		m\ge l+2(\delta-t)+(r-1)(\delta-l+1)
		\ge3\delta-3-2\eta\ge3\delta-5 ,
		\]
		the final contradiction.
	\end{proof}
	
	\subsection{Marked components outside a prescribed path}
	Let $K=2s+\epsilon\ge6$, $\epsilon\in\{0,1\}$,
	$u=(1-\epsilon)/(K-1)$, $\beta=1+u$ and $E=\ell-\beta h$,
	using marks of degree at least $K$. If $b_F(x,y)\le K-1$,
	Theorem~\ref{W:ao-thm:path} implies $E\ge0$ on each interior
	component, since a split at $p=0$ requires odd $K$.
	
	Let $P=v_0\ldots v_B$ be a longest path between prescribed
	ends in a $2$-connected graph of circumference at most $2K-1$,
	where $B\le K$. For a marked component $D$ off $P$ let
	$S=N(D)$ and $r=|S|$. Each gap of $P$ between successive
	contacts has length at least two, since it can be replaced
	by a passage through $D$. If every gap had length two, each
	successive pair would have just one common neighbour in $D$
	and no other neighbours there. Otherwise a path between two
	distinct neighbours in $D$ would yield length at least three.
	Thus all contacts would meet the same vertex, a cut vertex
	unless $D$ is a singleton. A marked singleton needs $K$ contacts,
	whereas $2(r-1)\le B\le K$. Thus $2r-1\le B\le K$ and
	$2\le r\le s$, except possibly
	$r=s+1$ for odd $K=B$.
	
	\begin{lem}\label{E:partition}
		At $K=B=6,r=3$ assume some pair of attachments has maximum
		passage length two. There is a partition of $S$ into $g\ge2$
		classes and an integer $d\ge2$ such that for contacts from
		distinct classes $b_D(i,j)$ is at least $d$ plus one for
		each of the two classes of size at least two, and
		\[
		E(D)\ge K+1-r-d-u(r-g+d/2)>K-r-d .
		\]
		At $r=2$ we may take $d$ equal to the maximum passage length.
		If $P$ has an internal vertex, deleting both ends leaves a
		connected graph and no other pair separates off a marked
		component avoiding the ends, then $g\ge3$.
	\end{lem}
	\begin{proof}
		Start with $U=D$ and the trivial trees rooted at $S$. Maintain
		disjoint trees in $(D\cup S)-U$, rooted at $N(U)$, whose
		leaf sets partition $S$. A root on $P$ stands alone and counts
		as its own leaf. A path between roots through $U$ extends to
		any representatives of the two classes. Each class of size at
		least two adds at least one edge to the path. Likewise, adjoining
		the trees at its leaves extends any tree through $U$ to one with
		leaves in $S$, hence with at most $K-1$ edges by \eqref{E:ao-gaps}.
		
		Let $z=|N(U)|$, let $d$ be the least passage maximum between
		roots, and let $J=K+1-z-d$. At $z\ge3$ at least $z-1$ gaps
		change class. Each such gap has length at least $d$, so
		$2(z-3)+2d\le(z-1)d\le B\le K$. For $K\ge7$ this yields
		$J\ge\lceil K/2\rceil-2\ge2$. At $K=6$ we have $z=r=3$.
		Then $d=2$ by $2d\le B$ if $B<6$, and by hypothesis if $B=6$.
		Stop if $E(U)\ge J-ud/2$. Otherwise Lemma~\ref{E:ao-block}
		gives a marked component $T$ with $E(T)\le E(U)+\beta$.
		Keep the trees at surviving roots. Join each lost root by
		one edge to $U-T$. By connectivity of $U-T$, a minimal tree
		there joins the new ends of these edges to the unique new
		root. By \eqref{E:ao-branch} both chosen roots disappear, so
		at least two classes merge. Continue with $T$.
		
		At $z=2$ the two roots form the terminals of a piece with
		interior $U$. By \eqref{E:ao-normal} or the split formula,
		$E(U)\ge J-ud/2$ for $J=K-1-d$. Thus the process stops.
		If $g$ roots remain, at most $r-g$ steps have occurred, so
		\[
		E(D)\ge E(U)-(r-g)\beta
		\ge K+1-g-d-ud/2-(r-g)\beta .
		\]
		The passage between the two chosen roots extends to one between
		original contacts. Adding all remaining contacts yields
		$d+r-2\le K-1$. Since $r\le(K+1)/2$ and $g\ge2$, this implies
		$u(r-g+d/2)<1$. If only two roots remain they separate the
		marked set $U$ from the rest of the graph. They could be the
		prescribed ends only if no merge occurred. Then deleting both
		ends separates $D$ from the interior of $P$, contrary to the
		last hypothesis.
	\end{proof}
	
	\begin{lem}\label{E:thin}
		Suppose the interior of a piece $F$ is connected, the unmarked
		interior vertices are independent and simplicial, and no pair
		other than $x,y$ separates off a marked component avoiding the
		ends. Let $b_F(x,y)\le K-1-p$ for an integer $p\ge0$ and
		\begin{equation}\label{E:part:bound}
			E\le K-6+\epsilon+(1+\beta)p .
		\end{equation}
		Then some longest $x,y$-path contains all marks. At $K=6,p=0$
		it suffices that $E\le1$.
	\end{lem}
	\begin{proof}
		Take a longest terminal path $P$ of length $B$ with as many marks as possible.
		By Section~\ref{pieces}, $c(F)\le2B\le2K-2$.
		Suppose there are $N>0$
		marked components $D$ off $P$. Let $L_0$ count the unmarked
		internal vertices on $P$, $L$ the vertices of wholly unmarked
		components off $P$, and $\sigma=K-1-B\ge p$.
		
		For each $D$ apply Lemma~\ref{E:partition}, with $g\ge3$.
		Of the $r-1$ gaps at least $g-1$ join different classes, so
		$2(r-g)+(g-1)d\le B$. Subtracting $(g-3)(d-2)\ge0$ yields
		$2r+2d-6\le K-1-\sigma$. Consequently
		\begin{equation}\label{E:part:cost}
			c_D=K+1-r-d\ge s-1+\lfloor(\sigma+\epsilon)/2\rfloor,\qquad
			E(D)\ge c_D-\rho_D,\qquad \rho_D=u(r-g+d/2)<1/2 .
		\end{equation}
		Indeed $r-g+d/2\le s-2$ for even $K$.
		With the sum restricted to any $\min\{N,4\}$ marked components,
		\begin{equation}\label{E:part:balance}
			S_0=L-\sigma+2L_0+\sum c_D
			\le\begin{cases}
				2K-7& K\text{ odd, or } K\ge8\text{ and } N\le2,\\
				2K-6&\text{otherwise}.
			\end{cases}
		\end{equation}
		Indeed $P$ has $B-1-L_0$ internal marks. Hence outside the
		marked components the weight is
		$L+(1+\beta)L_0+\beta\sigma-\beta(K-2)$.
		Using \eqref{E:part:bound}, $p\le\sigma$ and the nonnegative
		weights of omitted components, we obtain
		$S_0\le 2K-8+\epsilon+u(K-2)+\sum\rho_D$,
		with one extra unit allowed when $K=6$. There $r=g=3,d=2$
		and $\rho_D=1/5$. For odd $K$ all $\rho_D=0$. For even
		$K\ge8$ the sum is less than one for at most two components,
		and less than two for at most four. Rounding down proves
		\eqref{E:part:balance}. In particular $N\le3$, since
		four terms give $S_0\ge 4(s-1+\lfloor(\sigma+\epsilon)/2\rfloor)-\sigma$,
		at least $2K-5$ for even $K$ and $2K-6$ for odd $K$.
		
		To use the degrees on $P$, list its ends and marks in order.
		An internal attachment must be marked. Otherwise simpliciality
		would make the next vertex on $P$ another attachment,
		contrary to the gap bound. Between successive contacts of $D$
		there is a mark. Indeed, if there were none, independence of
		the nonmarks would force a gap of length two. A longest
		passage through $D$ contains a mark, since a passage without
		one has a single simplicial internal vertex, and its neighbour
		in $D$ could be inserted. Replacing the gap by this passage
		would increase the number of marks.
		
		Take attachments $x_1,x_2$ of $D$ in order, with successors $v_a,v_b$
		in the list at distances $\alpha,\gamma\le2$.
		For a longest $x_1,x_2$-passage $Q$ through $D$ and a $v_a,v_b$-link
		$R$ internally disjoint from $P\cup Q$, the path
		\[
		x\overrightarrow P x_1 Q x_2\overleftarrow P v_a R v_b\overrightarrow P y
		\quad\text{has length}\quad B+|E(Q)|+|E(R)|-\alpha-\gamma.
		\]
		It gains a mark and skips only nonmarks, so $|E(Q)|+|E(R)|<\alpha+\gamma$.
		Thus a step in the list from a contact of $D$ to a contact
		of $D'\ne D$ occurs at most once per ordered pair, since two
		such transitions would give $|E(Q)|,|E(R)|\ge2$.
		
		Call an internal mark \emph{ordinary} if it is not an
		attachment of any marked component. For ordinary successors
		$v_a,v_b$, the sets $T_i=N(v_i)\setminus V(P)$ are counted
		by $L$. They are disjoint, since a common neighbour would
		supply a link of length two in the preceding exchange.
		If $|E(Q)|\ge3$ or $\alpha+\gamma\le3$, we claim that
		\begin{equation}\label{E:part:next}
			|T_a|+|T_b|\ge 2K-B-2=K-1+\sigma .
		\end{equation}
		Close $P$ by a new two-edge path through $z$ and apply
		Lemma~\ref{shift} with $d=2$ at the attachments and successors.
		Here $z\in H_{12}$ and
		$|V(H_{12})|=B+2+|E(Q)|+1-\alpha-\gamma\ge B+2$,
		with more marks at equality. Removing $z$ from a covering
		cycle would improve $P$. Thus $d_P(v_a)+d_P(v_b)\le B+2$,
		and subtracting from $2K$ proves \eqref{E:part:next}.
		For ordinary marks farther into two different gaps the same
		argument works whenever $\alpha+\gamma\le|E(Q)|$, since
		then the covering cycle would yield a strictly longer path.
		
		Call a gap a change if its ends belong to distinct partition
		classes. Since $g\ge3$, changes start in at least two classes.
		Consider an ordinary successor at distance $\alpha$ from a
		contact. Choose a change starting in a different class.
		An edge to any of its first $d-\alpha$ internal positions
		would yield a longer path by the same exchange, since the
		passage has length at least $d$. The successor therefore has
		at most $B-(d-\alpha)$ neighbours on $P$. All its remaining
		neighbours count towards $L$, so $L\ge K-B+d-\alpha$, or
		\begin{equation}\label{E:part:missing}
			L-\sigma\ge1+d-\alpha.
		\end{equation}
		
		Suppose first that $N=2$ or $3$. By \eqref{E:part:balance}
		and \eqref{E:part:cost}, $L-\sigma<K-1$.
		In either direction, among the first $r-1$ contacts of $D$,
		at most $N-1$ are followed in the list by contacts of other
		components. Thus at least $r-N$ have ordinary successors.
		If there are two or more, \eqref{E:part:next} forces every
		such step to have length two, with distinct intervening nonmarks.
		Consequently
		$r\le N+\max\{1,L_0\}$.
		
		At $N=3$ there is an ordinary mark. Otherwise drop any
		unattached ends from the list and record the number $a_i$
		of components attached at each entry. Consecutive sets are
		disjoint. Since $a_i a_{i+1}\ge a_i+a_{i+1}-1$ and each
		component has at least three contacts, the transition count
		would yield $6\ge\sum a_i a_{i+1}\ge\sum a_i-1\ge8$.
		Thus an ordinary mark exists. Since some attachment is internal,
		in one orientation an ordinary mark follows an internal
		attachment of some $D$. Applying \eqref{E:part:missing}
		there, with $\alpha\le1+L_0$, gives
		\[
		S_0\ge K+2-r-\alpha+2L_0+2(s-1)\ge2K-5-\epsilon,
		\]
		contradicting \eqref{E:part:balance}.
		
		Let $N=2$. We claim that in one orientation some component
		has contacts in two classes with ordinary successors.
		Suppose otherwise. In either direction the first $r-1$ contacts
		of each component represent at least two classes. All have a
		following mark and at most one makes a transition. Thus exactly
		one makes a transition and the others lie in one class.
		The last contact is alone in a third class. It has no following
		mark, since a further transition is impossible and an ordinary
		successor would prove the claim.
		
		By reversal each first contact is $x$ or the first mark.
		If the two first contacts differed, the step from $x$ to the
		first mark would be a transition. On reversal this would be a
		transition from a last contact, whereas the unique transition
		has already occurred earlier. Hence the first contacts coincide,
		and by symmetry so do the last. The common first contact is
		alone in its class by reversal. Its successor is ordinary
		because neither component can have consecutive contacts in
		the list. Every intermediate contact must therefore be
		followed by a contact of the other component. That contact
		cannot be the common last one, as this too would make two
		contacts of the same component consecutive. This is impossible
		at the last intermediate contact.
		
		Label the components $D,D'$ with $D$ supplying the two classes.
		By \eqref{E:part:next} both steps have length two and the passage
		maximum is two. Thus $L_0\ge2$, $d=2$ and $r,r'\le2+L_0$.
		The second component has an ordinary successor at distance at
		most two, so $L-\sigma\ge d'-1$ by \eqref{E:part:missing}. Thus
		\[
		S_0\ge(d'-1)+2L_0+(K-1-r)+(K+1-r'-d')
		=2K-1-r-r'+2L_0\ge2K-5,
		\]
		contrary to \eqref{E:part:balance}.
		
		It remains to exclude $N=1$. In some direction two contacts
		other than the last admit a passage of length at least three.
		Otherwise the first $r-1$ contacts and the last $r-1$ contacts
		would each see just one common vertex in $D$. Since $r\ge3$,
		the two lists overlap, which would force all contacts to see
		the same unique vertex. Hence $L-\sigma\ge K-1$ by \eqref{E:part:next},
		which already excludes six by \eqref{E:part:balance}. If $r\ge4$, at most one nonlast
		attachment has a successor one step away. Indeed two such
		successors and any third satisfy \eqref{E:part:next} pairwise,
		so $L\ge3(K-1+\sigma)/2$, contradicting \eqref{E:part:balance}.
		Thus at least $r-2$ gaps start with an unmarked vertex when
		$r\ge4$.
		
		Choose two changes starting in different classes. In each,
		let $a_i$ be the ending distance of the first consecutive
		pair of marks strictly inside the gap, or the gap length if
		there is none. Let $l_i$ count the internal nonmarks there.
		Before the last position counted by $a_i$, no two marks
		are consecutive, so $a_i\le2l_i+2$. If $a_1+a_2\le d+1$,
		both pairs exist since each change has length at least $d$
		and each $a_i\ge2$. Within a pair a common outside neighbour
		could be inserted between consecutive marks. Across pairs a
		shared neighbour would increase the path length by at least
		$d+2-a_1-a_2>0$. Thus the four sets of outside neighbours
		are disjoint. Match each first mark with the other second
		mark. Both step sums equal
		$a_1+a_2-1\le d$, so \eqref{E:part:next} yields
		$L\ge2(K-1+\sigma)$, impossible. Hence $2(l_1+l_2)\ge d-2$.
		Counting the other gaps gives
		\[
		S_0\ge K-1+d-2+2\max\{0,r-4\}+K+1-r-d\ge2K-6,
		\]
		the final contradiction.
	\end{proof}
	
	\subsection{Bounds in terms of the number of internal vertices}
	Keep $\beta$ and $E$ as before. From now until the end of this
	section $u$ denotes a binary index. For $\{z,w\}\ne\{x,y\}$,
	a \emph{proper part} at $z,w$ is a component $U$ of $F-\{z,w\}$
	that contains a mark and avoids $x,y$. We call $z,w$ its
	boundary vertices. Its \emph{exterior length} $q$ is the maximum
	number of edges other than $zw$ on an $x,y$-path through $zw$
	in $(F-U)+zw$. The latter graph is a union of pieces at $z,w$,
	hence $2$-connected. A cycle through $xy,zw$ shows that $q\ge1$.
	Replacing $zw$ by a path across $U$ extends that path by $q$
	edges. A proper part of the piece on $U$ is also proper in $F$,
	with exterior length at least the sum of the two lengths.
	Indeed the inner exterior path from $z$ to $w$ avoids the
	temporary edge $zw$, so it may replace $zw$ in the outer path.
	
	\begin{thm}\label{E:shorter}
		Let $K=2s+\epsilon\ge6$ with $\epsilon\in\{0,1\}$, $m=K-1$,
		$b_F(x,y)\le K-1-p$,
		$p\ge0$ integral, positive if $K$ is even. Suppose the interior
		has order $N$, $h\ge1$ marks and $E\le K-6+\epsilon+(1+\beta)p$.
		Let $R=K-p$, $B=\lfloor(R-1)/2\rfloor$, $\eta=R\bmod2$ and
		$C=B+p+\eta$. Then $R\ge4$ and for some $j\ge1$, $u\in\{0,1\}$,
		\begin{equation}\label{E:shorter:index}
			N\ge jm+uC,\qquad h\le jB+u+(1-\eta)\lfloor j/2\rfloor.
		\end{equation}
		At $B=1$ we may take $u=0$ and omit the floor term.
	\end{thm}
	\begin{proof}
		Each marked interior component has order at least $m$ by degree.
		It therefore admits a terminal path of length at least three,
		so $R\ge4$. If $R=4$, each such component has at most one
		mark by the star description in Section~\ref{W:app:path}.
		Take $j$ equal to the number of marked components and $u=0$.
		
		Let $R\ge5$. We can add bounds of the form \eqref{E:shorter:index}
		at fixed $p$. Indeed the floor term is superadditive, and
		$B\ge2$, $2C=m+p-1+3\eta\ge m$ allow us to replace $(j,2)$
		by $(j+1,0)$ whenever two indices $u=1$ occur. The last
		inequality uses $p\ge1$ when $K$ is even. Choose a counterexample
		over all $p$ of minimum order, then with most marks, fewest edges
		and lexicographically greatest nonincreasing degree sequence.
		Since each component has nonnegative $E$, every marked component
		satisfies the weight hypothesis. By minimality and addition,
		the interior is connected. All eligible vertices are marked.
		The reductions of
		Claim~\ref{W:ao-cl:simp} protecting only marks apply, allowing
		disconnected interiors, since decreasing order or increasing
		$h$ preserves a violation. Thus nonmarks inside are simplicial
		and independent. To see independence, two adjacent simplicial vertices have
		equal closed neighbourhoods. Since the graph is $2$-connected
		and has at least four vertices, they have two common neighbours.
		After any vertex deletion they still have a common neighbour if
		both remain. Hence deleting their edge preserves $2$-connectivity
		and contradicts the choice of the graph.
		
		Suppose $h\le R-2=2B-\eta$. If $N\ge2m$, take $j=2,u=0$.
		For $N<2m$ and $h\le B$, take $j=1,u=0$. Otherwise
		$h\ge B+1=\lceil R/2\rceil$. If $h\ge B+2$, then $2h-R\ge2$
		and $\ell\le2K-3-h$. Lemma~\ref{E:bipath} yields a path of
		length $R$, a contradiction. For $h=B+1$, we have $2h-R=\eta$,
		so the same lemma forces $\ell\ge K+p-2+\eta$. Hence
		$N\ge m+C$, as required for $j=u=1$.
		
		We may therefore assume $h>R-2$. A terminal path of length
		at most $R-1$ has at most $R-2$ internal vertices. Thus
		Lemma~\ref{E:thin} implies that a proper part exists. Each
		proper part admits a passage of length at least three, so
		$q\le R-4$. In particular at $K=6$ only $p=q=1$ is possible.
		For any proper part $U$, unmark its $c$ marked boundary
		vertices in the exterior. Since $q=1$ requires one terminal on
		the boundary, $c\le\min(q,2)$. All remaining marks retain
		their degrees, and exterior paths lift to $F$. Hence
		$E'=E+(1+\beta)c-E(U)\ge0$, so
		$E(U)\le K-6+\epsilon+(1+\beta)(p+q)$.
		The paths through $U$ have length at most $K-1-p-q$.
		Apply minimality to $U$ at $p+q$. Substituting $R-q$ for
		$R$ yields
		\[
		\begin{array}{c|cccc}
			q&1&2&3&\ge4\\\hline
			B'-B&-\eta&-1&-1-\eta&\le-2\\
			C'-C&2-3\eta&1&3-3\eta&\ge0
		\end{array}
		\]
		If $q\ge4$, then $C'\ge C$ and $B'\le B-2$. Since
		$2j\ge2+\lfloor j/2\rfloor$, the same indices at $p$
		account for all marks of $U$ and the $c$ boundary marks.
		Also $E(U)\ge2(1+\beta)$. Indeed \eqref{E:ao-normal}
		yields $E(U)\ge\beta(p+q)$ in the ordinary case.
		In a split, Theorem~\ref{W:ao-thm:path} yields $E(U)\ge p+q$
		for odd $K$ and $E(U)>p+q-1/2$ for even $K$, when $p\ge1$.
		Thus $E'\le E$. If marks remain in the exterior we apply
		minimality there, and addition finishes the proof in this case.
		It follows that every proper part has $q\le3$.
		
		First suppose a proper part has boundary $x,z$, up to symmetry.
		Its exterior length $d_z$ equals
		the maximum $z,y$-length in $F-x$. Choose such a part minimizing
		$d_z$ among parts at $x$. The union $D_0$ of the $z,y$-paths
		in $F-x$ is the chain of blocks joining them. Each component
		outside it in $F-x$ attaches to just one $v\in D_0$ and to $x$,
		with $v\ne y$ by interior connectivity. If such a component
		is marked, it is a proper part at $x,v$ and $d_z\le d_v\le3$.
		If $d_z=1$, then $D_0=zy$ and all components attach at $z$.
		Combine their indices at $p+1$ and include $z$. For $\eta=1$
		the extra vertex offsets $C'=C-1$, and
		$h\le j(B-1)+u+\lfloor j/2\rfloor+1\le jB+u$.
		For $\eta=0$, $C'=C+2$ and $h\le jB+u+1$.
		This suffices when $j\ge2$, while $j=1$ would imply
		$h\le B+2\le R-2$.
		
		For $d_z\ge2$ we have $K\ge7$, so $m\ge6$.
		Combining at each $v$ with marked components
		gives at most $j(B-1)+u+\lfloor j/2\rfloor+1\le jB+u$
		marks including $v$, at order at least $jm+uC$ even excluding
		$v$. Now $D_0+zy$ is $2$-connected since every vertex lies
		on a $z,y$-path. Since $d_z\le3$, the base case of Section~\ref{W:app:path}
		makes $D_0-\{z,y\}$ a forest of stars.
		If the set $Z$ of marks there without marked components has
		size $f>0$, let $l$ count all other forest vertices.
		The forest has at most $f+l-1$ edges, at most $f-1$ with
		both ends in $Z$. Hence its degree sum on $Z$ is at most
		$2(f-1)+l$. Beyond $x,y,z$ and these forest neighbours,
		each mark in $Z$ needs its own singleton neighbours, since
		the unmarked interior vertices are independent. Thus $z$,
		the forest and those singletons have total order at least
		\[
		1+f+l+(K-3)f-(2f+l-2)=(m-3)f+3\ge m\lceil f/2\rceil .
		\]
		Here the last inequality follows from $(m-3)f+3-m(f+1)/2=(m-6)(f-1)/2\ge0$. None of these
		vertices was needed for the previous order bounds. Taking
		$j=\lceil f/2\rceil$ and $u=0$ covers the $f$ marks since
		$B\ge2$. Addition proves the result for a pair at a terminal.
		
		Assume now that all proper parts have internal boundary vertices.
		Each such vertex has neighbours in different components after
		the pair is removed. They are nonadjacent, so simpliciality
		forces the boundary vertex to be marked. If the minimum
		exterior length is two, choose a part attaining it and orient
		the corresponding cycle as $xzwyx$, using the temporary edge
		$zw$. No component off the cycle can meet both $x,z$ or both
		$w,y$, since replacing that edge would increase the exterior
		length. Each component has at least two contacts, hence exactly
		one in each of $\{x,z\}$ and $\{w,y\}$. A marked component
		cannot attach at $x,y$ by interior connectivity or at $x,w$
		or $z,y$ by assumption. Thus all marks except $z,w$ lie in
		parts at $z,w$.
		
		If all exterior lengths are three, orient a corresponding
		cycle as $xvzwyx$. No outside component meets both ends
		of $xv,vz$ or $wy$, again by maximality. One meeting $x,z$
		admits only length two between them, so $x,z$ see a single
		common vertex $v'$ there and no other vertex of that component.
		Let $A$ consist of $v$ and all such $v'$. After deleting $v'$,
		each remaining component there attaches to $v'$ and exactly
		one of $w,y$, by $2$-connectivity and the exclusion of $w,y$
		together. A marked part at $v',w$ would have exterior length
		at least four via $xvzv'wy$. A marked part at $v',y$ is
		excluded by the assumption on terminals. For the other
		components, the forbidden pairs on the cycle leave only
		$z,w$ and $v,w$ for a marked part. Interchanging $v,v'$
		also excludes $v,w$ unless $A=\{v\}$.
		
		We claim that at most one member of $A$ is marked.
		Indeed, $A$ is independent
		and its members see only $x,z,w,y$ apart from components at
		pairs $i,w$ or $i,y$ with $i\in A$. A \emph{link} between
		two vertices of $A\cup\{x,z,w,y\}$ is an edge or a path with
		interior outside this set. Denote a link of length at least
		two by $\sim$. There must be a link from $y$ to $z$ or $A$.
		Otherwise deleting $x,w$ would separate the marked vertex $z$
		from $y$, giving a proper part at a terminal. Likewise there
		is a link from $w$ to $x$ or $A$, by deleting $y,z$.
		Any link from $y$ to $z$ or $w$ to $x$ implies an edge,
		since its interior is unmarked, independent and simplicial.
		If $i\sim w$, the paths $xi\sim wzy$ and
		$xi\sim wzj\cdots y$ forbid $zy$ and any link $jy$ for
		$j\in A-\{i\}$. For $i\sim y$ use $xwzi\sim y$ and
		$xj\cdots wzi\sim y$ to forbid $xw$ and any such $jw$.
		Each forbidden path uses $wz$ and has length at least five.
		Thus long links at distinct members cannot have different targets.
		A common target would exclude every required link from the
		other target. All but at most one member have degree at most four.
		
		In both cases the parts just described are disjoint, have the
		same exterior length $q$, and cover all but at most $q$ marks.
		Since $C'\ge C$, combining their indices at $p+q$ proves
		$N\ge jm+uC$. For the marks the two bounds are
		\[
		h\le
		\begin{cases}
			j(B-1)+u+(1-\eta)\lfloor j/2\rfloor+2 & (q=2),\\
			j(B-1-\eta)+u+\eta\lfloor j/2\rfloor+3 & (q=3).
		\end{cases}
		\]
		For $j\ge2$, the first line already suffices. Use
		$j+\lfloor j/2\rfloor\ge3$, $2j-\lfloor j/2\rfloor\ge3$
		in the second. Both yield \eqref{E:shorter:index}.
		For $j=1$ substitution of $R\ge4+q$ gives $h\le R-2$,
		also impossible.
	\end{proof}
	
	\begin{cor}\label{O:order:local}
		For $K=2s+1\ge7$, $m=K-1$ and $b_F(x,y)\le K-1$, the sharp
		bound at interior order $N=jm+v$, $0\le v<m$, is
		$h\le g(N)=js+\mathbf1_{\{j\ge1,\ v\ge s+1\}}$.
	\end{cor}
	\begin{proof}
		A violation requires $j\ge1$ by degree and gives
		$\Delta\le v-2-2\mathbf1_{\{v\ge s+1\}}\le K-6$.
		Apply \eqref{E:shorter:index} with $p=0$, $B=s$, $C=s+1$.
		The two odd pieces attain the bound.
	\end{proof}
	
	\subsection{The exact path bound for even degrees}
	Let $K=2s\ge8$, $a=s-1$, $m=K-1$, $M=2K-1$, $\beta=K/m$.
	Let $g(N)$ be the largest number of marks in a packing of the
	five pieces of Section~\ref{pieces} on $N$ internal vertices.
	Thus $g$ is nondecreasing and superadditive. For
	$N=tM+bm+v$ as in Section~1 and $\lambda=s+2-\mathbf1_{\{s=4\}}$,
	\begin{equation}\label{E:eq:orderpack}
		g(N)=tm+ba+\max\{0,(v-s)\mathbf1_{\{t+v\ge m\}},
		\mathbf1_{\{b=1,\ v\ge a\}},
		\mathbf1_{\{b=0,\ t\ge1,\ v\ge\lambda\}}\}.
	\end{equation}
	
	To prove the formula, record each piece by its order and
	number of marks. Use the four pairs
	$A=(m,a)$, $F=(M,m)$, $C=(m+a,a+1)$ and $D=(M+\lambda,m+1)$.
	For $K=8$, $D$ represents two copies of $C$ and improves the fifth
	piece. Filling unused places with singletons, we can replace
	\[
	A+C\to F,\quad 2C\to D,\quad A+D\to F+C,\quad
	C+D\to2F,\quad 2D\to2F+A .
	\]
	Since $m=2a+1$, $M=2m+1$ and $a+2\le\lambda\le a+3$,
	none of these replacements increases order or loses marks.
	Each decreases the total number of copies of $C,D$ or leaves
	that number fixed and decreases the number of copies of $D$.
	Thus the process stops. Apart from singletons, only full pieces
	can accompany a remaining $C$ or $D$.
	Since $a+1<m$, a packing with $C$ needs $t$ full pieces to
	exceed $tm+ba$. It then requires $b=1$ and $v\ge a$.
	A packing with $D$ needs $t-1$ full pieces, and since $1<a$
	it requires $b=0,t\ge1,v\ge\lambda$. Both gains are one.
	With only $t-i$ full pieces and arms, the number of arms
	that fit is $b+2i+\lfloor(v+i)/m\rfloor$. Hence the gain is
	\[
	G_i=a\left\lfloor\frac{v+i}{m}\right\rfloor-i,\quad
	0\le i\le t,\qquad G_{jm-v}=v-j(m-a)=v-js\quad(j\ge1).
	\]
	Between jumps $G_i$ decreases, so only $G_0=0$ and
	$G_{m-v}=v-s$ (if $m-v\le t$) matter. This proves \eqref{E:eq:orderpack}.
	
	\begin{thm}\label{E:order:local}
		If $b_F(x,y)\le K-1$ and the interior has order $N=h+\ell$,
		then $h\le g(N)$. If $\ell=\tau K+z$, $0\le z<K$, we also have
		\[
		h\le f(\ell):=\tau m+a\mathbf1_{\{z\ge s\}}+\mathbf1_{\{z\ge K-2\}} .
		\]
		Each bound is sharp for every positive value of its argument.
	\end{thm}
	\begin{proof}
		The function $f$ is nondecreasing. For superadditivity it
		suffices to add two residues. If one is below $s$ it contributes
		zero and monotonicity suffices. If both are at least $s$, the
		carry contributes $m=2a+1$, enough unless both are at least
		$K-2$. In that case the new residue is at least $K-4\ge s$.
		Each of the five pieces satisfies the second bound by its counts.
		Thus
		$h\le g(N)$ implies $h\le g(N)\le f(N-g(N))\le f(\ell)$.
		Packings attain $g$. To attain $f$ take $\tau$ full pieces and,
		for the remainder, $C$ if $z\ge K-2$ or $A$ if $s\le z<K-2$,
		filling the balance with singletons.
		
		Suppose $h>g(N)$. Choose a counterexample as in
		Theorem~\ref{E:shorter}. By superadditivity of $g$ the interior
		is connected. The same reductions make its unmarked vertices
		independent and simplicial. A mark forces $N\ge m$. For
		$N<2m$ we have $h\le N/(1+\beta)\le K-2$ since $E\ge0$.
		If $h\ge s+1$, then $\ell\le2K-3-h$, so Lemma~\ref{E:bipath}
		with $p=0$ contradicts the length bound. If $h=s$ the same
		lemma forces $\ell\ge K-2$. In the first possible range
		$h\le s-1$, $A$ fits. For $h=s$, $C$ fits. Thus $N\ge2m$,
		$h>2a$ and, since $E=N-(1+\beta)h$,
		\[
		E\le b\beta/2+v-(1+\beta)(1+c')\le K-6-1/m ,
		\]
		where $c'$ is the maximum in \eqref{E:eq:orderpack}.
		Indeed $M=(1+\beta)m$ and $m-(1+\beta)a=\beta/2$.
		For $b=2$ we have $v=0$, so the first bound is $-1$.
		Otherwise $t\ge1$. If $v=m-1$, then $c'\ge2$ by
		\eqref{E:eq:orderpack}. If $v\le m-2$ and $c'\ge1$,
		use $b\le1$ in the first bound. If $c'=0$, use $v<\lambda$
		when $b=0$ and $v<a$ when $b=1$.
		
		Since a longest terminal path can contain at most $K-2=2a$
		marks, Lemma~\ref{E:thin} implies that a proper part exists.
		For each such part $U$ let $|U|=jm+y$, $0\le y<m$, and let
		$h_U$ count its marks. Unmark its $c$ marked boundary vertices
		in the exterior. By minimality there,
		$h-h_U-c\le g(N-|U|)$. Since $g$ is superadditive and the
		exterior weight is nonnegative,
		\[
		h_U+c>g(jm+y),\qquad E(U)\le E+(1+\beta)c .
		\]
		Since $c\le q$, the weight bound permits Theorem~\ref{E:shorter}
		on $U$ with $p=q$. We may use $j=\lfloor|U|/m\rfloor$,
		since increasing the index by one allows $u=0$ without
		weakening the bound on the number of marks.
		If $q\ge4$, then $B\le a-2$ and the extra order when $u=1$
		is at least $a$. Thus
		$h_U+2\le j(a-2)+u+\lfloor j/2\rfloor+2\le ja+u$.
		This contradicts $h_U+c>g(|U|)$, since $j$ arms fit and we
		may replace one by $C$ if $u=1$.
		For the three remaining lengths, substitution in
		\eqref{E:shorter:index} yields
		\[
		\begin{array}{c|ccc}
			q&1&2&3\\\hline
			h_U\ \text{at most}&ja+u&ja-\lceil j/2\rceil+u&ja-j+u\\
			y\ \text{at least if }u=1 &s+1&s&s+2
		\end{array}
		\]
		For $q\ge2$ the table yields $h_U\le ja$, with equality
		only for $y\ge s$. In the equality case we may again replace
		one arm by $C$, so $h_U+1\le g(jm+y)$ in either case.
		Thus both boundary vertices must be marked. For $q=3$ we
		also have $j=1$, since $j\ge2$ would imply $h_U+2\le ja+u$.
		
		We next prove two sharper bounds.
		\[
		(q,|U|)=(2,2m+s)\ \Rightarrow\ h_U\le2a-1,\qquad
		(q,|U|)=(1,2m+s+1)\ \Rightarrow\ h_U\le2a .
		\]
		Suppose one of these bounds fails. Then $h_U>K-q-2$, so no
		longest path across $U$ contains every mark. Lemma~\ref{E:thin}
		applies to the piece on $U$ by the weight estimate above.
		Thus it has an inner proper part. Since exterior lengths add
		as lower bounds and every original length is at most three,
		the relative exterior length is at most $3-q$.
		
		First suppose some relative length is one. As in the terminal
		case of Theorem~\ref{E:shorter}, parts at one pair cover all
		but at most one mark, and the common internal boundary vertex
		uses one vertex of $U$. In the first case of our claim, every
		inner part has original length three and index one. A single
		part yields $h_U\le a+1$. If there are two, their remainders
		sum to at most $s-1$, so $h_U\le2(a-1)+1$. There cannot be
		three since $|U|<3m$.
		In the second case the original lengths are at least two.
		To exceed $2a$, the indices must sum to two and each part
		attain $ja$, requiring a remainder of at least $s$ each.
		Only $s$ vertices remain beyond $2m$ and the common boundary
		vertex. Thus there is a single part of order $2m+s$.
		Its index is two, so its original length is two. This
		contradicts the first bound just proved.
		
		Only the second case with all relative lengths two remains.
		Every inner part has original length three and index one.
		If all boundary pairs are internal, at most two parts cover
		all but two marks. One part yields $h_U\le a+2$. With two
		parts the remainders sum to less than $s+2$, so each has at
		most $a-1$ marks. For a terminal pair use $D_0$ from
		Theorem~\ref{E:shorter} with $d_z=2$. Its vertices other than
		$z,y$ are independent. Group each vertex except $y$ with
		its attached components. A group containing a marked part
		uses at least $m+1$ vertices. Any other marked group consists
		of a marked vertex with at most three neighbours among $x,y,z$
		and its own singleton neighbours. It therefore uses at least
		$1+K-3=m-1$ vertices. Since at least one group contains a
		marked part, three marked groups would require
		$3m-1>2m+s+1$ vertices. One part and the two possible roots
		yield $h_U\le a+2$. With two parts both remainders are below
		$s+2$, so $h_U\le2(a-1)+2=2a$. This proves both claims.
		
		We now count disjoint parts of the same exterior length $q$
		covering all but at most $q$ marks, as in Theorem~\ref{E:shorter}.
		Let $J$ be the sum of their indices, and let $e$ count those
		with $h_U=ja+\mathbf1_{\{q=1\}}$. We claim that $e\le1$.
		Indeed such a part satisfies
		$E(U)=j\beta/2+y-(1+\beta)\mathbf1_{\{q=1\}}$.
		Its remainder is at least $s+1,s,s+2$ for $q=1,2,3$,
		respectively. Two such parts $U_1,U_2$, together with the
		nonnegative weights of the other parts and the contribution
		of at least $-\beta$ per uncovered mark, would imply
		\[
		E\ge E(U_1)+E(U_2)-q\beta
		\ge K-2\beta+\beta\mathbf1_{\{q=2\}}>K-6-1/m ,
		\]
		a contradiction.
		
		If no terminal occurs, use the internal pairs of minimum
		length two, or the description for length three, in
		Theorem~\ref{E:shorter}. With $r$ such parts,
		$h\le Ja-r+e+q$, and $r=J$ if $q=3$. Hence $J\ge2$,
		since $J=1$ would yield $h\le a+3\le2a$.
		The $q$ internal vertices of the chosen exterior path are
		outside the parts. Thus $N\ge Jm+q$, and one full piece
		with $J-2$ arms has order $Jm+1$ and $Ja+1$ marks.
		Only $h=Ja+2$ remains. At $q=2$ this requires a single part
		with $Ja$ marks, hence $J=2$ by the table and $y\ge s+1$
		by the first improved bound. At $q=3$ it requires $e=1$,
		so some part has $y\ge s+2$. In both cases
		$N\ge Jm+q+y\ge Jm+1+\lambda$. Thus $D$ with $J-2$ arms
		fits and has $Ja+2$ marks, a contradiction.
		
		For a terminal pair $x,z$ we have $c\le1$, hence $q=1$ by the table. All
		marks except possibly $z$ lie in parts there. Thus
		$h\le Ja+1+e$ and $N\ge Jm+1+e(s+1)$. Again $J\ge2$ and
		one full piece with arms suffices unless $h=Ja+2$. Equality
		requires $e=1$ and $z$ marked. For $J\ge3$ the extra $s+1$
		vertices allow us to replace one arm by $C$. For $J=2$ we
		can use $D$ unless $N=2m+s+2$ and $s\ge5$. In this last case
		the second improved bound excludes a single part. Hence there
		are two parts. One has remainder at least $s+1$ and together
		they have only $s+1$ vertices beyond $2m$. Their pairs
		(order, marks) are therefore $(m,a)$ and $(3s,s)$.
		In the first part all marks are universal in its piece.
		If a nonmark saw $z$, alternating from that nonmark through
		the marks would yield length $2a+1>K-2$.
		We show that the second supplies at most $s-2$ neighbours of
		$z$, forcing $d(z)\le2+a+s-2<K$.
		
		Temporarily denote the terminals of the second part by $x,y$.
		Here $(h,\ell)=(s,K)$, $b_F(x,y)\le K-2$ and $|F|=3s+2\le2K-1$.
		Complete the marks to a clique as in Lemma~\ref{E:bipath}.
		Use its auxiliary graph and notation, with $p=1$, $R=K-1$,
		one dummy $D$, $\delta=s+2$ and $2\delta-1$ columns.
		Here $z$ denotes the extra row and $\eta$ indicates whether
		the missing mark sees both terminals.
		Choose a longest cycle $C$ through $z$ and a missing
		mark $w$ maximizing $t=d_C(w)$. Indeed $l\le s$, since all
		$s+1$ rows would give length at least $K-1$.
		We have $t\ge1$ since the dummy can replace any column
		between consecutive marks. Also $t\ge3$ if $\eta=1$, since if
		$w$ sees both terminals and $D$ is absent, insert $D,w$
		between a mark and a terminal. If $t\ge2$, disjointness yields
		\[
		2\delta-1\ge l+\delta-t+(t-\eta)(\delta-l)
		\ge 2\delta+t-2-2\eta .
		\]
		Here $\delta-l\ge2$. The inequality forces $\eta=1$ and
		$t\le3$, hence $t=3$. Equality requires $l=\delta-2=s$
		and both successor marks see all columns of $C$. Exchanging
		one of them for $w$ as in Lemma~\ref{E:bipath} yields
		$t\ge l\ge4$, impossible.
		
		Thus $t=1$. We can take $D$ on $C$, replacing an interior
		column by it if necessary. Every missing mark has $D$ as
		its only neighbour on $C$. Orient with $y_1=D$.
		The outside column neighbourhoods of $w$ and $x_1$ are
		disjoint and exhaust the outside columns, since
		$l+(\delta-1)+(\delta-l)=2\delta-1$. Suppose $w$ and a mark
		$x_i$ of $C$ share an outside column $b$. If $x_i$ is next
		to $D$, inserting $w,b$ between them lengthens $C$. Hence
		$1<i<l$. Reverse the cycle if necessary so that $x_{i+1}\ne z$.
		Of the at least $\delta-l\ge2$ outside columns at $x_{i+1}$ choose
		$b'\ne b$. If $b'$ sees $w$, replace $x_i y_{i+1} x_{i+1}$
		by $x_i b w b' x_{i+1}$. Otherwise $b'$ sees $x_1$,
		and the longer cycle
		\[
		D w b x_i\,\overleftarrow C\,x_1 b' x_{i+1}
		\,\overrightarrow C\, D
		\]
		retains $z$. This is impossible.
		
		Let $A,B$ be the marks on and off $C$, and let $Y$ be the
		$\delta-1$ outside neighbours of $w$. Since each mark in $A$
		misses $Y$ and has degree at least $\delta$, it sees all
		$(2\delta-1)-(\delta-1)=\delta$ other columns. Repeating
		the argument for each missing mark forces the same excluded
		set $Y$. Thus $N(b)=Y\cup\{D\}$ for each $b\in B$.
		The terminals see exactly $A$ among the marks. Of the nonmarks,
		$s-1$ see $A$ and $s+1$ see $B$. The latter miss both terminals
		by simpliciality, since no terminal sees a mark of $B$.
		Thus $|B|\ge2$ by independence and minimum degree two.
		Also $|A|\ge2$ since $D$ lies between marks. If a nonmark
		sees a terminal, start at that terminal with this nonmark.
		Order the marks as $A_1,B,A_2$ with $A=A_1\sqcup A_2$
		and both parts nonempty. The $|A|-2$ gaps within $A_1,A_2$
		and $|B|-1$ within $B$ can be filled with distinct remaining
		nonmarks of the corresponding types. This yields length
		$1+s+1+(s-3)=K-1$, impossible. Each terminal therefore has
		exactly $|A|=s-|B|\le s-2$ interior neighbours.
		
	\end{proof}
	
	\section{Proof of the main theorem}\label{sec:proof}
	\subsection{Constructions and the least order}\label{examples}
	We first prove the lower bound for $k\ge5$. In each case we need
	a $2$-connected graph with circumference at most $M$ and one fewer
	high vertex than the proposed threshold. The first example in
	Section~1 supplies $M-1$ high vertices at every order $n\ge2k$.
	
	For the other term, start with an edge $xy$ of $K_{k+1}$.
	Identify the ends of the pieces in Section~\ref{pieces} with $x,y$,
	using disjoint interiors. Fill any remaining places with singletons.
	Since any two pieces have both ends in common, deleting one vertex
	leaves a connected graph. Each of the $k+1$ clique vertices is high.
	Every other vertex has the same degree as in its own piece.
	
	We verify the cycle bound for any such attachment with
	$b_F(x,y)\le k-1$. If a cycle meets two interiors, counting the clique
	minus $x,y$ as one interior, it consists of two $x,y$-paths. At most
	one lies in the clique, so the length is at most $k+(k-1)=M$.
	A cycle in the clique has length at most $k+1$. By
	Section~\ref{pieces}, a cycle in a single attached piece has
	length at most $2b_F(x,y)\le2k-2$.
	
	Let $k=2s+1$ and $n=k+1+tm+r$, where $0\le r<m$. Since $n\ge2k$,
	we have $t\ge1$. Take $t$ ordinary pieces. If $k\ge7$ and $r\ge s+1$,
	replace one by the piece of interior order $m+s+1$. The number of
	high vertices is $k+1+ts+\mathbf1_{\{k\ge7,\,r\ge s+1\}}$.
	For $k=5$, this is $6+2t\ge M-1$.
	
	For even $k\ge8$, \eqref{E:eq:orderpack} supplies the first four terms
	in the maximum in \eqref{E:correction}. For $(t,b,v)=(1,0,s+1)$
	the last construction in Section~\ref{pieces} has $2k+1$ high vertices
	and order $k+1+M+s+1=3k+s+1$.
	For $k=6$, take $t$ full pieces and $b$ arms. In each of the
	following replacements the coordinates count internal vertices and
	marks, respectively.
	\[
	\begin{aligned}
		b=1,\ v\ge3&\qquad (5,2)+3(1,0)\ \longrightarrow\ (8,3),\\
		b=0,\ v=4,\ t\ge1&\qquad (11,5)+4(1,0)\ \longrightarrow\ 3(5,2).
	\end{aligned}
	\]
	Each replacement gains one mark and preserves the order. These are
	exactly the two gains over $tm+ba$ in the row for $k=6$ when $t\ge1$.
	For $t=0$ we have $b\ge1$ and the second replacement is unnecessary.
	
	For even $k\ge6$ we next find the least order at which the
	construction supplies at least $h$ high vertices. To avoid assuming
	the theorem, let $F(n,k)$ denote the proposed value in \eqref{E:target}.
	For fixed $t,b$, the correction $C$ is nondecreasing in $v$. Indeed,
	the first four entries in the maximum, taken together, are
	nondecreasing. When the last entry drops from one to zero at
	$v=s+2$, the preceding entry is one if this value of $v$ is allowed.
	Since $0\le C\le s-2=a-1$, an increase in $b$ cannot decrease
	$ba+C$. At $b=2$ we have $v=C=0$ and $2a=m-1$, so the change to
	$t+1$ also preserves monotonicity. Thus $F(n,k)$ is nondecreasing
	in $n$. The same property for the odd formula follows from the
	increase of $ts$ by $s$ when the remainder returns to zero.
	
	For $k=2s\ge6$ and $h\ge M$, let
	$S(h,k)=\min\{n\ge2k:F(n,k)>h\}$. Divide $h-k-1=Qm+u$ with
	$0\le u\le2a$. We claim that
	\begin{equation}\label{E:inv}
		\begin{aligned}
			S(h,k)&=k+1+QM+R(Q,u),\\
			R(Q,u)&=
			\begin{cases}
				0 & u=0,\\
				s+1+\mathbf1_{\{2\le Q\le s-3\}} & u=1,\\
				m-\min\{Q,a-u\} & 2\le u\le a,\\
				m+a+\varepsilon & u=a+1,\\
				2m-\min\{Q,2a-u\} & a+2\le u\le2a .
			\end{cases}
		\end{aligned}
	\end{equation}
	Since $h\ge M$, the inequality $F(n,k)>h$ is equivalent to
	$tm+ba+C\ge Qm+u$. As $0\le ba+C\le2a=m-1$, no $t<Q$ works,
	and $t=Q$ always works at $b=2$. If $Q=0$, then $h\ge M$ forces
	$u=2a$, attained first at $b=2$. In all other cases $Q\ge1$, so
	the restriction $n\ge2k$ is automatic at $t=Q$.
	
	For $u=0$ take $b=v=0$. For $u=1$ we first try $b=0$.
	No $v\le s$ works. At $v=s+1$ the gain is one precisely when
	$Q=1$ or $Q\ge m-s-1=s-2$. Otherwise $2\le Q\le s-3$ and
	$v=s+2$ works. For $u=a+1$ we need $b\ge1$ since $C<a$.
	At $b=1$ the first gain occurs at $v=a+\varepsilon\le s$.
	
	It remains to consider $u=ba+c$ with $b\in\{0,1\}$ and
	$2\le c\le a$. A smaller value of $b$ cannot suffice. With this
	$b$, a gain of at least $c$ requires both $v-s\ge c$ and
	$Q+v\ge m$. We can also increase $b$ by one and take $v=0$.
	The first possible remainder is therefore
	\[
	bm+\min\{m,\max\{s+c,m-Q\}\}=(b+1)m-\min\{Q,a-c\},
	\]
	as claimed. In particular, if a graph of order $n$ with $h$ high
	vertices contradicts the proposed upper bound, then $F(n,k)\le h$,
	so $n\le S(h,k)-1$ and
	\begin{equation}\label{E:inv:delta}
		\delta=2h-n\ge 2h+1-S(h,k)=k+2-Q+2u-R(Q,u).
	\end{equation}
	
	\subsection{A smallest counterexample}\label{E:sec:reduction}
	We now prove the upper bound. We first treat odd $k\ge7$ and
	even $k\ge10$. Throughout this part $s=\lfloor k/2\rfloor$.
	Suppose the bound fails for a fixed $k$. Among all $2$-connected
	graphs $G$ of order $n\ge2k$ with $c(G)\le M$ and at least as
	many high vertices as the proposed threshold, choose one maximizing
	$(-n,h_k(G),-e(G),d_1,\ldots,d_n)$ in lexicographic order. Here
	$e(G)$ is the number of edges and $d_1\ge\cdots\ge d_n$ are the
	degrees of $G$.
	
	Mark all high vertices. A pair of vertices \emph{separates marks}
	if its deletion leaves at least two components containing marks.
	We first bound the excess $\delta$ of marks over unmarked vertices
	and show that the unmarked vertices are independent and simplicial.
	In the notation of Section~\ref{E:app:tools},
	\[
	h=h_k(G),\quad \ell=n-h,\quad\delta=h-\ell,\quad
	\beta=1+\mathbf1_{\{k\text{ even}\}}/m,\quad
	E=\ell-\beta h,\quad P_k=(k-2)\Delta-2h .
	\]
	Let $g(N)$ be the bound in Corollary~\ref{O:order:local} for odd
	$k$ and in Theorem~\ref{E:order:local} for even $k$, with $g(0)=0$.
	Since we can identify the ends of two pieces or add singletons,
	$g(A+B)\ge g(A)+g(B)\ge g(A)$. The constructions in
	Section~\ref{examples} imply $h\ge M$ and $h>k+1+g(n-k-1)$.
	
	For odd $k$, we claim that
	\begin{equation}\label{O:basic}
		h\ge M,\qquad h>k+1+g(n-k-1),\qquad \delta\ge7.
	\end{equation}
	More precisely,
	\begin{align}
		t=1&:\qquad \delta\ge k,\notag\\
		t\ge2&:\qquad h\ge2k+1,\qquad
		\delta\ge s+4\quad\text{if }h=2k+1.\label{O:basiclarge}
	\end{align}
	Indeed, when $t=1$ in \eqref{O:target}, we have $n\le3k-2$
	and $\delta\ge2M-(3k-2)=k$. When $t\ge2$, the inequality
	$h\ge k+2+ts+\mathbf1_{\{r\ge s+1\}}$ implies $h\ge2k+1$ and
	$\delta\ge k+3-r+2\mathbf1_{\{r\ge s+1\}}\ge7$. If $h=2k+1$,
	then $t=2$ and $r\le s$, so the last bound is at least $s+4$.
	
	For even $k$, let $a=s-1$ and $z=R(Q,u)-2u$ in \eqref{E:inv}.
	Since $n<S(h,k)$, \eqref{E:inv:delta} implies
	\[
	h\ge M,\qquad n\le k+QM+R,\qquad \delta\ge k+2-Q-z.
	\]
	Consequently $W:=k(k+1)+mE(G)=k(k+1)+mn-Mh\le m(z-1)-u$.
	Since $S(M,k)=3k-1$ and $S(2k,k)=3k$, we have
	$\delta\ge2M-(3k-2)=k$ for $n\le3k-2$, $h\ge2k$ for $n=3k-1$
	and $h\ge2k+1$ for $n\ge3k$.
	
	Suppose $\delta\le5$, so $Q+z\ge k-3$. For $u=ba+c$,
	$b\in\{0,1\}$, $2\le c\le a$, we have
	$z=b+\max\{s-c,m-Q-2c\}\le\max\{s-1,k-4-Q\}$.
	Since $k-4-Q<z$, this proves $z\le s-1$. For $u=0$ and
	$u=a+1$ the same bound follows from \eqref{E:inv}. Only $u=1$
	can yield $z>s-1$. In this case $z=s$ and $2\le Q\le s-3$.
	The inequality $Q+z\ge k-3$ forces $Q=s-3$. Thus
	\[
	\begin{array}{ll}
		z\le s-1:&Q\ge s-2\ge3,\quad h\ge k+1+3m\ge3k,\\
		z>s-1:&u=1,\quad z=s,\quad Q=s-3,\quad
		\delta=5,\quad h=(k^2-5k+10)/2\ge3k .
	\end{array}
	\]
	If $\delta\le4$, then $z\le s-1$ and $z=0$ at $u=0$. Hence
	$W\le m(s-2)-1=sm-M$, or $\delta+h/m\ge s+4+3/m$, giving
	\[
	P_k(G)=-2h-(k-2)\delta\le-2m(s+4)-6+k\delta\le-k^2-3k+2 .
	\]
	We have therefore reduced the even case to the following ranges.
	\begin{equation}\label{E:dbound}
		\begin{array}{lll}
			{\rm (I)} &2k\le n\le3k-1,& h\ge M,\quad\delta\ge k,\\
			{\rm (II)}&\delta\le4,& W\le sm-M,\quad P_k(G)\le-k^2-3k+2,\\
			{\rm (III)}& h\ge2k+1,&\delta\ge6\ \text{or}\ (\delta=5,\ h\ge3k).
		\end{array}
	\end{equation}
	We need (III) only for $n\ge3k$. By \eqref{E:eq:orderpack}, for
	$k\ge10$ the proposed threshold is
	\begin{equation}\label{E:rep:goal}
		\max\{M,\ k+2+g(n-k-1),\ (2k+2)\mathbf1_{\{n\ge3k+s+1\}}\}.
	\end{equation}
	The exceptional term in \eqref{E:correction} occurs at $n=3k+s+1$,
	and the fifth piece gives the same count at $n+1$.
	Thus a \emph{replacement}, a packed or exceptional construction
	with order $n'\le n$ and $h_k\ge h$, contradicts
	\eqref{E:rep:goal} after adding $n-n'$ singletons.
	
	It remains to prove the assertion about the unmarked vertices.
	This argument also applies at $k=5,6,8$. If $n\le3k-4$ then
	$(n+k+2)/2\le2k-1\le h$, so He, Li and Yang~\cite[Theorem~1.1]{HLY}
	imply $c(G)\ge2k$. Hence $n\ge3k-3$.
	
	Suppose some unmarked vertex $a$ is not simplicial. Apply the
	reductions in the proof of Theorem~\ref{E:shorter} without
	terminals. Deleting an edge or suppressing a vertex of degree
	two cannot increase the circumference. A transfer from $a$ to $v$ cannot create a
	cycle of length at least $2k$. Such a cycle has an edge $rs$
	disjoint from $\{a,v\}$, hence present before the transfer.
	By \cite[Lemma~3.1(ii)]{LN} its complementary path gives an
	$r,s$-path of length at least $2k-1$ in the original graph,
	which closes with $rs$.
	
	All marks retain degree at least $k$. Only the deletion of $a$
	and $t$ leaves can remove more than one vertex. By the choice
	of $t$ in Claim~\ref{W:ao-cl:simp}, $a$ sees two cut vertices
	and at least $t$ leaves at each. Hence $2(t+1)\le d(a)\le k-1$
	and $n-t-1\ge3k-3-(k-1)/2\ge2k$. The proposed threshold is
	nondecreasing in $n$ by Section~\ref{examples}. Thus each reduction leaves
	a counterexample and improves the chosen tuple, a contradiction.
	Finally, adjacent simplicial vertices have the same closed
	neighbourhood. By $2$-connectivity they have at least two common
	neighbours, so deleting their edge preserves $2$-connectivity.
	If neither is marked, this again contradicts our choice of $G$.
	
	\subsection{Counting contacts and marks}\label{E:sec:second}
	Let $D$ be a connected set containing a mark, with $r\ge3$
	contacts satisfying \eqref{E:ao-gaps}. On the complete graph
	with vertex set $N(D)$ assign weight $b_D(x,y)$ to $xy$.
	Let $W(D)$ denote the minimum total weight of a spanning tree.
	We will bound $W(D)+2\Delta(D)$ from below. We also prove
	$P_k(D)\ge0$ for even $k$ without the extra hypotheses of
	the next claim.
	
	\begin{claim}\label{E:ns:bulk}
		Suppose every connected marked subset of $D$ has at least three
		contacts and all unmarked vertices are independent and simplicial.
		Then $N(D)$ has a partition into $g\ge3$ classes $S_1,\ldots,S_g$ with an integer
		$p\ge2$, where $J_0=k+1-r-p\ge1$ and
		\begin{align}
			b_D(x,y)&\ge p+\mathbf1_{\{|S_i|\ge2\}}+\mathbf1_{\{|S_j|\ge2\}}
			\quad(x\in S_i,\ y\in S_j,\ i\ne j),\label{E:wk:lift}\\
			\Delta(D)&\ge J_0+\mathbf1_{\{p\ {\rm odd}\}}.\label{E:wk:delta}
		\end{align}
		For $h(D)\ge2$,
		\[
		\Delta(D)\ge c:=\lfloor(k-2)/3\rfloor,\qquad
		W(D)+2\Delta(D)\ge2k+r-7.
		\]
		Equality in the tree bound holds exactly when $r=3$ and
		$D=K_l\vee\indep_{k-2-l}$, $2\le l\le M/6$, with the clique
		marked and each contact seeing precisely that clique in $D$.
		For two marks we also have $\ell(D)\ge s$.
		At even $k$,
		\begin{equation}\label{E:wk:cost}
			P_k(D)\ge\max\{k-4,\ (k-2)J_0-(k-1),\ (k-2)J_0-(p+1)-2(r-g)\}.
		\end{equation}
		In particular $h(D)\ge k-1$ then gives $\Delta(D)\ge J_0+2$.
	\end{claim}
	\begin{proof}
		We apply the same block argument to a sequence of smaller
		connected sets, starting with $U=D$. After $j$ steps let
		$z=|N(U)|$, $p=\min_{x\ne y\in N(U)}b_U(x,y)$ and $J=k+1-z-p$.
		Apply Lemma~\ref{E:ao-block} with $u=\beta-1$. We check its
		hypotheses below. In (1) or (2) we stop. In (3) we continue
		with the marked branch $T$ and the rooted trees of
		Lemma~\ref{E:partition}. When $p=2$ the proof of
		Lemma~\ref{E:ao-block} allows us to choose any marked branch
		if one exists. We choose one with at least two marks if possible.
		
		For the cyclic list of roots we maintain
		$\sum_i b_U(x_i,x_{i+1})\le M_j:=M-4j$, which holds at $j=0$
		by \eqref{E:ao-gaps}.
		In a descent, replace all occurrences of the $a\ge2$ discarded
		roots by $v$ and merge consecutive copies. In each run of length $l$, the internal steps and the
		two boundaries save at least $2(l-1)+2=2l$ by extension through
		$U-T$. Thus the sum drops by at least $2a\ge4$.
		Identify the same roots in a minimum spanning tree and retain
		a spanning tree of the resulting graph. We delete $a-1$ edges
		of weight at least two. At least one retained edge meets $v$,
		and its weight drops by at least one by the same extension. Thus
		\[
		W(U)\ge W(T)+2a-1,\quad |N(T)|=z-a+1,\quad
		\Delta(U)\ge\Delta(T)-1 .
		\]
		For $p\ge3$,
		$3(z+p-3)\le zp\le M_j-\mathbf1_{\{p\ {\rm even}\}}$,
		so $J+\mathbf1_{\{p\ {\rm odd}\}}\ge\lceil(k-4+4j)/3\rceil\ge c+j$.
		Since $3(z+p-3)\le2k-1-4j$, we have $J\ge1$ for $k\ge7$
		and $J\ge2$ for $k\ge10$. At $p=2$, the inequality
		$z\le r\le k-2$ implies $J\ge1$. These are precisely the
		hypotheses needed in the block argument.
		Without the extra hypotheses we need only the first step at $U=D$.
		Indeed, at even $k$ a stop implies $P_k(D)\ge(k-2)J-p-1\ge0$
		since $J\ge1$ and $p+J=k+1-r$. After a descent we have $P_k(D)\ge(k-1)-k$
		by \eqref{O:ao-cost3} and \eqref{E:wk:return}, enough by parity.
		
		Write $[f]_U^T=f(T)-f(U)$, with $z=|N(\cdot)|$ in each term.
		Then $[\Delta+z]_U^T,[W+2\Delta-z]_U^T\le2-a$. At even $k$,
		\eqref{E:wk:return} yields
		$[P_k+(k-2)z]_U^T\le2-(k-2)(a-2+\mathbf1_{\{|U-T|>1\}})$.
		
		The process ends because $z$ strictly decreases. At the last
		set let $g=z$ and retain the corresponding value of $p$. Lifting along the
		rooted trees gives \eqref{E:wk:lift}, and
		$\Delta+z\ge k+1-p+\mathbf1_{\{p\ {\rm odd}\}}$ gives
		\eqref{E:wk:delta}. If $p>R=k-r\ge2$, summing the passage bounds
		over the $r$ gaps yields $2R-1\ge g(R-1)+2\mathbf1_{\{r>g\}}$,
		since at least $g$ gaps join different classes and any larger
		class adds at least two. As $g\ge3$, we obtain $R=2$ and $r=g=3$,
		contrary to $k\ge7$. Thus $J_0\ge1$.
		
		Suppose $h(D)\ge2$. Consider the last $U$ with at least two
		marks, using its own $p$. At each step $\Delta$ increases by at
		most one and $W+2\Delta-z$ does not increase. Hence it suffices to prove $\Delta(U)\ge c+j$ and
		$W(U)+2\Delta(U)-z\ge2k-7$ there.
		For $p\ge3$, $\Delta(U)\ge J+\mathbf1_{\{p\ {\rm odd}\}}$
		even if $h(T)=1$, since then $\Delta(T)\ge k-|N(T)|-1\ge k-z$.
		As $W(U)\ge(z-1)p$,
		\[
		W(U)+2\Delta(U)-z-(2k-7)
		\ge (z-3)(p-3)+2\mathbf1_{\{p\ {\rm odd}\}} .
		\]
		Equality at zero requires $z=3$, $p$ even and both tree edges
		of weight $p$. No marked branch can have only two exits.
		For each minimizing pair equality in the stopping proof of
		Lemma~\ref{E:ao-block} requires the split with $a=0$ there.
		The two minimizing pairs share a root, so all three roots see
		the same $l=p/2$ marks and no other vertices of $U$. No branch
		remains, since it would need the third root as an exit. Thus
		$U=K_l\vee\indep_{k-2-l}$ and $6l\le M$ by spacing.
		Equality one step earlier requires $a=2$, loss of one deficit
		unit and deletion of a weight-two edge. Its block interior is
		therefore a single mark $v$ with no other branch. Hence
		$d(v)\le4+l\le4+M/6<k$, so $U=D$.
		Conversely all three weights are $2l$, giving equality.
		
		At $p=2$ the block interior is a single mark $v$ by simpliciality,
		and each marked branch has one mark. For two marks seeing $m,n$
		roots let $a_i$ count how many of the two see root $x_i$.
		If roots seeing distinct marks admit length $d_0\in\{3,4\}$
		or more, then
		$a_i+a_{i+1}\le4b_U(x_i,x_{i+1})/d_0$, so $m+n\le2M_j/d_0$.
		If two branches contain marks, choose one mark in each.
		The path through $v$ allows $d_0=4$. Apart from $v$ the two
		marks have disjoint neighbourhoods in $U$, so by degree they
		need at least $2k-2-m-n$ other vertices. Further branches have
		nonnegative deficit, so $\Delta(U)\ge2k-5-m-n\ge k-4+2j$.
		This suffices with $W(U)\ge2(z-1)$ and $z\ge4$.
		
		If only one branch contains a mark, $U$ has exactly two marks.
		Since the unmarked vertices are independent and simplicial,
		the marks are adjacent and each root sees at least one of them. Take $d_0=4$ if they share an
		unmarked neighbour in $U$, three otherwise. Degree and the
		bound on $m+n$ yield
		\[
		\Delta(U)\ge
		\begin{cases}k-3-\min(m,n)&d_0=4,\\
			2k-4-m-n&d_0=3
		\end{cases}
		\ \ge s-2+j\ge c+j .
		\]
		This two-mark estimate works at any $p$ and gives $\ell(D)\ge s$
		at $j=0$. At $p=2$ two roots see the same unique mark. Removing
		edges of weight at least $d_0$ isolates the $o=m+n-z$ common
		roots and separates the two exclusive types. Consequently
		\[
		W(U)\ge2(z-1)+(d_0-2)(o+\mathbf1_{\{\max(m,n)<z\}})
		\ge\begin{cases}
			z+2\min(m,n)&d_0=4,\\
			z-2+m+n&d_0=3 .
		\end{cases}
		\]
		Both yield $W(U)+2\Delta(U)-z>2k-7$, using $m+n\le2k-4$ at $d_0=3$.
		
		It remains to prove \eqref{E:wk:cost}. For even $k$ return to
		the final set, reached after $j$ steps. The tree bound
		drops by at least two per step, so $2j\le J=J_0+r-g$
		by extending a passage to all roots. Since $j\le r-g$,
		\[
		P_k(D)\ge (k-2)J_0-(p+1)-2j,\qquad p+1+2j\le k+2-g .
		\]
		By \eqref{E:wk:return} this proves \eqref{E:wk:cost} unless
		$J_0=1$ and $a=2$, $|U-T|=1$ at every step. Then $j=r-g\le1$.
		If $p\ge3$, $g+p=k-j$ gives $3(k-j-3)\le gp\le M-4j$,
		impossible. Hence $p=2$ and $h(D)\le1+j\le2$. One mark gives
		$P_k(D)\ge k-4$ by degree, two by $\ell(D)\ge s\ge5$.
		Finally, if $h(D)\ge k-1$, then
		$(k-2)(\Delta(D)-J_0)\ge2h(D)-(k-1)\ge k-1$.
		Since $\Delta(D)$ is an integer, $\Delta(D)\ge J_0+2$.
	\end{proof}
	
	For sharpness join a triangle to the cliques of $k$ disjoint
	copies of the equality graph, marking the triangle and the cliques.
	The marks have degree at least $k$ and induce a $3$-connected graph.
	A cycle meeting the triangle at least twice uses at most three
	paths of length at most $2l$ each. Any other cycle has length
	at most $2l$, by independence outside each clique.
	Three copies give length $6l$, leaving every unused copy
	as an equality example.
	
	\subsection{A pair that separates two marks}\label{O:sec:sep}
	We show that no pair separates marks. Suppose otherwise.
	Every pair is joined by a path of length at least $k$.
	Indeed, if all paths between some two vertices had length at
	most $k-1$, summing Theorem~\ref{W:ao-thm:path} over the
	components at this pair would yield $E(G)\ge-2\beta$, contrary
	to \eqref{O:basic} or \eqref{E:dbound}. Both vertices of any
	pair separating marks are nonsimplicial and hence marked.
	
	Call a component at a pair \emph{balanced} if it forms
	$\excep_k$ with the pair. Since it admits a passage of length
	$k-1$, every path joining the pair outside the component has
	length at most $M-(k-1)=k$. Among pairs separating marks choose
	$X,Y$ for which the longest path between them is shortest.
	In a tie prefer a pair with a balanced component. Let
	$P=v_0\ldots v_B$ be a longest $X,Y$-path with as many marks as
	possible, where $B=k+j$. At least one marked component $U$ of
	$G-\{X,Y\}$ misses $P$. Choose a balanced one if possible.
	Since a passage through $U$ closes with $P$, Theorem~\ref{W:ao-thm:path}
	gives
	\[
	3\le b_U(X,Y)\le M-B=:K_0=k-1-j,\qquad
	\Delta(U)\ge j+\mathbf1_{\{K_0\text{ odd}\}} .
	\]
	In particular $0\le j\le k-4$.
	
	We also need this length bound inside every other component
	off $P$. Suppose $T$ is a connected set in such a component,
	$h(T)>0$ and $N(T)=\{x,y\}$. By $2$-connectivity there are
	disjoint paths from $x,y$ to distinct vertices of $P$, allowing
	trivial paths. Stop them at their first vertices on $P$. Since
	$x,y$ are the only exits of $T$, both paths avoid $T$. They
	extend any passage through $T$ to one between contacts on $P$,
	so \eqref{E:ao-gaps} implies $b_T(x,y)\le k-1$. Since $x,y$
	separate $T$ from $U$, a longest $x,y$-path has length at least
	$B$ and therefore avoids $T$. Closing it with a passage through
	$T$ proves $b_T(x,y)\le M-B=K_0$.
	
	Let $q=\ell(P)$ and let $L$ count the unmarked singletons off $P$.
	Since the other components $D$ off $P$ contain marks,
	$\delta=B+1-2q-L-\sum_D\Delta(D)$. Thus for $\delta\ge5$,
	\begin{equation}\label{E:sep:budget}
		L+2q+\sum_{D\ne U}\Delta(D)\le k+1-\delta\le
		\begin{cases} k-4&k\text{ even},\\ k-6&k\text{ odd}.\end{cases}
	\end{equation}
	By Lemma~\ref{O:tree:odd}, $\Delta(D)\ge0$, with equality
	only for a balanced component. Since the unmarked vertices are
	independent, $P$ has at least three marks. The contacts of a
	balanced component therefore separate marks. Their longest
	path has length $k$, so $B=k$ and the tie rule makes $U$
	balanced. Indeed, a path of length $k$ cannot lie in that piece.
	
	We claim that for $\delta\ge5$ every marked component with an
	internal contact has positive deficit. Otherwise the contacts
	of a second balanced component span at least $k-1$ edges on
	$P$. Thus its pair and $\{X,Y\}$ share one end. Denote the
	pairs by $x,y$ and $x,z$. In $G-x$ each balanced interior has
	only one exit. Hence every $y,z$-path $Q$ there misses both
	interiors, and $2(k-1)+|E(Q)|\le M$. Since $G-x$ is connected,
	$yz$ is a bridge of $G-x$. Add $x$ to both sides and include
	the respective edges $xy,xz$. These graphs are $2$-connected,
	since an excursion into the opposite side can be replaced by
	the corresponding edge even after a vertex deletion. Closing
	with $yz$ and the opposite passage bounds each terminal length
	by $M-1-(k-1)=k-1$. Applying Theorem~\ref{W:ao-thm:path} to
	both interiors leaves at most the three vertices $x,y,z$ in
	the excess, contrary to $\delta\ge5$.
	
	We use indices for the vertices of $P$ and let
	$T_c=N(v_c)\setminus V(P)$. We first estimate $L$ when $B=k$.
	Take contacts $i<j'$ of a marked component $D$ with
	$[i,j']\ne[0,k]$. Suppose that no marked component attaches
	strictly between them. Reverse $P$ if necessary so that $i>0$.
	For $b'=b_D(i,j')$ let $I=[j'-b'+1,j'-1]$. Every $c\in I$
	misses $i-1$. Otherwise we could go from $i-1$ to $c$, back
	along $P$ to $i$, and through $D$ to $j'$, gaining
	$b'-(j'-c)>0$ edges.
	
	For marked $c\in I$ let $A_c$ consist of the other marked
	$d\in I$ with $T_c\cap T_d\ne\varnothing$, and let $a_c=|A_c|$.
	For consecutive marks $c,c+1\in I$ and $d\in A_c$, the edge
	$(c+1)(d+1)$ would allow us to replace $c(c+1),d(d+1)$ by
	that edge and a two-edge path between $c,d$, reversing the
	intervening segment. As this lengthens $P$, all $a_c$ such
	edges are absent. The vertex $c+1$ also misses $i-1$. Since
	it has degree at least $k$ and only $k$ possible neighbours
	on $P$, $|T_{c+1}|\ge1+a_c$. The same argument with predecessors
	yields $|T_c|\ge1+a_{c+1}$. Hence
	\[
	\frac{|T_c|}{1+a_c}+\frac{|T_{c+1}|}{1+a_{c+1}}
	\ge\frac{1+a_{c+1}}{1+a_c}+\frac{1+a_c}{1+a_{c+1}}\ge2 .
	\]
	Each term occurs at most twice and at least $|I|-1-2q$ pairs
	contribute. For a singleton $w$ let $I_w=\{c\in I:v_c
	\text{ marked},\ w\in T_c\}$. Then $c\in I_w$ gives
	$1+a_c\ge |I_w|$, so $\sum_{c\in I_w}(1+a_c)^{-1}\le1$. Thus
	\begin{equation}\label{E:free:interval}
		L\ge\sum_{c\in I\text{ marked}}\frac{|T_c|}{1+a_c}
		\ge |I|-1-2q=b'-2-2q .
	\end{equation}
	
	We next record the restriction on crossing passages. For contacts $a<c'<b<d'$ in alternation take passages
	$Q:a\to b$ and $Q':c'\to d'$ through distinct components,
	of lengths $l,l'$. With $w=(c'-a)+(d'-b)$ we obtain
	\[
	\begin{array}{ll}
		X\overrightarrow P aQb\overleftarrow P c'Q'd'\overrightarrow P Y
		& B-w+l+l'\le B,\\
		a\overrightarrow P c'Q'd'\overleftarrow P bQa
		& w+l+l'\le M .
	\end{array}
	\]
	Consequently
	\begin{equation}\label{crossgap}
		l+l'\le (c'-a)+(d'-b)\le M-l-l',\qquad l+l'\le k-1 .
	\end{equation}
	We can now exclude case (II) of \eqref{E:dbound}. If $j\ge1$,
	then \eqref{E:wk:short} applies to each marked component with
	two contacts. All other terms are nonnegative by
	Section~\ref{E:sec:second}. Subtracting $P_k(P)$ yields
	\[
	(k-1)(j-1)\le P_k(U)\le\sum_{D\text{ off }P}P_k(D)
	\le k(j-2)+2<(k-1)(j-1).
	\]
	Thus $B=k$. Since $W\le sm-M$, subtracting $E(P)$ yields
	$L+(1+\beta)q+\sum_{D\text{ marked}} E(D)\le s-2-1/m$.
	For each marked $D$ use $r,g,d$ of Lemma~\ref{E:partition}.
	A gap between successive contacts in distinct classes is a
	\emph{change}. We have $r\le s$.
	Counting two changes if $g\ge3$ and using the lemma gives
	\[
	\left.\begin{array}{ll}
		2(r-3)+2d\le k & (g\ge3),\\
		2(r-2)+d+1\le k & (g=2,\ r\ge3),\\
		d\le k-1 & (r=2)
	\end{array}\right\}
	\quad\Longrightarrow\quad E(D)>\max\{k-r-d,r-3\}.
	\]
	
	Intervals joining different classes of distinct components
	cannot cross, since \eqref{crossgap} would give $d+d'\le k-1$ and
	$E(D)+E(D')>\max(k+1-r-r',r+r'-6)\ge s-2$ by integrality.
	A shortest change other than the whole path has no marked
	component attaching within, since contacts opposite an
	interior contact must lie in the closed gap, giving a shorter change.
	But \eqref{E:free:interval} implies $L+2q+E(D)>d-2+k-r-d\ge s-2$.
	Thus every marked component attaches only at $X,Y$.
	By Theorem~\ref{E:order:local} and superadditivity,
	$h\le k+1+\sum_D g(|D|)\le k+1+g(n-k-1)$, a contradiction.
	Henceforth $\delta\ge5$.
	
	We now bound the contribution from the successors of the
	$r$ contacts of a marked component $D\ne U$. As in Lemma~\ref{E:thin}, contacts are marked and consecutive
	contacts of $D$ have a mark between them. Call internal marks
	on $P$ seeing no marked component off $P$ ordinary. For contacts
	$x<y$ and ordinary $x+\alpha<y$, $y+\gamma<B$, the exchange
	in \eqref{E:part:next} implies disjoint outside sets and
	\begin{equation}\label{E:sep:sum}
		|T_{x+\alpha}|+|T_{y+\gamma}|\ge2k-B-2=K_0-1
	\end{equation}
	when $\alpha+\gamma\le b_D(x,y)$, or $\alpha+\gamma=b_D(x,y)+1$
	if both positions are next marks. In the latter case the exchange
	gains a mark at equal length. The $r-1$ immediate successors of
	nonlast contacts miss $D$ and no two see a common outside
	component. By \eqref{E:sep:sum} at most one marked successor
	has no outside neighbour. Each other successor is unmarked
	or meets a singleton or a marked component of positive deficit
	distinct from $D,U$. Thus the terms other than $\Delta(D)$ in
	\eqref{E:sep:budget} sum to at least $r-2$. For $r\ge3$ this
	excludes $k=7$, since $\Delta(D)+r-2\ge2>k-6$. Hence $k\ge9$
	whenever $r\ge3$.
	
	For each such $D$ keep the rooted trees of Lemma~\ref{E:partition}
	and apply Lemma~\ref{E:ao-block} with $u=0$. At $z\ge3$ roots let $J=k+1-z-d$ for the least passage
	maximum $d$. If $d=2$ then $J\ge1$ by $z\le r\le k-2$.
	For $d\ge3$, $J\le1$ would give
	$M\ge zd\ge3(z+d-3)\ge3(k-3)>M$ by lifting.
	Stop at either numerical bound of Lemma~\ref{E:ao-block} or
	at two roots. Otherwise pass to the branch in the lemma,
	whose deficit exceeds the present one by at most one.
	Let $g$ be the final number of classes. For $g\ge3$ take
	$p=2\lfloor d/2\rfloor$. An odd $d$ gives an extra unit in
	Lemma~\ref{E:ao-block}, so after at most $r-g$ steps
	\begin{equation}\label{E:sep:three}
		\Delta(D)\ge k+1-r-p,\qquad
		3p+2(r-3)+2\mathbf1_{\{r>3\}}\le 2k-2\quad(p\ge4).
	\end{equation}
	For the second bound count gaps in circular order, including
	the closing gap of length $M$ minus the span of the contacts.
	There are at least three changes. A fourth gives two extra
	units, as does a nonsingleton class by lifting at both ends
	of a run. Round down to an even integer.
	
	At $g=2$ write $c$ for the number of final roots in $D$, $p=d+c$.
	Opposite classes admit length at least $p$, so $2p+2(r-2)\le M$.
	We have
	\begin{equation}\label{E:sep:two}
		\Delta(D)\ge k-1-p+\mathbf1_{\{c=1\}}\ge
		\max(j-c,r-2)+\mathbf1_{\{c=1\}} .
	\end{equation}
	Indeed the final piece has deficit at least $k-1-d\ge j$.
	This suffices for $c=0$. For $c>0$ we have $p\ge4$, so
	$r\le k-3$. Remove the final interior, join its roots and
	unmark the $c$ internal roots. The new edge replaces excursions
	through the removed piece even after a vertex deletion. Hence
	$2$-connectivity and a connected residual interior are
	preserved. The remaining marks retain their degrees, and
	lifting a path through the new edge preserves the spacing bounds.
	
	If there are no marks left, the residual deficit is at least
	$c$. Otherwise we show that it is at least two. When the least
	passage maximum is at least three, this follows from $J\ge2$,
	Lemma~\ref{E:ao-block} and \eqref{O:ao-cost3}. In the other
	case the first block has a single internal vertex $v$. Without
	a marked branch, $v$ is marked and needs $k-r\ge3$ internal
	neighbours. With a marked branch, \eqref{O:ao-cost3} shows that
	deficit at most one requires $v$ marked and its only branch
	of deficit two. Equality in Lemma~\ref{O:tree:odd} at tree
	bound $k-3$ then forbids the new edge, which joins two
	unmarked vertices or an unmarked vertex to a contact.
	Thus restoring the piece and the $c$ marks gives at least
	$(k-1-d)+c-2c=k-1-p$. For $c=1$, equality would leave only
	the originally marked root in the residual interior and force
	the split exception of Theorem~\ref{W:ao-thm:path} in the
	removed piece. The root would have degree at most
	$r+d/2\le r+(k-r)/2<k$, proving \eqref{E:sep:two}.
	
	Since $\Delta(D)+r-2\le k-4$ we have $p\ge4$ for $g\ge3$
	and $p\ge r+1$ for $g=2,r\ge3$. Suppose intervals joining
	different classes of $D,D'$ cross, where $g'=2$.
	By \eqref{crossgap}, $p+p'\le k-1$, so
	\[
	\Delta(D)+\Delta(D')\ge
	\begin{cases}
		2k-2-p-p'\ge k-1 &(g=2),\\
		2k-r-p-p'\ge k-r+1 &(g\ge3).
	\end{cases}
	\]
	In the second case at most one of the $r-2$ successors counted
	earlier can meet $D'$, so the other terms contribute at least
	$r-3$. Both cases contradict \eqref{E:sep:budget}.
	
	We next exclude $g\ge3$. If such components exist, choose $D$
	with $p$ least. By \eqref{E:sep:three}, all terms other than
	$\Delta(D)$ in \eqref{E:sep:budget} sum to at most $p+r-5$.
	Since there are at least three classes, two changes on $P$
	start in distinct classes. Fix two such changes.
	
	We claim that $\Delta(V)\ge p/2$ for every other marked
	component $V$ attaching strictly inside either change.
	Use primes for its parameters.
	If $g'\ge3$, \eqref{E:sep:three} yields
	$\Delta(V)\ge p'/2-\mathbf1_{\{r'=3\}}$.
	Since $p'\ge p$ and both are even, failure requires $p'=p$
	and $r'=3$. In that case $k-2-p\le\Delta(V)\le p/2-1$,
	so $3p\ge2k-2$. By \eqref{E:sep:three}, $3p=2k-2$ and $r=3$. Since $2p>k-1$, \eqref{crossgap} forces all three
	contacts of $V$ into the closed change. This needs length
	at least $2p$, whereas the other change already uses $p$
	and $B=M-K_0<3p$.
	
	For $g'=2$ let $\lambda$ be the length of the change. All contacts
	of $V$ opposite the interior contact lie in the closed change
	by noncrossing. For $c'=2$ that opposite class has at least two contacts.
	On the same side they are at least two steps apart. On opposite
	sides they are at least $2p'$ apart. Thus, for
	$e=\mathbf1_{\{c'=2\}}$, we have $\lambda\ge p'+1+2e$. Thus by \eqref{E:sep:two},
	\[
	2\Delta(V)\ge(k-\lambda+2e)+(j-2e)=B-\lambda\ge p .
	\]
	
	Here and below we use the following count on a cycle $C$ of
	length $M-\eta$ in a graph of circumference at most $M$. Take
	marks $u,v$ at offsets $\alpha,\gamma$ in the open gaps after
	distinct contacts of a component. Suppose it has at least three
	contact classes with passage maxima at least $p$ across classes.
	If no cycle covers $H_{12}$ of Lemma~\ref{shift}, then
	\begin{equation}\label{thirdgap}
		|N(u)\setminus V(C)|+|N(v)\setminus V(C)|
		\ge\max\{1+\eta,p-\max(\alpha,\gamma)\}.
	\end{equation}
	Choose a change starting in a third class. Its length is at
	least $p-\eta$ by closing a passage with the complementary arc.
	Both marks miss its
	first $w=p-\max(\alpha,\gamma)-\eta$ positions if $w>0$, since an
	edge to position $i\le w$ gives length at least
	$|C|+p+1-\max(\alpha,\gamma)-i>M$. Since these positions are consecutive in a single segment,
	Lemma~\ref{shift} implies $d_C(u)+d_C(v)\le |C|-\max(0,w-1)$.
	Subtract this from $2k$ to obtain \eqref{thirdgap}.
	
	Close $P$ by a new path of length $K_0$. Since every cycle
	using the new path has length at most $B+K_0=M$, the resulting
	cycle is longest. For step sum at most the passage maximum,
	$H_{12}$ has more than $M$ vertices, so \eqref{thirdgap} applies.
	If two immediate successors of nonlast contacts are ordinary,
	choose two including any one of outside degree zero. Their
	outside sets account for at least $p-1$ singletons.
	The remaining $r-3$ successors contribute at least one each,
	contrary to $(p-1)+(r-3)>p+r-5$. Thus at least $r-2$
	successors are unmarked or meet a marked component. Let $t$
	count the components $V$ above. Each of them accounts for at
	most one such successor, as does each unmarked vertex of $P$.
	Since $q$ occurs with coefficient two in \eqref{E:sep:budget},
	\[
	r-2+q+t(p/2-1)\le p+r-5
	\quad\Longrightarrow\quad t\le1,\quad q+t\le p-3 .
	\]
	In both changes look for the first ordinary mark. The first
	marks cannot see the same component by exchange, nor can two
	successive marks in one change. Since $t\le1$, the searches
	together skip at most $t$ marks and $q$ unmarked vertices.
	Each change has length at least $p$, so both searches stop
	inside the changes at offsets $\alpha,\gamma$ with
	$\alpha+\gamma\le2+q+t<p$. The $r-2$ successors counted above
	used only unmarked vertices of $P$ or marked components. By
	exchange and \eqref{thirdgap}, the two ordinary marks have
	disjoint outside sets of at least $p-1-q-t$ singletons in total.
	This is impossible since
	\[
	p+r-5\ge r-2+q+t(p/2-1)+(p-1-q-t)\ge p+r-3.
	\]
	
	We are left with two classes. Suppose first that $j=0$.
	If a change is shorter than $P$, a shortest one has no marked
	component attaching inside, by noncrossing. Thus
	\eqref{E:free:interval} and \eqref{E:sep:two} give
	$k-4\ge L+2q+\Delta(D)\ge(p-2)+(k-1-p)=k-3$.
	With no such change all attachments lie in $\{X,Y\}$, already
	excluded. Hence $j\ge1$ and all deficits are positive.
	
	Suppose $r\ge3$. A pair satisfying \eqref{E:sep:sum} would give
	$k-4\ge L+\Delta(D)\ge K_0-1+j-c\ge k-4$. Equality forces
	$q=0$, $c=2$, $L=K_0-1$ and no marked components besides $D,U$.
	But $r\ge4$ then gives three ordinary immediate successors, so
	$2L\ge3(K_0-1)$ by summing over pairs.
	
	Each change contains an ordinary mark. Indeed, a shortest
	change contained in its closure has no internal contact of
	a marked component by noncrossing. It has an internal mark
	by the rule for consecutive contacts. Suppose a change $I$ and another gap $J$
	starting in the opposite class both contain ordinary marks.
	Let $S$ consist of the positions skipped before the first such
	marks at offsets $\alpha,\gamma$. For each marked $V\ne D,U$,
	$S\cap N(V)$ meets at most one class of $V$. Opposite contacts within
	one prefix enclose a change, and across prefixes they cross $I$.
	Thus $|S\cap N(V)|\le r_V-1-\mathbf1_{\{c_V=2\}}\le\Delta(V)$
	by \eqref{E:sep:two} and positivity at $r_V=2$. Consequently
	\[
	\alpha+\gamma=2+|S|\le2+q+\sum_{V\ne D,U}\Delta(V)
	\le k-2-\Delta(D)\le p-1 ,
	\]
	giving the forbidden pair in \eqref{E:sep:sum}.
	Since successive changes would start in opposite classes,
	there is just one change. As $r\ge3$, one class has at least
	two contacts. Orient $P$ so that the change is $(x,y_1)$ with
	second class $Z=\{y_1,\ldots,y_b\}$, $b\ge2$. Each $(y_i,y_{i+1})$
	contains a mark, and every such mark $z$ sees another marked
	component $V$. A contact of $V$ opposite $z$ lies in
	$\{x\}\cup[y_i,y_{i+1}]$ by noncrossing with $[x,y_i],[x,y_{i+1}]$.
	A change inside the closed gap would supply an ordinary mark
	there, so only $x$ is possible.
	Any further first-class contact $x'<x$ gives the forbidden
	crossing $x'<x<y_i<z$. Thus $\{x\}$ is a class of both components.
	
	To count the marks in $D$, make $Z$ a clique in $D\cup Z$.
	Let $R$ be the set of vertices of $D$ in the block containing
	this clique. Every edge into $D$ from $Z$ lies on a passage
	between members of $Z$ and hence belongs to this block.
	By maximality of the block, any path in $D$ with ends in $R$
	lies in $R$. Thus $R$ is connected and each component of
	$D-R$ has just one contact $w$ in $R$. By $2$-connectivity
	its only other contact is $x$. Call it a branch at $w$.
	The final piece lies in a branch since in the absence of $x$
	it has one exit while each vertex of $R$ has disjoint links
	to distinct members of $Z$.
	
	Let $W$ be the nonempty set of roots of marked branches.
	Each root is nonsimplicial and hence marked. Fix such a branch
	$T$ with terminal length $d_T$. For any tree through $R$ with
	leaves in $Z$, join its interior to the root of $T$ by a
	shortest link in $R$, then append a passage of length $d_T$
	to $x$. By \eqref{E:ao-gaps} the original tree has at most
	$k-1-d_T$ edges. A tree with all $b$ members of $Z$ as leaves
	has at least $b$ edges. Since also $d_T\le K_0$,
	Theorem~\ref{W:ao-thm:path} implies
	$\Delta(T)\ge k-1-d_T\ge\max(j,b)$.
	
	Suppose $R-W$ contains a mark. At such a mark $v$ all branches
	are unmarked singletons, say $a_v$ of them. Temporarily unmark $W$ and every $v$ with $a_v\ge d_T$.
	Each such $v$ has at least two singletons, enough to offset
	the decrease of two in the deficit when its mark is restored.
	If no mark remains, one such $v$ together with its singletons
	already contributes $a_v-1\ge d_T-1$.
	Otherwise let $a'=\max a_v$ over the retained marks. In the
	block their degrees are at least $K=k-1-a'\ge b+1$.
	Use the auxiliary terminals of Section~\ref{E:app:tools} on $R$
	with contacts $Z$. For $t_0=\max_{v\in R}|N(v)\cap Z|$ and
	$e=\max(0,t_0-2)$ the new threshold and maximum terminal length satisfy
	\[
	K'=K-e\ge3,\qquad b_F\le k-1-d_T-e=K'-1-(d_T-1-a').
	\]
	Thus Theorem~\ref{W:ao-thm:path} yields temporary deficit at
	least $d_T-1-a'$ on $R$, hence $d_T-1$ with the $a'$ singletons.
	Each restored root decreases the deficit by two, while its
	marked branch contributes at least $b\ge2$. Using the full
	bound for $T$ yields $\Delta(D)\ge(d_T-1)+(k-1-d_T)-2=k-4$.
	Since $\Delta(V)\ge1$, this contradicts \eqref{E:sep:budget}.
	Thus $W$ contains every mark of $R$.
	
	We finish the separating-pair case by counting all pieces
	together. Index by $i$ all marked two-contact components, including $U$,
	and all marked branches. Let $p_i=j$ for the former and
	$p_i=k-1-d_T$ for a branch. Let $f$ be the sum of the sizes of the sets $W$. Each root accounts for at least one branch, in addition to
	$U$. For $f>0$ the distinct components $D,V$ above both occur,
	so there are at least $\max(3,f+1)$ pieces.
	Apply Theorem~\ref{E:shorter} at $K=k$. The deficit off $P$
	is at most $k+j+1-\delta$, sufficient for two-contact pieces
	unless $k$ is even, $j=1,\delta=5$. Then another marked component has deficit at least one.
	If there is none, $h(U)\ge h-k-2\ge m$ implies
	$E(U)=\Delta(U)-h(U)/m\le\Delta(U)-1$. For branches $\Delta(T)\le\Delta(D)+1\le k-4$
	since each other root has a branch of deficit at least two.
	
	Denote the corresponding indices and constants by $I_i,u_i,C_i$, and let
	$I=\sum I_i,e=\sum u_i$, $a=\lfloor m/2\rfloor$, $\rho=m-2a$.
	Since $B_i=\lfloor(m-p_i)/2\rfloor$, the local bound on the
	number of marks in \eqref{E:shorter:index} is at most
	$I_i a+u_i-\lceil I_i(p_i-\rho)/2\rceil$. Only $P$ and the
	$f$ roots can contain further marks. Hence
	\[
	\begin{aligned}
		n-k-1&\ge Im+j+f+\sum_i u_i C_i\ge Im+j+f+es,\\
		h&\le k+1+Ia+e+F,\qquad
		F=j+f-q-\sum_i\lceil I_i(p_i-\rho)/2\rceil .
	\end{aligned}
	\]
	At $I=1$ only $U$ occurs. For $R'=k-j\ge4$,
	$R'-2\le h(U)\le\lfloor(R'-1)/2\rfloor+u_1$ since $h\ge M$.
	At $R'=4$ we have $u_1=0$, so $R'=5,u_1=1,h=M$.
	But $j=k-5$ and $C_1=j+3$ now give
	$n-k-1\ge m+2k-7>2m$. The constructions give
	$g(n-k-1)\ge k-1$, contrary to $h=M$.
	
	For $I\ge2$ we claim $F\le\rho$. Let $t=j-\rho\ge0$.
	Each root has a branch with $p_i\ge2$ and every $p_i\ge j$, so
	\[
	\sum_i\left\lceil I_i(p_i-\rho)/2\right\rceil\ge
	\begin{cases}
		It/2\ge t & (f=0),\\
		\max\{f,\,\max(3,f+1)\lceil t/2\rceil\} & (f>0).
	\end{cases}
	\]
	For $t=0,1$ the second bound is at least $f+t$. For $t\ge3$,
	$\max(3,f+1)(\lceil t/2\rceil-1)\ge t-1$, so it is again at
	least $f+t$. Thus $F>\rho$ requires $t=2$ and the sum of
	ceilings to equal $f+1$. Each piece contributes at least its
	index $I_i$, with equality at $I_i=1$ only if $p_i=j$. This forces $j=2+\rho$, $q=0$ and exactly $f+1\ge3$ pieces, all with
	$I_i=1$, $p_i=j$. Only $U$ has two contacts and all marked
	branches have length $K_0$.
	
	Choose a component with $r\ge3$, orienting $P$ with its singleton
	class $x$ first. Consider all such components with this $x$.
	Between consecutive $y<w$ in any $Z$ each $z$ sees another such
	component $V$. Extend a branch passage through the block to $z$, giving
	$b_V(x,z)\ge K_0+1=k-j$. Since $b_D(y,w)\ge2$,
	\eqref{crossgap} yields
	\[
	k-j+2\le y+w-z-x\le k+j-3
	\ \Longrightarrow\ (y,w)\subseteq [x+k-j+2,x+k+j-3]
	\]
	by the bijection $z\mapsto y+w-z$ of the interior positions.
	Let $S$ be the union of these open integer gaps. We have
	$1\le |S|\le2j-4\le2$. Each $z\in S$ is a contact in another
	set $Z'$ with a consecutive contact at distance at least two.
	All intervening positions belong to $S$. Thus for $z=\min S$
	the other contact must be $z+2$ and $S=\{z,z+1\}$. At $z+1$
	the other contact must likewise be $z-1$. The two gaps belong
	to different components since each contains a contact of the
	other and has no internal contact of its own. Now
	\eqref{crossgap} implies $2+2\le1+1$, proving the claim.
	
	Write $e=2v+u$, $u\in\{0,1\}$, and let $J=I+v$.
	Then $n-k-1\ge Jm+1+us$ and $h-k-1\le Ja+u+\rho$
	since $2s\ge m$ and $a\ge2$. At odd $k$ use $J$ ordinary pieces
	and upgrade $u$ of them. At even $k$ replace two of $J$ arms
	by a full piece and upgrade $u$ remaining arms to type four.
	The respective orders beyond the base are $Jm+u(s+1)$ and
	$Jm+1+u(s-1)$. Only even $k$, $J=2,u=1$ needs the exceptional
	construction. Then $I=2,e=1,f=0$ and $j+C_i\ge s+2$ at the upgrade
	(since $j=1$ gives $p_i=1,C_i=s+1$), so $n\ge k+1+2m+s+2$ as required.
	
	\subsection{A longest cycle containing an unmarked vertex}\label{E:sec:extreme}
	We have shown that no pair separates marks. Since $G$ is
	$2$-connected, after deleting at most two vertices any two
	remaining marks can be joined by a path.
	Bypassing its simplicial unmarked vertices leaves a path on
	marks. Since $h\ge M\ge4$, the marks induce a $3$-connected graph.
	
	We first exclude the range $h\ge M$, $\delta\ge k$, which we call
	(I) for both parities, and the even case (II) of \eqref{E:dbound}.
	In (I) we use only the stated bounds and the properties of the
	reduced graph, so the argument will also apply at $k=5$.
	If all vertices were marked, Dirac's theorem~\cite{Dirac} would imply
	$c(G)\ge\min(n,2k)=2k$. Among cycles meeting an unmarked
	vertex choose a longest $C$ and, subject to this, minimize
	$q=\ell(C)$. Let $B=|C|=M-\eta$. As in \cite[Section~3]{HLY},
	increase the length of one fixed edge of $C$ incident with an
	unmarked vertex by $\eta$, so the adjusted length of $C$ is $M$.
	A replacement preserving this edge cannot increase the length,
	and otherwise yields length at most $M$. Thus \eqref{E:ao-gaps}
	holds. Contacts of one component are nonconsecutive, as replacing
	an edge retains all vertices. Hence all contacts are marked by simpliciality.
	
	Off $C$ each component has $\Delta\ge0$, also $E\ge0$ for
	even $k$, by Section~\ref{E:app:tools}. So $C$ contains at
	least three marks by $\delta\ge k$ or $E(C)\le E(G)<-s-4$.
	Some component off $C$ contains a mark since $h\ge M$.
	For any such $D$ every connected subset containing a mark
	has at least three external neighbours, since no pair separates
	marks. Thus $3\le r=|N(D)|\le k-2$ by Lemma~\ref{O:tree:odd}.
	For $k\ge7$ use the partition in Claim~\ref{E:ns:bulk}, with
	parameters $g,p$ and $J_0=k+1-r-p\ge1$. For $k=5$ take
	$r=g=3,p=2$ and use $\Delta(D)\ge1$ from Lemma~\ref{O:tree:odd}.
	
	We count $\Delta$ in (I) and $P_k$ in (II). Subtracting the
	contribution of $C$ gives the following upper bound on the
	sum over all components off $C$, including singletons.
	\[
	V=\begin{cases}
		k-1-\eta-2q &\text{for }\Delta\text{ in (I)},\\
		k(k-4-\eta)+2-(2k-2)q &\text{for }P_k\text{ in (II)}
	\end{cases}
	\]
	Each term is at least one in (I) and at least $k-4$ in (II).
	
	For immediate successors $u,v$ of distinct contacts of $D$,
	the path $H_{12}$ of Lemma~\ref{shift} contains $V(C)$ and
	the interior of a passage. A cycle covering it would be longer
	than $C$ and would still contain an unmarked vertex. This excludes
	$uv$ and any common component off $C$, since neither successor
	meets $D$. For marked $u,v$, \eqref{thirdgap} yields
	$|N(u)-V(C)|+|N(v)-V(C)|\ge\max\{1+\eta,p-1\}$.
	Thus at most one marked successor has no outside neighbour.
	
	We next bound the sum of two minimum spanning tree weights.
	Take contacts $x,y$ of distinct components $D,D'$ bounding
	an arc of length $a>0$ internally free of both contact sets.
	Use adjusted lengths here and ordinary lengths on a longest
	cycle below, with total length $B_0$.
	List contacts from $y$ to $x$ on the other arc as A for $D$ and
	B for $D'$, B first at ties. Link each A except $x$ to the next
	letter if it is A and to $x$ otherwise. Since every link goes
	forward and only $x$ has no outgoing link, these links form a
	tree. Construct a tree on B in reverse order, rooted at $y$.
	Let $t$ be the number of AB steps and $\sigma$ the total length
	of the BA steps. Then
	\begin{equation}\label{twotrees}
		W(D)+W(D')\le (B_0-a-\sigma)+at,\qquad t\le\min(r,r')-1 .
	\end{equation}
	Indeed AA and BB steps cover their tree edges. For an AB step
	$z,w$, replacing arcs $xy,zw$ by the two passages gives
	$b_D(x,z)+b_{D'}(y,w)\le a+\ell_C(z,w)$
	by the choice of $C$, where $\ell_C$ uses the same adjustment
	as $B_0$. Summing over steps bounds the weights of both trees
	before minimization. Each AB step uses a different A other
	than $x$ and a different B other than $y$, proving the bound
	on $t$.
	
	We show that contacts of distinct marked components cannot be
	consecutive. Suppose contacts of different marked components $D,D'$ are
	consecutive. Use primes for the second component and write
	$R=\max(r,r')$, $l=\min(r,r')$, $Z=k-J_0-J'_0$.
	Then
	\begin{align}
		W(D)+W(D')&\le M+l-3,\label{adjtrees}\\
		2Z&\le4+l-\nu,\qquad
		\nu=\mathbf1_{\{r\ge4\ {\rm or}\ p=2\}}+
		\mathbf1_{\{r'\ge4\ {\rm or}\ p'=2\}}.\label{E:wk:adj}
	\end{align}
	Since the contacts are marked, $a=1$ even for the adjusted
	lengths. At $t=l-1$ there is no AA or no BB step. As $x$
	cannot see $D'$ and $y$ cannot see $D$, the first or last BA
	step then has positive length. Thus \eqref{twotrees} proves
	\eqref{adjtrees}. Every spanning tree on the contacts of $D$
	has at least two edges joining distinct classes. Its weight
	is therefore at least $2(r-1)+2(p-2)$. For $r\ge4,p\ge3$,
	a larger class or a third edge joining classes adds at least
	one by \eqref{E:wk:lift}. At $p=2$ at least one edge has
	weight at least three. Otherwise all contacts would see the
	same unique vertex in $D$, contrary to $2$-connectivity and
	$|D|\ge2$. Applying the same bounds to $D'$ in \eqref{adjtrees}
	proves \eqref{E:wk:adj}.
	
	At the component with $R$ contacts, at least $R-q$ immediate
	successors are marked. At most one has no outside neighbour
	and at most one meets the other component of the pair. Thus
	at least $R-q-2$ further components are needed. In (I),
	$k-Z+R-q-2\le V$, hence
	$2(R+q-1+\eta)\le2Z\le4+l-\nu$.
	Thus $R=l=Z=3$, $q=1$, $\eta=0$, and the pair exhausts $V$.
	Since $\nu\le1$, one side has $p\ge3$. Its three classes are
	singletons, so two of its contacts cannot flank the sole
	unmarked vertex. Orient $C$ so that all three successors are
	marked. They need two distinct components besides their own,
	although only one remains.
	In (II) the last bound in \eqref{E:wk:cost} for both components,
	$g+g'\ge6$ and $p+p'=k+2+Z-R-l$ imply that $P_k(D)+P_k(D')-V$ is at least
	\[
	k(R-Z)+Z-l-5R+16+k\eta+(k+2)(q-1)>0 .
	\]
	Indeed \eqref{E:wk:adj} implies $Z\le3$ for $R\le5$ and
	$Z\le(R+2)/2$ otherwise. In the latter case the expression is
	at least $k(R-2)/2-11R/2+17>0$ since $k\ge\max(10,R+2)$.
	
	We now count the unmarked singletons off $C$. Let $\sigma$
	be their number and fix a marked component $D$. Then
	$J_0+\sigma\le k-1-2q$, with equality only in (I)
	at $\eta=0$ and even $p$. Indeed in (II) \eqref{E:wk:cost} yields
	$(k-2)(J_0+\sigma)-(k-1)\le V
	=(k-2)(k-1-2q)-(k-1)-(1+2q+k\eta)$.
	
	Orient to minimize the number $n_0$ of unmarked successors
	at $D$ and let $N=r-n_0$. If $N\le1$, then $q\ge n_0\ge2$.
	No unmarked vertex is flanked by contacts of $D$. Indeed each
	contact sees a mark of $D$, and the marks in $D$ are connected
	by simpliciality. Replacing the two-edge arc by a passage on
	marks increases the length or decreases $q$ at equal length,
	while retaining another unmarked vertex. Thus the unmarked
	predecessors and successors of contacts are disjoint. By our
	choice of orientation $q\ge2n_0\ge2(r-1)$. We claim that no
	next mark after a contact sees a different marked component.
	Distance one has just been excluded. At distance two through
	an unmarked vertex, place the adjusted edge at another unmarked
	vertex. By \eqref{twotrees} the two
	trees have total weight at most $M+2(l-2)$, so $2Z\le3+2l$.
	Thus the pair contributes at least $k-r-1$ in (I) or $(k-2)(k-r-1)-2(k-1)$ in (II),
	both exceeding $V$ since $q\ge2(r-1)$ and $r\ge3$.
	
	Since $J_0\le k-1-2q$, we have $p\ge2q+2-r\ge3r-2\ge7$. Take the next marks in two changes
	starting in distinct classes. Their steps are at most two,
	so $H_{12}$ has more than $B$ vertices and retains at least
	$q-2$ low vertices. By \eqref{thirdgap} and exchange they need
	$p-2$ distinct singletons, impossible since $J_0+p-2=k-1-r>k-1-2q$.
	
	Thus $N\ge2$. Choose two marked successors including any
	with no outside neighbour. They need $p-1$ singletons together
	and each remaining marked successor needs one more. Therefore
	\[
	k-1-2q\ge J_0+\sigma\ge J_0+p+N-3=k-2-n_0
	\quad\Longrightarrow\quad 1\le q\le2q-n_0\le1.
	\]
	Equality gives $\eta=0$, $q=n_0=1$ and $\sigma=p+N-3$.
	Summing over pairs yields $N(p-1)\le2\sigma$, or
	$(N-2)(p-3)\le0$. Thus $p=2$ for $N\ge3$ by parity.
	For $N=2$, $r=g=3$. Since $n_0=1$ in the minimizing orientation,
	the sole unmarked vertex is both a predecessor and a successor
	of contacts. The resulting two-edge gap again forces $p=2$.
	
	The $N$ outside degrees sum to $N-1$ with at most one zero,
	so they are $0,1,\ldots,1$.
	For origins $x,y$ with total outside count one, every intervening
	contact $z$ has $b_D(x,z)=2$. Otherwise $x^+z^{++}$ and $y^+z^+$
	are absent by exchange, saving an incidence at $z^+,z^{++}$
	in the endpoint count. This would give
	$d_C(x^+)+d_C(y^+)\le B-1$, although the sum is at least
	$2k-1=B$. Since $D$ is connected, a passage maximum of two
	forces both contacts to have the same unique neighbour in $D$.
	Thus all contacts in $[x,y)$ share this neighbour if there
	are at least two. For $N\ge3$
	take origins $w,x,y$ in order with zero at $w^+$. The intervals
	$[w,y)$ and $[x,w)$ overlap at $x$ and cover the contacts.
	For $N=2$ use the interval through the third contact and then
	the two-edge gap through the unmarked vertex. Both force the
	impossible common unique neighbour.
	
	\subsection{The case where no pair separates two marks}
	Section~\ref{E:sec:extreme} excludes (I) and (II). By
	\eqref{O:basiclarge} and \eqref{E:dbound}, it remains to consider
	$h=2k+i$ with $i\ge1$. Combining these bounds with
	\eqref{E:inv:delta}, we obtain
	\begin{equation}\label{E:ns:delta}
		\delta\ge\begin{cases}7&k\text{ odd},\\5&k\text{ even},\end{cases}
		\quad \delta=5\Rightarrow h\ge3k,\qquad
		\delta\ge7\ (i\le5),\qquad
		\delta\ge s+2+2(k-2s)\ (i=1).
	\end{equation}
	Indeed, for even $k$ and $1\le i\le5$, use $Q=1$, $u=i$ in
	\eqref{E:inv} to obtain
	\[
	\begin{array}{c|cccc}
		i&1&2\le i\le s-2&s-1&s\\\hline
		k+1+2i-R(1,i)&s+2&2i+3&2i+2&s+3 .
	\end{array}
	\]
	
	Among longest cycles $C$ maximize first the number of marks
	on $C$ and then $\sum_D h_D^2$. Here $D$ ranges over the $N$
	marked components off $C$, with $h_D$ marks and $\ell_D$
	other vertices. Let $B=|C|=M-\eta$ and $q=\ell(C)$. Let $L$ count the wholly unmarked singletons off $C$. Then
	\begin{equation}\label{E:ns:budget}
		L+2q+\eta+\sum_D\Delta(D)=2k-1-\delta,\qquad
		\sum_D h_D=i+1+\eta+q .
	\end{equation}
	As above, contacts are marked and $3\le r=|N(D)|\le k-2$
	since $C$ has at least $\delta$ marks. Consecutive marks on $C$
	cannot both be contacts of $D$, by substituting a passage on marks.
	
	We first bound $\Delta(D)+\Delta(E)$ when two components have
	nearby contacts. Suppose $h_D,h_E\ge2$ and contacts of $D,E$
	are at distance $a\in\{1,2\}$. Neither component has a contact
	inside this short arc, since contacts of one component are
	nonconsecutive. Use primes for $E$. By Claim~\ref{E:ns:bulk} let
	$c=\lfloor(k-2)/3\rfloor$ and $e=W(D)+2\Delta(D)-(2k+r-7)\ge0$.
	Let $n_0$ count AA and BB steps. Since the list starts with B
	and ends with A, there are $t+1$ BA steps. Substituting
	$r+r'=n_0+2t+2$ in \eqref{twotrees} yields
	\[
	\begin{aligned}
		2(\Delta(D)+\Delta(E))&\ge 2k-13+e+e'+F,\\
		F=r+r'-a(t-1)+\sigma&=4+(2-a)(t-1)+n_0+\sigma .
	\end{aligned}
	\]
	If $t=0$ then $F\ge7$. Otherwise the first and last steps
	each contribute at least one to $n_0+\sigma$ unless tied.
	At a tie, one component sees both ends of the short arc, so
	$a=2$ and this pair has weight two. The equality case in
	Claim~\ref{E:ns:bulk} excludes weight two, so the corresponding
	$e$ or $e'$ is positive. The first and last ties concern
	different components. Therefore
	$e+e'+F\ge6$ and $\Delta(D)+\Delta(E)\ge\lceil(2k-7)/2\rceil=k-3$.
	
	For $a=1$ and even $k$ no endpoint ties occur. If $\max(r,r')\ge4$,
	then $F\ge7$ by \eqref{adjtrees} and $e+e'\ge1$ by the
	equality case. Hence $\Delta(D)+\Delta(E)\ge k-2$. For
	$r=r'=3$, equality at $k-3$ requires $e+e'\le1$. A marked
	branch would have at most two exits. Thus $p\ge3$ since
	$p=2$ without a marked branch leaves only one mark. Also
	$W(D)\ge2p$. Thus
	$1\ge e\ge2(\Delta(D)-J_0)$ forces $\Delta(D)=k-2-p$ and
	even $p$ by \eqref{E:wk:delta}. Likewise for $E$, contradicting
	$k-3=2k-4-p-p'\equiv0\pmod2$.
	
	For $h_D\ge2$, $h_E=1$, $a=1$, use $W(E)\ge2(r'-1)$ and
	$\Delta(E)\ge k-r'-1$ in \eqref{adjtrees} to get
	$2(\Delta(D)+\Delta(E))\ge 2k-7+r-\min(r,r')\ge2k-7$.
	
	Our next aim is to bound $L$ using the neighbours of three
	marks on $C$. Call a mark $u$ on $C$ \emph{ordinary} if it
	meets no marked component off $C$. For such a mark
	$t(u)=|N(u)\setminus V(C)|$ counts singletons in $L$.
	From two contacts of $D$ move $\alpha,\gamma$ steps forward
	in the respective open arcs to $u,v$. A passage of length $b$
	through $D$ gives the path $H$ of Lemma~\ref{shift}. A disjoint
	$u,v$-link of length $l$ off $C$ closes it to a cycle $C'$ with
	\[
	|V(H)|=B+b+1-\alpha-\gamma,\qquad |C'|-B=b+l-\alpha-\gamma .
	\]
	For the next marks $\alpha,\gamma\le2$ and only unmarked vertices
	are skipped. Take a passage on marks. A shared outside component would give
	$b+l\ge4\ge\alpha+\gamma$ and $h(C')>h(C)$, impossible. If $b+1>\alpha+\gamma$, or
	equality holds with a gain in marks, the endpoint count of
	Section~\ref{E:sec:extreme} applies. Each skipped vertex sees
	at most one endpoint by the same exchange.
	
	Take three contacts $x_i$ in cyclic order and marks $u_i$
	at offsets $\alpha_i$ in $(x_i,x_{i+1})$. For each $i\ne j$
	suppose a passage of length $b$ gives
	$|V(H_{ij})|-B=b+1-\alpha_i-\alpha_j\ge2$, or the difference
	is one with $h(H_{ij})-h(C)\ge2$. Even after one omission no cycle
	can cover the remaining vertices. Lemma~\ref{shift} gives
	\begin{equation}\label{E:ns:triple}
		\sum_i d_C(u_i)\le B+3,\qquad
		\sum_i t(u_i)\ge k-2+\eta\quad\text{if all three are ordinary}.
	\end{equation}
	For immediate successors even a passage of length two forbids
	a decrease in rank between adjacent positions of $S_i$, since
	the exchange in Lemma~\ref{shift} then omits nothing.
	Thus the only possible collision has rank three at $j$ and
	rank one at $j+2$. The middle position cannot have any rank,
	since it would have to be both at least three and at most one.
	Let $R_i$ count such collisions in $S_i$. Each adds at most
	one incidence, so $\sum_i d_C(u_i)\le B+3+\sum_i R_i$.
	
	To control these extra terms, suppose $h_D=\min_X h_X\le2$. If replacing $v\in V(C)\setminus N(D)$ by a mark $x$ of $D$
	yields a cycle of the same length, then $v$ is marked by the
	choice of $C$. It sees no other marked component $E$. Indeed,
	$h(D-x)\le1$, so a merger with $E$ would increase $\sum h_D^2$
	by at least
	$(h_D-1)^2+(h_E+1)^2-h_D^2-h_E^2=2(h_E-h_D+1)>0$.
	Thus $v$ is the only mark of its new component. With at most
	$k-2$ contacts it needs at least two neighbours counted in $L$.
	
	Of the $e$ ordinary immediate successors at most one misses
	the outside. For $h_D=1$ the replacement applies to the middle
	vertices of all two-edge gaps. If there are $y'$ such gaps,
	then $B\ge2y'+3(r-y')$, so $y'\ge y:=\max(0,3r-B)$.
	Since the outside sets are disjoint,
	\begin{equation}\label{O:many:single}
		L\ge e-1,\qquad L\ge 2y\quad(h_D=1).
	\end{equation}
	
	For $e\ge3$ choose three such successors $u_i$ with the smallest
	outside degrees. Let $d=\max t(u_i)$, $K=k-2+\eta$,
	$T=\sum t(u_i)$ and $R=\sum R_i$, so
	$T+R\ge K$. Each collision in $S_i$ requires
	$b_D(x_i,x_{i+1})=2$, since a longer passage still improves
	$C$ after one omission. Thus both origins have the same unique
	neighbour $x$ in $D$, which must be marked. The intermediate
	position $v$ sees none of the three successors. On the endpoint
	path $P$ from $u_i$ to $u_{i+1}$ through $x$, the edges
	$v^-u_{i+1},v^+u_i$ close a cycle omitting $v$. Also $v$ cannot be a contact of $D$, since its successor sees
	$u_i$ and successors of two contacts are nonadjacent. Hence
	the replacement argument applies to $v$.
	
	For two omitted positions $y,z$ in one or two successive
	segments choose their order along those segments. Let $a$ be
	the first origin and $c$ the origin just after the last segment,
	$u=a^+$ and $w=c^+$. The weight-two pairs share their unique
	neighbour $x$, and $uy^+,wz^-$ are edges. A link from $z$ to
	$y$ outside $C$ avoiding $x$, even a single edge, would close
	the following path into a longer cycle.
	\[
	y\,\overleftarrow C\,u y^+\,\overrightarrow C\,z^-w\,
	\overrightarrow C\,a x c\,\overleftarrow C\, z .
	\]
	Thus distinct omitted positions have disjoint outside sets.
	By simpliciality none shares a singleton with the three
	successors. Each omitted position needs at least two singletons,
	and each of the other $e-3$ ordinary successors needs at least
	$d$ by our choice of the three. Hence
	$L-T\ge\max\{2R,(e-3)d\}$. With
	$T+R\ge K$ and $e\le K$, this gives
	\[
	L\ge \begin{cases}
		T+2R\ge2K-T\ge2K-3 & (d\le1),\\
		T+R+(e-3)d/2\ge K+e-3 & (d\ge2).
	\end{cases}
	\]
	Thus
	\begin{equation}\label{E:ns:e}
		L\ge k-2+\eta+e-3\qquad(e\ge3).
	\end{equation}
	
	For a fixed orientation write $DE$ if the next mark after a
	contact of $D$ is a contact of $E$. Two such occurrences would
	give two next marks with a common outside component. Thus each
	ordered transition occurs at most once. The \emph{transition
		graph} joins two components if there is a transition either way.
	Let $a_D$ count contacts with nonordinary next mark and $q_D$
	those with unmarked immediate successor. At least $r-a_D-q_D$
	immediate successors are ordinary. We may orient with
	$q_D\le b:=\lfloor q/2\rfloor$, since no low vertex is flanked
	by contacts of $D$.
	
	We need a separate count when the $t\ge3$ marks of $D$
	induce a tree $T$.
	Leaves have at least two contacts, degree-two vertices at least
	one, by $3$-connectivity on marks. Choose any leaves $x,z$.
	Their path extends to distinct contacts, so $r\le k-3$ by the
	tree bound. Let $A$ consist of the other marks sharing an
	unmarked neighbour in $D$ with either leaf. These are tree
	neighbours of the leaves by simpliciality, so $|A|\le2$.
	For each member of $A$ insert one such neighbour along the
	corresponding leaf edge. The insertions are distinct. Thus
	between any two distinct contacts assigned to $x,z$ the
	passage has length at least $m=4+|A|\in\{4,5,6\}$. Write $a_x,a_z$ for the numbers of
	contacts of the leaves. For equal contact sets use spacing.
	Otherwise label each contact by the leaves it sees. Consecutive
	equal labels require a gap at least their size sum, two or
	four. Distinct labels allow different leaves to be assigned,
	so the gap has length at least $m$ and their size sum is at
	most three. Each label occurs in two gap counts. Since the
	labels change at least twice when the sets differ,
	\[
	a_x+a_z\le
	\begin{cases}
		2\lfloor B/m\rfloor &\text{for equal sets},\\
		\lfloor B/2\rfloor-(m-3) &\text{otherwise}
	\end{cases}
	\ \le 2k-2s-m+2 .
	\]
	The leaves therefore see at least $2(k-1)-a_x-a_z\ge2s+|A|$
	unmarked vertices in $D$, with no overlap by simpliciality.
	
	Let $U=V(T)\setminus(\{x,z\}\cup A)$. Since
	$\sum_{v\in U}d_T(v)\le2(t-1)-2-2|A|=2|U|$,
	$U$ sends at least $(k-r-2)|U|$ edges to unmarked vertices in
	$D$ missing both leaves. Each sees at most two marks. If
	$r=k-3$ it sees at most one, since inserting a common neighbour
	on a tree edge, extending to leaves and then to distinct
	contacts gives length at least $5>k-r+1$. Thus we have at least $|U|$ further vertices and
	\[
	\ell_D\ge2s+|A|+|U|=2s+t-2,\qquad \Delta(D)\ge2s-2.
	\]
	
	If $N=1$, the estimate on $\Delta(D)$ and \eqref{E:ns:budget}
	imply $L<k-2$. We will match three marks of $D$ to distinct
	contacts. For $q\le3$, a vertex cover of size at most two in
	the bipartite graph of these incidences would separate the
	remaining marks in $D$ from those on $C$. By $3$-connectivity
	and K\H{o}nig's theorem~\cite{BM} the matching exists. Since no unmarked
	vertex is flanked by two contacts, we can orient $C$ so that
	at most one of these three contacts has an unmarked successor.
	For $q\ge4$ take $x,z$ and a third mark of tree degree at most
	two outside their closed tree neighbourhoods. Such a mark exists
	since $t=i+1+\eta+q\ge6$. Indeed, the union of the two
	closed tree neighbourhoods has at most four vertices. If it
	has four, their degree sum is at least six. Otherwise the sum
	is at least four. In either case the remaining vertices have
	average tree degree at most two, by $\sum_v d_T(v)=2t-2$. The third has a contact
	and both leaves cannot have just two choices, or
	$\ell_D\ge2(k-3)+|U|\ge2k+t-10$, violating \eqref{E:ns:budget}.
	Thus one leaf has at least three choices. Match the third
	mark first, the leaf with fewer choices next, and the remaining
	leaf last. The three origins now give
	passages of length at least three with two marks, or four with
	three marks for $q\ge4$ by nonadjacency. \eqref{E:ns:triple}
	gives $L\ge k-2$, a contradiction.
	
	\subsection{The number of marks in the remaining components}
	We now relate the deficit of $D$ to the outside neighbours
	of its successors. Let $z_D=k-3-\Delta(D)$. When $h_D=2$,
	each mark of $D$ sees
	at least $\max\{2,k-1-\ell_D\}=\max\{2,z_D\}$ contacts by
	$3$-connectivity on marks and the degree bound. In this case,
	if $z_D\ge r-1$, each mark misses at most one contact.
	Since every contact sees a mark, every pair can be matched
	to the two marks. Thus each gap has length at least three,
	so $3r\le M$ and $r\le k-3$. Without a common unmarked neighbour
	in $D$ we get $\ell_D\ge2(k-1-r)$, whence
	$z_D\le2r+1-k\le r-2$. Inserting a common neighbour between
	the two marks therefore yields a passage of length four for
	every pair.
	
	If the marks of $D$ contain a cycle, call $D$ \emph{cyclic}.
	By $3$-connectivity on marks there are three disjoint paths
	on marks from this inner cycle to $C$. Trim the paths so that
	their interiors miss both cycles. Starting with these paths
	and the remaining inner cycle vertices, extend the forest to
	all marks in $D$ without merging trees. Attach remaining contacts as leaves.
	The trees partition the contacts into at least three classes.
	Across classes the longer inner arc gives length at least
	four with at least three marks.
	
	For cyclic $D$ let $p_0$ be the parameter of
	\eqref{E:wk:lift} and take $p=\max(4,2\lfloor p_0/2\rfloor)$,
	with the forest partition when $p=4$ and \eqref{E:wk:lift} otherwise.
	For two marks with $z_D\ge r-1$ take singleton classes and $p=4$.
	In both cases $z_D\le r+p-4$ and across classes we have
	length at least $p$. For ordinary next marks $u,v$ with origins
	in different classes or at least one step of length one, we have
	$t(u)+t(v)\ge p-j$ by \eqref{thirdgap}, where $j$ is the
	larger step. Indeed at step sum three a passage with a mark
	suffices to rule out a covering cycle.
	
	Suppose $a_D\le1$. At least two classes supply ordinary next
	marks, so $L\ge p-2$. Among these marks let $e\ge r-1-q_D$
	be immediate successors. If $e\ge2$, their two smallest outside
	degrees sum to at least $p-1$. The larger is at least $p/2$ by
	integrality. Disjointness therefore gives
	\[
	L\ge p-1+(e-2)p/2\quad(e\ge2),\qquad
	L+\lambda q_D\ge p-1+\lambda(r-3)\quad(1\le\lambda\le p/2).
	\]
	The second inequality also holds for $e\le1$ since then
	$q_D\ge r-2$. Take $\lambda=1,2$ and use $z_D\le r+p-4$ to get
	\begin{equation}\label{oneexit}
		z_D\le L+q_D,\qquad 2z_D\le L+2q_D+p-1 .
	\end{equation}
	For the remaining components set $p=2$. Then $z_D\le r-2$
	by degree for one mark, by assumption for two or by the tree
	estimate. When $a_D\le1$, the first bound follows from $L\ge e-1$.
	If $D$ also minimizes $h_D$ and $h_D\le2$, the second follows
	as well, since $L\ge2e-3$ by \eqref{E:ns:e} for $e\ge3$
	and by $L\ge e-1$ otherwise.
	
	We can now exclude a component $D$ whose marks induce a tree
	on at least three vertices. We have already shown $N>1$ and
	$\Delta(D)\ge2s-2$. Thus \eqref{E:ns:budget} yields
	$L+2q+\sum_{X\ne D}\Delta(X)\le k-4$.
	For $X\ne D$ with $R$ contacts, orient so that at least $R-b$
	immediate successors are marked. At most one misses the outside,
	at most one sees $D$, and the rest need distinct components. Thus
	$R-b-2+\Delta(X)+2q\le k-4$, giving $R+\Delta(X)\le k-2$
	and excluding $h_X=1$, since a sole mark requires
	$\Delta(X)\ge k-1-R$. A transition avoiding $D$ would then
	have two ends of total deficit at least $k-3$ by the nearby
	component bound. But then $a_X\le1$, so \eqref{oneexit} yields
	$k-3=z_X+\Delta(X)\le L+b+\Delta(X)\le k-4$.
	
	We next bound $L$ using six positions on $C$. Choose three contacts $x_i$ of $D$ in cyclic order such that
	$b_D(x_i,x_l)\ge p\ge4$ for $i\ne l$ and the gap after each
	$x_i$ has length at least $p$. In gap $i$ take $u_i,v_i$ at
	offsets $e_i-1,e_i$ with $e_i\ge2$ and $e_i+e_l\le p$ for
	$i\ne l$. On each arc $(x_i,x_{i+1}]$ use the following two
	triples in rank order, with indices modulo three,
	\[
	(v_i,u_{i-1},u_{i+1}),\qquad (u_i,v_{i-1},v_{i+1}).
	\]
	Let $\alpha_r$ be the offset of rank $r$ in either triple.
	For $r<s$ we have $\alpha_r+\alpha_s\le p-\mathbf1_{\{s-r=2\}}$,
	since ranks one and three select one earlier and one later
	vertex of their respective pairs. Thus $|V(H)|\ge B+1$ for the path of
	Lemma~\ref{shift}, excluding adjacency. A collision under
	$(j,r)\mapsto j+r$ omits $s-r-1$ vertices and would give a cycle of order
	\[
	|V(H)|-(s-r-1)\ge B+p+1-\alpha_r-\alpha_s-(s-r-1)\ge B+1 .
	\]
	If the suffix starting at rank one has length $l$, the
	distinct images of its incidences lie in $[3,l+3]$. Thus it
	contributes at most $l+1$. Each earlier position sees at most
	rank one, since an edge to either other rank would close the
	corresponding path after extending it backwards.
	On each arc the two triples together count all six vertices
	exactly once, so
	\[
	\sum_{i=1}^3\bigl(d_C(u_i)+d_C(v_i)\bigr)
	\le 2\sum_{i=1}^3\bigl(|(x_i,x_{i+1}]|+1\bigr)=2B+6 .
	\]
	
	Let $\rho=p-\max_i e_i$ and $S=\{u_i,v_i:1\le i\le3\}$.
	No component $X\ne D$ off $C$ can have two contacts in $S$.
	Within one pair the contacts would be consecutive. Across two
	gaps a passage through $X$ of length at least two and one through
	$D$ of length at least $p$ would form, with the two retained arcs,
	a cycle of length at least $B+p+2-e_i-e_l>B$. If $j$ positions are not
	ordinary marks, then $j\le N-1+q$ and
	\begin{equation}\label{sixpositions}
		\begin{array}{c|cccc}
			j&0&1&2&3\\\hline
			L\ge&2(k-2+\eta)&k-2+\rho&2\rho&\rho .
		\end{array}
	\end{equation}
	Ordinary marks have disjoint outside neighbourhoods. For
	$j=0$, $L\ge6k-2B-6=2(k-2+\eta)$ exceeds \eqref{E:ns:budget}.
	Let $w_i,w_l$ be ordinary marks in different pairs. An edge from
	either to a position of offset $a\le\rho$ in the third gap would
	yield a cycle of length at least $B+p+1-\max_j e_j-a>B$. Hence both
	miss a run of $\rho$ vertices. By Lemma~\ref{shift} for two marks,
	$d_C(w_i)+d_C(w_l)\le B-(\rho-1)$, so
	$t(w_i)+t(w_l)\ge2k-B+\rho-1\ge\rho$.
	For $j=2$ the four ordinary marks split into two pairs across
	gaps, since each gap contains at most two. For $j=3$ at least
	one such pair remains. For $j=1$ take the ordinary
	mark of the incomplete pair and the earlier marks of both others.
	Their offsets have pairwise sums below $p$, so \eqref{E:ns:triple}
	and the remaining pair give $L\ge(k-2+\eta)+\rho$.
	
	Suppose first that every marked component has at least two marks.
	We show that $p\ge4$ forces an outgoing
	transition in either orientation. Suppose instead that $p\ge4$
	and $a_D=0$, so all next marks are ordinary.
	Choose three gaps changing class, starting in distinct classes.
	Let $q_i$ count unmarked vertices inside them, $Q=\sum q_i$
	and $\Sigma=\sum_{X\ne D}\Delta(X)$. Keep their next marks
	and all other immediate marked successors of $D$. At most
	$q-Q$ contacts outside the three gaps have unmarked
	successors, so we retain at least $r-q+Q$ marks in total.
	Since any two steps of length two start in different classes,
	the pair bound permits at most one of the retained marks to have no
	outside neighbour. Choose three retained marks with origins in
	distinct classes, including this exception if it exists. No mark
	is skipped. At $p=4$ the passages contain at least two marks, so
	\eqref{E:ns:triple} applies also when both offsets are two.
	In particular $L\ge k-2+\eta$. Counting the rest and
	using $\Delta(D)\ge k+1-r-p$ in \eqref{E:ns:budget} yields
	\[
	L\ge (k-2)+(r-q+Q-3),\qquad
	2Q\le q+Q\le p+3-\delta-\Sigma .
	\]
	If $\delta=5$ and $\Sigma=0$, then
	$h_D\ge k+1$ and Claim~\ref{E:ns:bulk} saves at least one
	more even after rounding $p_0$ down. Thus $2Q\le p-4$ by parity.
	
	Among the first $2q_i+2\le p-2$ positions of each chosen gap
	at most $q_i$ are unmarked. Thus two consecutive positions
	are marked. Let $e_i$ be the offset of the second vertex in
	the first such pair. Then
	\[
	e_i+e_l\le2Q+4\le p\quad(i\ne l),\qquad
	\rho=p-\max_i e_i\ge p-2Q-2\ge\Sigma .
	\]
	All six positions are marked. Since the row $j=0$ in
	\eqref{sixpositions} is impossible, some other marked component
	$X$ has a contact in one pair. If that contact is at offset one
	or two, the bound for nearby contacts yields
	$L+\Delta(D)+\Delta(X)\ge(k-2)+(k-3)>2k-6$, contrary to
	\eqref{E:ns:budget}. Thus $q>0$, since $q=0$ would force all
	$e_i=2$. If $N\ge3$, then
	$L+2q+\sum_X\Delta(X)\ge k-2+2+3c>2k-6$, again impossible.
	Hence $N=2$. The only other marked component meets exactly one
	of the six positions. The row $j=1$ in \eqref{sixpositions} and
	$\rho\ge\Sigma$ now imply
	$L+2q+\Delta(D)+\Sigma\ge k+\Delta(D)+2\Sigma\ge k+3c$,
	contrary to \eqref{E:ns:budget}.
	
	We next show that $N\ge3$ excludes all transitions. Suppose
	there is a transition and $N\ge3$.
	Let $\varepsilon=\mathbf1_{\{k\text{ even},\,q=0\}}$.
	For each transition edge $DE$ the bound for nearby contacts
	implies $\Delta(D)+\Delta(E)\ge k-3+\varepsilon$. Two disjoint edges contradict
	\eqref{E:ns:budget}, since $\delta+q+\varepsilon\ge6$.
	If an edge misses a component $D$ with $a_D\le1$ in either
	orientation, then \eqref{oneexit} yields
	$L+q+\Delta(D)\ge k-3$. Together with the edge this again
	contradicts \eqref{E:ns:budget}.
	
	Every vertex missed by an edge therefore has degree at least
	two. Pairwise intersecting edges form a star or a triangle,
	apart from isolated vertices. An isolated vertex or a leaf
	missed by an edge is impossible, so only a triangle $X,Y,Z$
	remains. In either orientation each vertex has at least two
	contacts with nonordinary next marks. By uniqueness of each
	ordered transition, these are two distinct departures, and
	reversal also yields two distinct arrivals. The six ordered transitions
	use distinct arcs between successive marks. Indeed the letters
	at opposite ends are disjoint, so sharing an arc would repeat a
	departure or arrival at one contact.
	
	In cyclic order neither $XZ$ nor $ZX$ lies in $(XY,YZ)$.
	Otherwise delete these three short arcs and join the two
	occurrences of each letter by a passage on marks. In the
	order $XY,XZ,YZ$ the retained segments have end letters
	$YX,ZY,ZX$. In the order $XY,ZX,YZ$ they have end letters
	$YZ,XY,ZX$. In both cases these segments form a triangle on
	the letters, hence a single cycle after the passages are added,
	even if a segment is trivial. Each passage replaces at most two edges
	and no mark, improving $C$.
	
	Thus $XY,YZ,ZX$ occur in that order, with $YX\notin(YZ,ZX)$.
	Up to reversing the orientation and exchanging $X,Y$, we have
	$YX\in(XY,YZ)$. Since $XZ\notin(XY,YZ)$, this gives
	$YZ\in(YX,XZ)$, again forbidden.
	
	We conclude that $a_D\le1$ in either orientation. Indeed, at
	$N=2$ each ordered transition occurs at most once, and for
	$N\ge3$ none occurs. Thus $p\ge4$ requires $N=2$. Both bounds in \eqref{oneexit} apply
	since a component with $p=2$ has two marks. If $N=1$, then
	$p=2$ and $h_D=2=i+1+\eta+q$, so $i=1$, $\eta=q=0$ and $e=r$. By \eqref{E:ns:e},
	$L\ge k+r-5$, so \eqref{E:ns:budget} yields
	$z_D\ge r+\delta-7\ge r$, impossible.
	
	Choose $X$ with largest parameter $p$, preferring a cyclic
	component in a tie. Take any $Y\ne X$. Orient separately at
	$X,Y$ to use \eqref{oneexit} with $q_X,q_Y\le b$. By
	\eqref{E:ns:budget} and $\Delta\ge c$ elsewhere,
	\[
	L+2q+\delta-5+(N-2)c\le z_X+z_Y\le L+2b+p-1 .
	\]
	Hence $q\le 2(q-b)+\delta-5+(N-2)c\le p-1$.
	If any component is cyclic then $X$ is cyclic,
	$N=2$ and a transition gives $L<k-2$ by the nearby
	component bound. Each gap changing class has at least two
	internal marks, since otherwise its length is at most four and
	at equality the forest passage gains marks. In each direction
	separately choose three such gaps starting in distinct classes
	and stop at the first ordinary mark in each. At most one search
	skips a mark, and it skips only one since the other component
	cannot meet successive marks. Two offsets must sum to at least $\max(5,p)$. Otherwise
	at $p\ge6$ every endpoint path has at least $B+2$ vertices.
	At $p=4$ it has at least $B+1$ and gains at least two marks,
	since the forest passage adds three and at most one is skipped.
	In either case \eqref{E:ns:triple} contradicts $L<k-2$. The two offsets count two destination
	marks and at most one skipped mark. Thus each direction skips
	at least $\max\{5,p\}-3$ unmarked vertices. In a gap used twice the searches stop at the first
	and last ordinary marks, so the skipped sets are disjoint. Hence
	$q\ge2(\max\{5,p\}-3)\ge p$, a contradiction.
	
	All marked components therefore have two marks.
	If $N\ge3$, then $p=2$ and $(N-2)c\le1$, forcing $N=3$,
	but $i\le5$ gives $\delta\ge7$. Thus $N=2$, so $i\le3$ and
	$\delta\ge7$. The display forces $p=4$ and $q=0$. Now a
	transition gives $L<k-2$, whereas \eqref{sixpositions} at $X$
	with $e_i=2$ gives $j\le1$ and $L\ge k-2$.
	
	It remains to exclude one-mark components. Suppose there are
	$A\ge1$ such components and let $P=N-A$.
	Since $i\ge1$, \eqref{E:ns:budget} requires at least two marks outside $C$. Thus $N\ge2$. If none is cyclic,
	$i=A+2P-1-\eta-q$.
	Choose a one-mark component $E$ with maximum contact count
	$R$. Let $t=k-R$, $z=N+1+b-R$ and $y=\max(0,3R-B)$.
	The sole mark of any one-mark component $F$ has at most $R$
	contacts and hence at least $k-R$ neighbours in $F$. Therefore
	$\Delta(F)\ge t-1$. Substituting in \eqref{E:ns:budget} yields
	\begin{equation}\label{mix:budget}
		L+z+\eta+2q-b+\sum_{X\ne F}(\Delta(X)-1)\le k+2-\delta .
	\end{equation}
	Orient at $E$ so $e\ge R-b-(N-1)=2-z$. By
	\eqref{O:many:single}, $L+z\ge1$. Moreover,
	\[
	\begin{array}{ll}
		z<0: &e\ge3,\quad L+z\ge k-2+e-3+z\ge k-3
		\quad\text{by \eqref{E:ns:e}},\\
		z\ge0,\ t=2: & L+z\ge 2y\ge2(k-5)\ge k-3 .
	\end{array}
	\]
	If $L+z\ge k-3$, \eqref{mix:budget} at $F=E$ forces
	$\delta=5$ and $\Delta(X)=1$ for $X\ne E$. Thus $k$ is even,
	$c\ge2$ and $A=N$. Since $N\ge2$ and $\Delta(X)\ge t-1$,
	we get $t=2$. But $h\ge3k$ now gives
	$k+1\le N\le\sum_X\Delta(X)\le2k-6-2(k-5)=4$.
	Hence $t\ge3$, $z\ge0$ and $L<k-2$.
	
	Suppose $A\ge2$. Omitting two one-mark components $F,G$ gives
	\[
	L+2z+\eta+2(q-b)+\sum_{X\ne F,G}(\Delta(X)-2)\le7-\delta.
	\]
	For $k=7$ we have $L+2q+P\le2$ by \eqref{E:ns:budget},
	since $F,G$ each contribute at least two. Thus the sum is at
	least $-P\ge-2$, and $\delta\ge7$. For $k\ge9$ the sum is
	nonnegative since $c\ge2$. As $L+2z\ge1$ and $2(q-b)\ge2$
	for $q>0$, both cases force $q=0$. If $P=0$, the sum is at
	least $(N-2)(t-3)$. Thus $\delta\le6$, so $k$ is even and
	$i\ge6$ by \eqref{E:ns:delta}. Hence $N=i+1+\eta\ge7$ and
	$t=3$, contradicting
	$L\ge2(k-8)\ge4$ at even $k\ge10$.
	
	Now $P\ge1$. Fix any one-mark $F$ and orient at a component
	$D$ with at least two marks so $q_D\le b$. If two distinct components other than $F$ have total deficit
	at least $k-3$, use this bound in \eqref{mix:budget}.
	Otherwise every transition from $D$ ends at $F$ by the nearby
	component bound, since $q=0$ if $A\ge2$. Use \eqref{oneexit}
	at $D$. With $\nu=\mathbf1_{\{k\ge9\}}$ the respective bounds are
	\[
	\begin{array}{ll}
		L+z+\eta+2q-b+\nu(N-3)\le7-\delta &\text{with a pair},\\
		z+\eta+2(q-b)+\nu(N-2)\le6-\delta &\text{otherwise}.
	\end{array}
	\]
	In the first case use $L+z\ge1$, and in the second use $z\ge0$.
	Both imply $\delta\le6$, hence $k$ is even and $\nu=1$.
	Since $2q-b$ and $2(q-b)$ are at least two if $q>0$, we obtain
	$q=0$ and $N\le9-\delta\le4$.
	Some component is cyclic, since otherwise
	$i\le2N-2\le16-2\delta$, contradicting \eqref{E:ns:delta}.
	A pair as above gives $3\le N\le4$. For a cyclic component choose three gaps changing class, starting in distinct classes, and take $e_i=2$ in \eqref{sixpositions}.
	Since $q=0$, we have $j\le N-1$. As $\rho=p-2\ge2$, \eqref{sixpositions} yields $L\ge4$ for $N=3$
	and $L\ge2$ for $N=4$. The first inequality above would then
	give $10-2N\le L\le5-N$, impossible. Thus no such pair exists for any $F$.
	Only $F$ can meet the six positions if $A=1$. If $A\ge2$,
	even the immediate successors are ordinary since $F$ is arbitrary.
	By \eqref{sixpositions} or \eqref{E:ns:triple} on three
	contacts in distinct classes we get $L\ge k-2$, a contradiction.
	
	\subsection{The cases \texorpdfstring{$k=6$ and $k=8$}{k = 6 and k = 8}}\label{E:small}
	We first prove local bounds for pieces. Here $N=h+\ell$ counts only
	the interior vertices. We will use the first bound also at $k=5$.
	
	Suppose $K\in\{5,6\}$, $h=3$ and $\ell\le4$, and the unmarked
	interior vertices are independent and simplicial. We claim that
	$b_F(x,y)\ge K$. Since $|F|\le9<2K$, the argument in the proof
	of Lemma~\ref{E:bipath} allows us to complete the marks to a clique.
	The terminals see distinct marks, so we may start with $xabcy$.
	Each mark has at least $K-4$ low neighbours. By independence
	and $2$-connectivity, each low vertex sees at least two vertices
	of this path. If a low neighbour $i$ of $b$ sees $a$ or $c$,
	insert it in $ab$ or $bc$. If it sees $x$ or $y$, use $xibacy$
	or $xacbiy$, respectively. This proves the claim for $K=5$.
	
	Suppose $K=6$ and no terminal path has length six or more.
	If a low neighbour $i$ of the middle mark sees a terminal in
	some such order, we may assume $ix\in E(F)$. Take a low
	neighbour $j\ne i$ of $a$. According as $j$ sees $b,c$ or $y$,
	we obtain $xibjacy$, $xibajcy$ or $xibcajy$. Thus $N(j)=\{x,a\}$.
	Since $i$ is simplicial, $xb$ is an edge. Applying the same argument
	to $xbacy$ with $i,j$ interchanged yields $N(i)=\{x,b\}$.
	Now $c$ needs two further low neighbours and $a$ needs one.
	As $\ell\le4$, one of these sees both $a,c$ and extends $xibacy$.
	
	We may therefore assume that in every order the low neighbours
	of the middle mark miss both ends. Each low neighbour of $b$
	then sees $a$ or $c$. Since at least two are available, either
	two distinct ones extend $ab,bc$, or, up to reversal, they all
	have neighbourhood $\{a,b\}$. In the latter case $b,c$ have
	disjoint pairs of low neighbours. To reach degree six, both
	marks must see both terminals. In $xacby$ each low neighbour
	of $c$ must therefore see $a$. We can now insert one vertex from
	each pair in $xbacy$, a contradiction.
	
	For $K=6$ let $Q=5N-11h=5\ell-6h$. We first show that
	$b_F(x,y)\le4$ implies
	\[
	N\le8\ \Longrightarrow\ h\le2,\qquad
	N\le13\ \Longrightarrow\ h\le4.
	\]
	If either implication fails, then $Q\le\max\{40-33,65-55\}=10$. Since $E=Q/5$,
	Theorem~\ref{E:shorter} with $p=1$ yields $N\ge5i+4u$ and
	$h\le2i+u$, where $i\ge1$ and $u\in\{0,1\}$. Thus $h\ge3$
	requires $N\ge9$, and $h\ge5$ requires $N\ge14$.
	
	For $b_F(x,y)\le5$ we claim the following restriction
	\begin{equation}\label{sixbound}
		Q\in\mathcal A:=\{0,3\}\cup\{5,6,7,\ldots\}.
	\end{equation}
	For $\ell\bmod6=0,\ldots,5$ the least elements of $\mathcal A$
	congruent to $5\ell$ modulo six are $0,5,10,3,8,7$, respectively.
	Thus \eqref{sixbound} is equivalent to
	\[
	h\le f_6(\ell):=5\lfloor\ell/6\rfloor
	+2\mathbf1_{\{\ell\bmod6\ge3\}}+\mathbf1_{\{\ell\bmod6\ge5\}}.
	\]
	Since $\mathcal A$ is closed under addition, a counterexample
	of minimum order has connected interior. Since $f_6$ is
	nondecreasing, the tie rules and reductions in the proof of
	Theorem~\ref{E:shorter} apply. The low vertices are therefore
	independent and simplicial. At $p=0$ the split in Theorem~\ref{W:ao-thm:path}
	requires odd $K$, so $\Delta\ge1$ and $h\le2\Delta+3$. Hence
	\[
	Q=5\Delta-h\ge3(\Delta-1),\qquad Q\in\{1,2,4\}.
	\]
	Thus $\Delta\le2$. Since a mark needs degree six, $N=2h+\Delta\ge5$.
	Substitution leaves $(h,\ell)=(3,4),(4,5)$ or $(6,8)$.
	The first case contradicts the three-mark argument, and the
	second contradicts Lemma~\ref{E:bipath}. In the last case
	$E=4/5$, and a terminal path contains at most four interior
	vertices. By Lemma~\ref{E:thin} there is a proper part.
	It admits a passage of length at least three, so its exterior
	length $q$ is one or two.
	
	If $q=1$, its boundary is $x,z$, up to reversal. All the
	interior vertices other than $z$ lie in pieces at $x,z$,
	as in the proof of Theorem~\ref{E:shorter}. Together they
	have terminal length at most four, order $13$ and at least
	five marks, contrary to the bound just proved. Hence every
	proper part has $q=2$. A part whose boundary contains a terminal
	then has terminal length at most three. By the star description
	it has one mark and at least five interior vertices. Remove its
	interior, join its ends and unmark its internal end. The new piece
	still has terminal length at most five, since the new edge can
	be replaced by a passage. But $\ell'\le8-4+1=5$ and
	$h'\ge4>f_6(5)\ge f_6(\ell')$, contrary to minimality.
	If both boundary vertices are internal, the four-cycle argument
	in Theorem~\ref{E:shorter} places all other marks in parts at
	this pair. Each part has at most one mark and needs at least
	five vertices. Thus $h\le2+\lfloor12/5\rfloor=4$, again impossible.
	
	We now turn to the cycle problem for $k=6,8$. Choose a minimum
	counterexample as in Section~\ref{E:sec:reduction}. Then $h\ge M$,
	and the unmarked vertices are independent and simplicial.
	For any vertex set let $Q=m\Delta-h$. For the whole graph let
	$W=k(k+1)+Q(G)$. The rows in Section~1 imply
	\[
	\begin{array}{c|c|c}
		k&\text{possible nonnegative }W&P_k(G)\text{ at most}\\\hline
		6&1,2,4&-46\\8&1,2,3,5,6,9,13&-70
	\end{array}
	\]
	Indeed $n=k+1+tM+r$ and $h=k+2+tm+A_r+d$ for some $d\ge0$.
	Hence $W=mr-M(1+A_r+d)$. For each $r$ the largest possible
	$P_k(G)=(k-2)n-2mh$ occurs at $h=\max\{M,k+2+tm+A_r\}$.
	It suffices to check $t=0,1$, since for $t\ge1$ each further
	period changes this upper bound by $(k-2)M-2m^2=-k$.
	
	The row for $k=6$ also determines the sharp local bound. For $N=11t+r\ge5$,
	$0\le r<11$, the maximum number of marks at terminal length at
	most five is $g_6(N)=5t+A_r$. Indeed, the first larger count gives
	$Q=5r-11(1+A_r)$, whose only nonnegative values are $1,2,4$.
	Each further mark subtracts eleven, so \eqref{sixbound} rules out
	all larger counts. The pieces in Section~\ref{examples} attain
	the bound. For $N<5$ no mark is possible.
	
	Since $mE(G)=W-k(k+1)$, both rows imply $E(G)<-2\beta$.
	If no pair separates marks, choose $C$ as in
	Section~\ref{E:sec:extreme}, with $|C|=M-\eta$ and $q=\ell(C)\ge1$.
	The adjusted gaps imply $E(D)\ge0$ for every component off $C$.
	Hence $E(C)\le E(G)<-2\beta$, so $C$ has at least three marks.
	Since $h\ge M$, some mark lies outside $C$. If a pair separates
	marks, choose $X,Y,P,U$ as in Section~\ref{O:sec:sep}, with
	$B=k+j$, $0\le j\le k-4$ and $q=\ell(P)$.
	Subtracting $P_k(C)=-k(M-\eta)+2mq$ or $Q(P)=-k(B+1)+Mq$
	from the corresponding total yields
	\[
	\sum_{D\text{ off }C}P_k(D)\le
	\begin{cases}10-6\eta-10(q-1)& k=6,\\36-8\eta-14(q-1)&k=8,\end{cases}
	\qquad Mq+\sum_{D\text{ off }P}Q(D)=kj+W .
	\]
	Here $Q(D)\ge0$ by Section~\ref{E:app:tools}.
	
	We next bound the terms in these sums. For $k=8$ consider a
	piece with $N$ interior vertices, $h'\ge1$ marks and terminal
	length at most $7-p$, $1\le p\le4$. If $Q\le14+15p$, the left
	table follows from Theorem~\ref{E:shorter}, with indices $i,u$.
	For a marked component $D$ with $r\ge3$ contacts, let $p$ now
	denote $\min_{x\ne y}b_D(x,y)$ over its contacts. By the tree
	and gap bounds, $r\le k-2$ and $rp\le M$. The right table lists
	the bounds we shall prove for $P_k$ off $C$ and $Q$ off $P$.
	\begin{equation}\label{E:small:multi}
		\begin{array}{c|ccc}
			p&N\ge&h'\le& Q\ge\\\hline
			1&7i+5u&3i+u&4i+20u\\
			2&7i+4u&2i+u+\lfloor i/2\rfloor&19i+13u-15\lfloor i/2\rfloor\\
			3&7i+6u&2i+u&19i+27u\\
			4&7i&i&34i
		\end{array}
		\qquad
		\begin{array}{ccc|rr}
			k&r&p&P_k(D)\ge&Q(D)\ge\\ \hline
			6&3&2&6&8\\
			6&3&3&4&8\\
			6&4&2&2&4\\ \hline
			8&3\le r\le5&2,3&38-6r&11\\
			8&6&2&4&6\\
			8&3&4&8&12\\
			8&3&5&2&9
		\end{array}
	\end{equation}
	The four lower bounds on $Q$ on the left are at least
	$4,19,19,34$, respectively, even when $Q>14+15p$.
	At $i=1,u=0$ each extra vertex adds seven and each missing mark
	adds fifteen to the indicated bound. Thus for $p=1$ either
	$Q=4$ or $Q\ge8$. For $p=2$, $Q\le21$ forces $(N,h')=(7,2)$
	and $Q=19$.
	
	We prove the right table first for $p\le3$. Both weights have
	the form $\lambda\ell-kh$, with $\lambda=k-2$ off $C$ and
	$\lambda=k-1$ off $P$. Apply the block argument of
	Section~\ref{E:app:tools}. After $i$ steps into marked branches
	the tree bound is at most $k-1-2i$, with a drop of at least
	three at each step where the block interior has order at least
	two. Let $z$ be the number of remaining contacts. A marked
	branch has at least two vertices by degree. By $2$-connectivity
	there is a passage of length at least three. Extending it to all
	contacts yields $z+1\le k-1-2i$. Hence $z=2$ after one step
	for $k=6$ or two steps for $k=8$. This is possible only off $P$,
	since no pair separates marks in the cycle case. With two
	contacts the terminal length is at most $k-1-2i$. For $k=6$
	the star bound gives $Q\ge5\cdot5-11=14$. For $k=8$ the left
	table gives $Q\ge19,34$ after one and two steps, respectively.
	
	For $i\ge1$ and $z\ge3$, the cyclic sum is at most $M-4i\le11$
	by the argument in Claim~\ref{E:ns:bulk}. Thus the least passage
	maximum is still at most three. By Section~\ref{W:app:path}
	the block interior $I$ is a singleton, an edge or a star.
	Count each vertex of $I$ together with its branches. A group
	with no mark contributes at least $\lambda$. For a marked
	vertex of block degree $d'$ with no marked branch, at most
	$z-2$ further neighbours are contacts. Thus its group contributes
	at least $\lambda(k+2-z-d')-k$. A group with a marked branch
	contributes at least the weight of that branch minus $k$.
	The branch bounds below, applied from the last step upwards,
	make this at least $\lambda$.
	
	If no branch is marked, the total is at least
	$\lambda(k-z)-k$, except on an edge with $z=k-3$ and both
	ends marked, where it is at least $4\lambda-2k$. For a singleton
	use $d'=2$. On an edge use $d'\le3$ for each end and $z\le k-3$.
	In a larger star we again have $z\le k-3$, since a passage of
	length three extends to a tree and the cyclic gaps are at least
	three. Each leaf has block degree at most two, so its group
	contributes at least $\lambda$. If the centre is marked, the
	leaf contributions cover the corresponding neighbours in
	its degree count. Otherwise one marked leaf alone suffices.
	
	If a branch is marked, the total is at least its weight minus
	$k$, plus $2\lambda-k$ when $|I|\ge2$. On an edge this last
	term comes from the other end. In a larger star a remaining
	leaf suffices if the branch is at the centre. If it is at a
	leaf, the centre and the other leaves contribute at least
	$\lambda(k-z-1)-k\ge2\lambda-k$ by the same degree count.
	
	For $k=6$ a marked branch requires $p=2$, since otherwise its
	tree bound is at most $5-3=2$. It occurs only off $P$ and
	contributes at least $14-6=8$ together with its attachment.
	This proves the first three rows. For $k=8$ a first branch
	with $z=3,4$ contributes at least $\lambda(8-z)-8$ if it
	has no marked branch of its own, and at least $34-8$ otherwise.
	Thus a first branch has $Q\ge19$ off $P$ and $P_8\ge16$ off $C$,
	with $P_8\ge22$ for $z=3$. By \eqref{E:ao-branch}, $z\le r-1$.
	In particular, off $C$ a branch requires $r\ge4$, with $z=3$
	at $r=4$. Subtracting eight on return to $D$ proves the rows
	for $p\le3$, with the stronger bound $P_8(D)\ge22$ at $r=3$.
	For $r=3$ off $P$, $Q(D)\le13$ requires a singleton $I$ and
	a two-contact branch with $Q\le21$, hence $Q=19$. Since even
	one additional unmarked vertex adds seven, $Q(D)=19-8=11$.
	
	For $p=4$ we have $k=8$, $r=3$ and $J=2$. Off $C$ a marked
	branch would have at most two contacts, so none occurs.
	By \eqref{E:wk:return}, $P_8(D)\ge6J-5=7$, hence $P_8(D)\ge8$
	by parity. Off $P$ use Lemma~\ref{E:ao-block} with $u=1/7$.
	Its first alternative yields $Q(D)\ge16$. In the descent
	case every other block vertex with its branches contributes
	at least seven. Indeed a discarded mark has $\lambda_v\ge3$,
	and its branches contribute at least nineteen by
	\eqref{E:ao-cost3} or by their order. Thus $Q(D)\ge19-8+7>13$.
	In the remaining case the split at $a=0$ in that proof
	contributes $7J-p/2=12$. Each discarded mark adds at least
	$19-15=4$ after its degree is counted, and any other branch
	adds at least seven. Hence for $r=3$ and $p\le4$, the only
	values of $Q(D)$ at most thirteen are eleven and twelve.
	
	For $p=5$ all three passage maxima equal five, since their
	sum is at most fifteen. In the auxiliary piece of
	Section~\ref{E:app:tools}, every terminal path through the
	interior lifts to a passage between distinct contacts.
	Its maximum length is therefore at most five and each mark has
	degree at least seven. By Theorem~\ref{W:ao-thm:path} with
	$K=7$ and shortening one, the split is impossible and
	$\Delta\ge2$, $2h\le4(\Delta-1)+6$. Consequently
	$P_8\ge2\Delta-2\ge2$ and $Q\ge5\Delta-1\ge9$.
	
	We first deal with a pair separating marks. We shall prove that
	every marked component off $P$ has two contacts. Recall that
	such a component has maximum passage length at most $k-1-j$.
	If $q=0$ and $D$ has $r\ge3$ contacts, the $r-1$ immediate
	successors of its nonlast contacts are marked. They miss $D,U$,
	no two see the same outside component, and at most one has no
	outside neighbour, by Section~\ref{O:sec:sep}. Hence at least
	$r-2$ further components are needed besides $D,U$. If every
	other marked component attaches at $X,Y$, the first two successors
	are ordinary, so \eqref{E:sep:sum} requires at least $k-j-2$
	unmarked singletons.
	
	Let $k=6$. For $j=2$ the star bound yields $h(U)=1$ and
	$Q(U)\ge14$. Since $h\ge11>9+1$, we need another marked
	component. Its weight is at least four, but $14+4>16$.
	For $j\le1$ we have $11q\le4+6j\le10$, hence $q=0$.
	At $j=0$ three contacts require $Q(D)\ge8>4$. Four contacts
	on a path of length six would force three gaps of length two.
	All four contacts would then have the same unique neighbour
	in $D$, contrary to $2$-connectivity. At $j=1$ a marked
	two-contact component has $\Delta\ge1$ and $P_6\ge0$ by
	\eqref{E:wk:short}, so $2Q=P_6+6\Delta\ge6$. For $r=3$
	we obtain $Q(D)+Q(U)\ge8+3>10$. For $r=4$ two further
	components are needed, so the sum is at least $4+3+2\cdot3>10$.
	
	Let $k=8$ and suppose $D$ has $r\ge3$ contacts. In the rows
	$r=6$ and $p=5$ their span is at least $(r-1)p\ge10$.
	Using the bounds for $U$ and $Q(D)\ge6$ we obtain
	\[
	\begin{array}{c|rrrrr}
		j&0&1&2&3&4\\\hline
		Q(U)\ge &0&4&19&19&34\\
		13+8j-Q(U)\le &13&17&10&18&11
	\end{array}
	\qquad
	15q+6\le 15q+Q(D)\le18 .
	\]
	Thus $q=0$, and for $j=0,1$ the span is at most nine, so
	$Q(D)\ge11$.
	
	For $j=0$ at most two units remain after counting $D$.
	All other components must be marked with two contacts and
	maximum passage length seven, since a singleton contributes
	seven and length at most six requires $Q\ge4$. On $[0,8]$
	any two distinct pairs of span at least seven either cross
	or share an end. A crossing would imply $14\le2$ by
	\eqref{crossgap}. For a shared end the bridge argument in
	Section~\ref{O:sec:sep} yields $E(G)\ge-3\beta$, whereas
	$7E(G)\le13-72$. Thus all these pairs are $X,Y$. The first two
	ordinary successors then require six singletons, a contradiction.
	
	For $j=1$ at most $17-Q(D)\le6$ remains after counting $U,D$.
	At least one further component is needed. Since a two-contact
	component has weight four or at least eight, this forces just
	one further component of weight four, $Q(U)=4$ and $r=3$.
	Hence $W=Q(D)\in\{11,12\}$, contrary to the row for $k=8$.
	For $j=2,4$ at least two components besides $U$ are needed,
	but their weights sum to at least $2\cdot6>11$.
	
	For $j=3$ a second marked two-contact component would require
	$19>18$. Three components besides $U$ would each have weight
	six, forcing $r=6$ and at least four further components.
	Thus exactly two occur, and each marked one has three contacts.
	If one were unmarked, it could supply only one of the three
	singletons required by the ordinary successors. Both are
	therefore marked. Their weights sum to at most eighteen, so
	each has weight nine and $p=5$. On the path of length eleven
	their contact triples have the form $(a,5+b,10+c)$ with
	$0\le a\le b\le c\le1$. These binary triples are ordered
	coordinatewise. The first two successors of a larger triple
	lie strictly after the corresponding contacts of the other
	triple and before its next contacts. Thus they miss both
	components as well as $U$, contrary to \eqref{E:sep:sum}.
	
	Thus all marked components off $P$ have two
	contacts. Take their pieces on a common terminal pair $x,y$,
	include $xy$ and attach each unmarked singleton to both ends.
	The resulting piece has
	\[
	b_F(x,y)\le m-j,\quad N=n-k-1-j,\quad h'=h-k-1-j+q\ge1,\quad
	Q=mN-Mh'=kj+W-Mq .
	\]
	If $j=0$, the bound $g_6(N)$ proved above or
	Theorem~\ref{E:order:local} for $k=8$ implies
	$h\le k+1+tm+A_r$, a contradiction. If $j\ge1$, then
	$Q\le kj+W\le m(k-6)+Mj$, so Theorem~\ref{E:shorter}
	applies with $p=j$. For $k=6$ only $j=1$ remains and
	$N\ge5i+4u$, $h'\le2i+u$. For $k=8$ use \eqref{E:small:multi}.
	
	For $i\ge2$ both sets of bounds imply
	\[
	N+j\ge im+1+(s+1)u,\qquad j+h'\le ia+1+u .
	\]
	To realize at least $h-k-1\le j+h'$ marks on $n-k-1=N+j$
	vertices, first take $i-2$ arms. For $u=0$ one full piece
	adds $2a+1$ marks on $2m+1$ vertices. For $u=1$ use three
	arms for $k=6$ or two copies of $(10,4)$ for $k=8$. These add
	$2a+2$ marks on $2m+s+2$ vertices. Fill the remaining places
	with singletons. The resulting packing contradicts Section~1
	by the formula for $g_6$ or \eqref{E:eq:orderpack}.
	
	For $i=1$, since $h\ge M$ we need $j+h'\ge k-2$.
	The same bounds leave only $(k,j,u)=(6,1,1)$ or $(8,3,1)$.
	In the first case $j+h'\le4$ and $N+j\ge10$, so two arms
	suffice. In the second $j+h'\le6$ and $N+j\ge16$, so one
	full piece suffices. This excludes a pair separating marks.
	
	We now work on $C$. Call two marked components neighbours
	if two consecutive vertices of $C$ are contacts, one of each
	component. Let $W(D)$ denote the minimum tree weight on the
	contacts of $D$, as in Section~\ref{E:sec:extreme}. A tree
	whose edges all have weight two would force all contacts
	to see the same unique vertex, contrary to $2$-connectivity. Thus by \eqref{adjtrees},
	\[
	W(D)\ge\max(2r-1,(r-1)p),\qquad
	W(D)+W(D')\le M+\min(r,r')-3\quad\text{for neighbours}.
	\]
	For $k=6$ these inequalities force $r=r'=3$ and $\min(p,p')=2$
	for neighbours. Their combined weight in $P_6$ is at least
	$6+4=10$, while the upper bound is $10-6\eta-10(q-1)$.
	Hence $\{p,p'\}=\{2,3\}$, $q=1$, $\eta=0$ and no other
	component occurs. For $p=3$ the unique low vertex cannot lie
	between two contacts. Orient $C$ so that all three successors
	of these contacts are marked. At least two distinct components
	other than $D$ must meet them, a contradiction.
	
	For a marked component $D$ let $A$ count its neighbours.
	Orient $C$ to minimize the number $n_0$ of unmarked immediate
	successors of its contacts. The bounds on $\sum P_k(D)$
	imply $q=1$ for $k=6$ and $q\le3$ for $k=8$. For $q\ge2$ no low
	vertex lies between two contacts of $D$, by
	Section~\ref{E:sec:extreme}. Counting both orientations gives
	$2n_0\le q$. Thus $n_0\le1$, and if $q=n_0=1$ the unique
	low vertex lies between two contacts, so $p\le2+\eta$.
	
	Let $e$ count the ordinary immediate successors. Since no two
	successors see the same outside component, $e\ge r-n_0-A$.
	Their outside neighbours are distinct unmarked singletons.
	Let $L$ count all unmarked singletons off $C$. By the endpoint
	count in Section~\ref{E:sec:extreme}, every pair of ordinary
	successors needs at least $\max\{1+\eta,p-1\}$ such neighbours.
	Thus $L\ge e-1$, and summing over pairs yields $L\ge e$ when
	$e\ge2$ and $\eta\ge1$.
	
	When $\eta=0$, we also have $L\ge e$ if $e\ge3$, or if
	$e=2$, $A=0$ and $q=n_0=1$. Indeed equality $L=e-1$ forces
	outside degrees $0,1,\ldots,1$. By Section~\ref{E:sec:extreme},
	if $x,y$ are origins of successors of total outside degree one,
	all contacts in $[x,y)$ have the same unique neighbour in $D$
	whenever this interval contains at least two contacts.
	For $e\ge3$ take origins $w,x,y$ in order with zero at $w^+$.
	The intervals $[w,y)$ and $[x,w)$ overlap and cover all contacts.
	For $e=2$, $A=0$ and $q=n_0=1$ there are three contacts.
	Use the interval through the third contact and the gap of
	length two through the low vertex. In either case all contacts
	see the same unique vertex, a contradiction. Thus for $k=6$,
	$A=0$ and $L\ge r-1$. But
	$P_6(D)+4L\ge\min\{4+8,2+12\}>10$.
	
	It remains to treat $k=8$. We first show that $r=4$ and
	$P_8(D)=14$ imply $W(D)\ge8$. A sole mark would need at
	least four low neighbours, giving $P_8(D)\ge16$. Thus $D$
	has at least two marks. A tree of weight at most seven has at
	least two edges of weight two. They cannot meet, since three
	contacts with the same unique neighbour would separate marks
	upon deletion of that neighbour and the fourth contact.
	If the two edges are disjoint, all contacts together see
	only two vertices in $D$. These are marks by simpliciality
	of the low vertices, and deleting them would separate any
	further mark from $C$. Hence $h(D)=2$ and $6\ell(D)-16=14$,
	so $\ell(D)=5$. Each mark sees at most two contacts and
	needs at least three of these five low neighbours. A common
	neighbour yields a passage of length four between the pairs,
	so their tree has weight at least $2+2+4=8$.
	
	For $p=4,5$ we have $r=3$ and $W(D')\le15-2p$ for each
	neighbour $D'$. By the preceding bound, parity and
	\eqref{E:small:multi},
	\[
	\begin{array}{c|rrrrr}
		p&P_8(D)\ge&W(D')\le&r'\le&P_8(D')\ge&P_8(D)+P_8(D')\ge\\\hline
		4&8&7&4&16&24\\
		5&2&5&3&22&24
	\end{array}
	\]
	In either row two neighbours would exceed the upper bound
	of $36$. If $A=0$, two ordinary successors already imply
	$P_8(D)+6L\ge P_8(D)+6(p-1)\ge24$. Thus in all cases
	$24\le36-8\eta-14(q-1)$, so $q=1$ and $\eta\le1$.
	Since $p>2+\eta$, we have $n_0=0$. For $A=1$ two ordinary
	successors now require at least $24+6(p-1)>36$ in total.
	For $A=0$ summing over the three pairs yields
	$P_8(D)+6L\ge P_8(D)+6\lceil3(p-1)/2\rceil\ge38>36$.
	
	Hence $p\le3$ for every component. Choose $D$ with $r$ maximum.
	If a neighbour had at least five contacts, the two trees would
	have total weight at least $2r+2r'-2>12+\min(r,r')$.
	Thus every neighbour has $P_8\ge14$. Since $L\ge e-1\ge r-2-A$,
	\[
	36-14(q-1)-8\eta\ge38-6r+14A+6(r-2-A)=26+8A .
	\]
	It follows that $q=1$, $A\le1$ and $\eta\le1$. If $\eta=1$,
	then $A=0$ and $L\ge r-1$, so the lower bound rises to
	$32>28$. Hence $\eta=0$.
	
	Suppose $A=1$. The last display leaves at most two units.
	A third marked component needs at least four and each extra
	singleton needs six. Thus $L=r-3=e-1$, $n_0=1$ and $e\le2$
	by the interval argument above. In particular $r\le4$.
	Three contacts would require $P_8\ge22$, so both components
	have four contacts and $L=1$. Their weights are even, each at
	least fourteen and together at most thirty. Choose one of
	weight fourteen as $D$. The same count gives $n_0=1$, $e=2$.
	The two ordinary origins divide the contacts into two intervals,
	each including its starting origin and excluding the other.
	In each interval containing at least two contacts, all see
	the same unique neighbour in $D$. As $h(D)\ge2$, no interval
	can contain three contacts. Both intervals therefore have
	size two. The contact preceding the low vertex is not an
	ordinary origin. Hence the contacts on either side of that
	vertex lie in different intervals. Their gap has length two,
	so they too see the same unique neighbour, a contradiction.
	
	We conclude that $A=0$. Thus $L\ge r-1$ and $P_8(D)+6L\ge32$.
	Another marked component would have weight at most four, so
	it would have six contacts. By maximality $r=6$, but then
	$6L+4+4\ge30+4+4>36$.
	
	If $h(D)\ge3$, the $3$-connectivity of $G[H]$ yields three
	disjoint paths on marks from $D$ to $C$. Stop each at its first
	contact. Their last edges match three distinct marks of $D$
	to three contacts. When $n_0=1$, replace the contact preceding
	the low vertex, if used, by the one following it. Both have
	the same unique neighbour in $D$, so the new contact was unused.
	All three successors are now ordinary. Any pair of their origins
	admits a passage of length at least three, since the matched
	vertices are distinct and $D$ is connected. As $|C|=15$ and
	the offsets are one, \eqref{E:ns:triple} yields $L\ge6$,
	contrary to $6L+P_8(D)\le36$.
	
	Finally $h(D)\in\{1,2\}$. From $6\Delta(D)-2h(D)\ge38-6r$
	we obtain $\Delta(D)\ge7-r$ by integrality. Thus
	$\Delta(D)+L\ge6$, $h=14+h(D)$ and $n\ge21+2h(D)$.
	The row for $k=8$ requires at least $T(23,8)=16$ marks
	in the first case and $T(25,8)=17$ in the second. Both
	contradict the choice of $G$.
	
	\subsection{The cases \texorpdfstring{$2\le k\le5$}{2 to 5}}\label{E:degsmall}
	For $k=2$, a longest cycle in a graph of order at least four
	cannot be a triangle. Indeed $2$-connectivity supplies a passage
	through an outside component between two vertices of the triangle.
	Replacing their edge by this passage extends the cycle.
	
	For $k=3$ let $n\ge6$ and let $C$ be a longest cycle of length
	at most five. An edge of $G-C$ extends by two disjoint links
	to a passage of length at least three. Since the shorter arc
	has length at most two, this would extend $C$. Hence $G-C$ is
	independent. Since consecutive neighbours would also extend $C$,
	each $x\notin V(C)$ satisfies
	$2\le d(x)=|N(x)\cap V(C)|\le\lfloor |C|/2\rfloor\le2$.
	Thus $h\le|C|$. If $|C|=5$, label $C=012340$ with
	$N(x)=\{0,2\}$. A third neighbour of $1$ would yield a path
	$P$ to $3$ or $4$ of length one or two, internally disjoint
	from $C\cup\{x\}$. Indeed an outside neighbour has its second
	neighbour on $C$, and this cannot be $0$ or $2$. By reflection
	take the endpoint to be $3$. Then $0x21P340$ has length
	$5+|E(P)|>5$. Thus $d(1)=2$ and $h\le4$. Together with the
	$K_4$ construction of Section~1 this proves $T(n,3)=5$.
	
	For $k=4$ fix an edge $xy$ in $K_5$. For each new triple
	$z,u,v$, join $z$ to $x,y$ and each of $u,v$ to $x,z$. Join any
	remaining vertices only to $x,y$. Each triple adds one high
	vertex. The graph is $2$-connected, since each added piece
	is $2$-connected with $xy$ present. The maximum terminal
	lengths in the clique and in a triple are four and three,
	respectively. Hence $h=5+\lfloor(n-5)/3\rfloor$ and the
	circumference is seven.
	
	Conversely suppose every cycle has length at most seven.
	For a component $D$ off a longest cycle or a longest path with
	prescribed ends, let $r=|N(D)|$ and $b=\max_{x\ne y\in N(D)}b_D(x,y)$.
	By \eqref{E:ao-gaps} with $M=7$ every tree through $D$ with
	leaves among its contacts has at most three edges. If $D$
	contains a high vertex, it cannot be a singleton, since its
	incident edges would form a star with at least four edges.
	By $2$-connectivity two distinct contacts see distinct vertices
	of $D$, so $b\ge3$. Extending a longest passage to all contacts
	yields $3\ge b+r-2\ge r+1$. Thus $r=2$, $b=3$, and the star
	argument of Section~\ref{W:app:path} implies $h(D)=1$, $|D|\ge3$.
	
	Choose a longest cycle $C$ minimizing the high count on it.
	If a component $D$ off $C$ contains a high vertex, its
	attachments $x,y$ satisfy $b_{G-D}(x,y)\le7-b_D(x,y)=4$
	by closing a path through $D$. Otherwise $h\le|C|\le7$,
	and $h\le6$ suffices since $n\ge8$. At $h=7$ every
	seven-cycle consists of high vertices. Take any $D$ off $C$.
	All attachment gaps have length at least three, as replacing
	a shorter gap yields a cycle of length at least seven through
	a low vertex. Thus $2\le r\le\lfloor7/3\rfloor=2$. A longest
	passage between the contacts $x,y$ has length $b_D(x,y)\le3$
	by the tree bound. Closing it with any $x,y$-path outside $D$
	produces a cycle through a low vertex, so
	$b_{G-D}(x,y)\le6-b_D(x,y)\le4$.
	
	An $x,y$-path uses either $D$ or $G-D$. In both cases above
	a longest such path $P$ in $G$
	therefore has $s=|V(P)|\le5$. Each marked component off $P$ uses at least three vertices for its one mark. Thus
	$h\le s+\lfloor(n-s)/3\rfloor\le5+\lfloor(n-5)/3\rfloor$.
	
	For $k=5$ the lower bound follows from Section~\ref{examples}.
	We first prove two upper bounds for a piece with $N$ interior
	vertices and $h$ marks at threshold five. We claim that
	\[
	b_F(x,y)\le3\ \Longrightarrow\ h\le\lfloor N/4\rfloor,
	\qquad
	b_F(x,y)\le4\ \Longrightarrow\ h\le2\lfloor N/4\rfloor .
	\]
	For the first implication each marked component has at least
	four vertices by degree and at most one mark by the star
	description in Section~\ref{W:app:path}.
	
	For the second choose a smallest counterexample with the
	tie rules of Theorem~\ref{E:shorter}. Its interior is connected
	by superadditivity, and the same reductions leave the unmarked
	vertices independent and simplicial. Since $\excep_5$ satisfies
	the bound, we may exclude the split. Let $N=4i+r$, $0\le r\le3$.
	Since $h\ge2i+1$, Theorem~\ref{W:ao-thm:path} implies
	\[
	1\le N-2h\le r-2\le1,\qquad h\le4(N-2h)=4 .
	\]
	Hence $N=4i+3\ge4$ and $h=2i+1\le4$, forcing $(N,h)=(7,3)$.
	The three-mark argument of Section~\ref{E:small} at $K=5$
	gives $b_F(x,y)\ge5$, a contradiction.
	
	Now choose a counterexample as in Section~\ref{E:sec:reduction}
	with $n=6+4t+r$, $0\le r<4$. Since $n\ge10$, we have $t\ge1$,
	$h\ge7+2t\ge9$ and $\delta=2h-n\ge8-r\ge5$. As the threshold
	is nondecreasing, the same reduction makes the unmarked
	vertices independent and simplicial.
	
	By case (I) of Section~\ref{E:sec:extreme}, a pair separates
	marks. Choose $X,Y,P,U$ as in Section~\ref{O:sec:sep}, with
	preference for a balanced component. The argument for balanced
	components uses only $\delta>3$. Here $B=5+j$, $j\in\{0,1\}$,
	and the first inequality in \eqref{E:sep:budget} yields
	$L+2q+\sum_{D\ne U}\Delta(D)\le6-\delta\le1$, where the sum
	is over marked components off $P$. Thus $q=0$. Any marked
	component $D$ with an internal contact has $\Delta(D)\ge1$,
	so it is unique among such components and $L=0$.
	If $D$ had three or more contacts, the first two successors
	would be ordinary with empty outside neighbourhoods. This
	contradicts \eqref{E:sep:sum}, which at unit steps uses only
	maximality of $P$.
	
	For $j=1$ every marked component now has maximum terminal
	length at most $K_0=3$ by Section~\ref{O:sec:sep}. For $j=0$
	a component with an internal contact would be unique, so
	\eqref{E:free:interval} would imply $0=L\ge b'-2-2q\ge1$.
	Thus all marked components in this case attach at $X,Y$ and
	have maximum terminal length at most four. Summing the two
	local bounds gives
	\[
	h\le\begin{cases}
		7+\lfloor(n-7)/4\rfloor\le7+t & (j=1),\\
		6+2\lfloor(n-6)/4\rfloor=6+2t & (j=0),
	\end{cases}
	\qquad h<7+2t .
	\]
	
	This completes the proof of Theorem~\ref{main}.\hfill$\square$
	
	\section{Discussion}\label{discussion}
	For $k\ge4$ the first increase occurs at $n=3k-1$. In fact
	\[
	T(n,k)=2k-1\quad\Longleftrightarrow\quad 2k\le n\le3k-2,
	\qquad T(3k-1,k)=
	\begin{cases}2k&k\text{ even},\\2k+1&k\text{ odd}.\end{cases}
	\]
	Indeed, in this interval $t=1$ in part (ii) of
	Theorem~\ref{main} and $(t,b)=(0,1)$ in part (iii).
	The second entries in the two maxima are at most $k+3+s$
	and $k+3+a$, respectively, both at most $M$. At $3k-1$
	the odd formula has $(t,r)=(2,0)$ and the even formula has
	$(t,b,v)=(0,2,0)$. Monotonicity now proves the assertion.
	For $k=4,5$ it follows directly from part (i).
	
	The factor $\mathbf1_{\{t+v\ge m\}}$ limits the exchange of
	pieces. To gain $v-s$ marks by this exchange we need $m-v$
	full pieces. At small orders two other constructions account
	for the last two terms of \eqref{E:correction}.
	For example at $k=14$ and $n=78$ we have $t=2,b=0,v=9$.
	The correction is one, whereas the eventual correction is two.
	
	\subsection{The relation between paths and cycles}
	For $k\ge4$ let $g_k(N)$ be the maximum number of
	interior vertices of degree at least $k$ in a $2$-connected
	graph with two ends, $N\ge1$ interior vertices and maximum
	terminal length at most $k-1$.
	
	For odd $k\ge7$, Corollary~\ref{O:order:local} and
	\eqref{O:target} imply
	\[
	T(n,k)=\max\{2k-1,k+2+g_k(n-k-1)\}.
	\]
	For $k=5$ the same identity holds with $g_5(N)=2\lfloor N/4\rfloor$,
	by Section~\ref{E:degsmall} and the ordinary pieces. For even
	thresholds there is one exceptional order for each $k\ge10$.
	\begin{cor}\label{E:bridge}
		For every even $k\ge4$ and $n\ge2k$,
		\[
		T(n,k)=\max\{2k-1,\ k+2+g_k(n-k-1)\}
		+\mathbf1_{\{k\ge10,\ n=3k+k/2+1\}} .
		\]
		Here $g_k=g$ from \eqref{E:eq:orderpack} at $k\ge8$, and
		$g_4(N)=\lfloor N/3\rfloor$. For $k=6$, $g_6(N)$ is the largest
		second coordinate of a sum with first coordinate $N$, where each
		summand belongs to $\{(1,0),(5,2),(11,5),(8,3)\}$.
	\end{cor}
	\begin{proof}
		For $k=4$ the star bound and the triples in
		Section~\ref{E:degsmall} yield the local formula.
		For $k=6$ the four types of pieces and the upper bound in
		Section~\ref{E:small} agree for $N\ge5$. For $N<5$ no mark
		is possible by degree. In each case substitution proves
		the asserted identity.
		
		For $k\ge8$ compare \eqref{E:eq:orderpack} with
		\eqref{E:correction}. For $k=8$ and $(b,v)=(0,5)$ the exchange
		term $v-s$ equals one for $t\ge2$. For $t=1$ two pieces
		of type (4) supply eight marks on twenty vertices, again
		adding one. For $k\ge10$ the only difference occurs at
		$(t,b,v)=(1,0,s+1)$. Here $g_k(n-k-1)=m$, while the exceptional
		construction has $2k+1=(k+1)+m+1$ high vertices. Since the
		threshold exceeds $M$ in this case, the difference is one.
	\end{proof}
	
	The same local bounds determine two further thresholds.
	For $k\ge7$ and $n\ge4k$, the least number of vertices of
	degree at least $k$ forcing a path of length at least $k$
	between every two distinct vertices of a $2$-connected graph of
	order $n$ is $g_k(n-2)+3$.
	The same number forces every edge to lie on a cycle of length
	at least $k+1$, and is best possible for this property too.
	Indeed at most two high vertices can be the prescribed ends.
	With at least $g_k(n-2)+3$ high vertices, more than $g_k(n-2)$
	remain inside, so there is a path of length at least $k$.
	If the ends are adjacent, their edge closes this path to
	a cycle of length at least $k+1$.
	
	For sharpness retain $xy$ in a packing attaining $g_k(n-2)$
	from Section~\ref{pieces}. We show that both ends can be high.
	For odd $k=2s+1$, the construction starts with at least three
	ordinary pieces and replaces at most one. Two unchanged pieces
	supply $2s$ interior neighbours at each end. For even $k$,
	$n-2\ge2M$, so two full pieces fit and the optimal packing has
	at least $2m$ marks. Each piece of type (3) or (5) supplies
	$m$ interior neighbours at one end and one at the other.
	If at least two such pieces occur, orient two oppositely.
	If exactly one occurs, it accounts for at most $m+1$ marks.
	All remaining pieces supply each end with at least as many
	neighbours as they have marks. Thus each end has at least
	$(2m-m-1)+1=m$ interior neighbours. The same bound holds
	if neither type occurs. In both parities $xy$ supplies
	the last required neighbour, but no $x,y$-path has length
	at least $k$. Hence $xy$ lies on no cycle of length at
	least $k+1$.
	
	\subsection{The least shifts and their starting orders}
	At $k=3$ the threshold is constant. For $k=5$ the formula gives
	a shift of four with increment two from the first admissible order.
	No smaller positive shift works eventually, since the jumps
	occur exactly once in every four consecutive steps.
	\begin{cor}\label{O:cor:period}
		Let $k=2s+1\ge7$. The smallest $n_0\ge2k$ for which
		\[
		T(n+k-1,k)=T(n,k)+s \qquad(n\ge n_0)
		\]
		is $18$ for $k=7$ and $3k-1$ for $k\ge9$.
		The least eventual positive shift with constant increment is $k-1$.
	\end{cor}
	\begin{proof}
		For $t\ge2$ the second entry of \eqref{O:target} exceeds $M$,
		and increasing $t$ by one adds $s$. For $t=1$ the shift
		therefore works exactly when
		$3s+3+\mathbf1_{\{r\ge s+1\}}=4s+1$. This requires $s=3$
		and $r\ge4$, first at $n=18$. For $s\ge4$ the first order
		with $t=2$ is $3k-1$.
		
		If a shift $d$ eventually adds a constant $c$, iteration and
		$T(n,k)=n/2+O_k(1)$ imply $c=d/2$. Thus $d$ is a period of
		\[
		2(T(n,k)-1)-n=k+1-r+2\mathbf1_{\{r\ge s+1\}}.
		\]
		The maximum occurs only at $r=0$, so $d$ is a multiple of $k-1$.
	\end{proof}
	
	Let $k\ge10$ be even and let $r=bm+v$ as in Section~1.
	We first explain the eventual correction in terms of pieces.
	A short piece is a $2$-connected graph with adjacent terminals,
	a nonempty connected interior, maximum terminal length at most
	$k-1$ and circumference at most $M$. A full piece is the third
	construction of Section~\ref{pieces}. Consider multisets of
	short pieces other than full pieces, allowing the empty multiset.
	For the $i$th piece let $N_i,H_i$ count the interior vertices
	and the high vertices among them. Let $w_r$ be the minimum of
	$\sum_i(mN_i-MH_i)$ subject to $\sum_i N_i\equiv r\pmod M$
	and total weight at most $sm$. For
	$C_\infty=\max\{0,v-s,\mathbf1_{\{b=1,\ v\ge a\}}\}$,
	we claim that
	\begin{equation}\label{E:minweight}
		w_r=sb+mv-MC_\infty .
	\end{equation}
	In fact, for $\sum_i N_i=t'M+r$, Theorem~\ref{E:order:local}
	and \eqref{E:eq:orderpack} give
	\[
	\sum_i H_i\le\sum_i g(N_i)\le g(t'M+r)
	\le t'm+ba+C_\infty .
	\]
	Since $m^2-Ma=s$, multiplication by $M$ and subtraction
	from $m(t'M+r)$ yield the lower bound in \eqref{E:minweight}.
	
	For equality, choose a construction according to which term
	attains $C_\infty$. For zero take $b$ arms and $v$ singletons.
	If $b=1$, $v\ge a$ and the unit term attains the maximum,
	replace the arm and $a$ singletons by a piece of type (4).
	For $C_\infty=v-s>0$ take $b+1+2(m-v)$ arms. Their total
	order is $r+(m-v)M$ and their mark count is $(m-v)m+ba+v-s$.
	Thus all three choices attain the lower bound. For zero the
	weight is at most $sm$ since $b=0,v\le s$, or $b=1,v<a$,
	or $b=2,v=0$. For the unit term $v\le s+1$, so
	$s+mv-M\le sm$. In the last construction each arm has weight
	$s$ and $b+1+2(m-v)\le m$. Hence all choices are admissible.
	
	We next find the first order from which the recurrence holds.
	For $n_0=k^2-5k+6$ we claim that $C(t,b,v)=C_\infty$ for
	$n\ge n_0$. Indeed $n_0=k+1+(s-3)M+s+2$.
	Thus $t\ge s-3\ge2$, with $bm+v\ge s+2$ if $t=s-3$.
	For $v>s$, failure of $t+v\ge m$ then forces $t=s-3$,
	$b=1$ and $v=s+1$. In this case the unit term already equals
	$v-s$. For $v\le s$ both formulas agree directly.
	
	\begin{cor}\label{E:cutoff}
		For $k\ge6$ even, the least $n_*(k)\ge2k$ such that
		$T(n+M,k)=T(n,k)+m$ at every order $n\ge n_*(k)$ is
		\[
		n_*(6)=15,\qquad n_*(8)=22,\qquad
		n_*(k)=k^2-5k+6\quad (k\ge10).
		\]
		The least positive shift with an eventually constant increment
		is $M$. In particular the coefficient in $T(n,k)=\alpha_k n+O_k(1)$
		is $(k-1)/(2k-1)$ for these $k$.
		For $k=2$ the coefficient is zero. For $k=4$ the coefficient is
		$1/3$ and the least shift is three, with increment one from $n=8$.
	\end{cor}
	\begin{proof}
		For $k\ge10$ and $n\ge n_0$, the second entry of
		\eqref{E:target} exceeds $M$ and the correction depends only
		on the residue $bm+v$. Increasing $t$ by one therefore adds $m$.
		At $n=n_0-1$ the parameters are $t=s-3\ge2$, $b=0$ and
		$v=s+1$. Since $t+v=m-1$, we have $C(t,0,v)=0$ but
		$C(t+1,0,v)=1$. The second entry still exceeds $M$, so
		the increase is $m+1$. For $k=6,8$ the expression
		$k+2+tm+A_r$ first reaches $M$ at orders $15$ and $22$,
		respectively, and never falls below it afterwards. One step
		earlier the increases are four and six, respectively.
		Iteration yields the stated slopes. For any eventual shift
		$d$ with increment $c$, iteration also yields $c/d=m/M$.
		Since $\gcd(m,M)=1$, we have $M\mid d$. Part (i) of
		Theorem~\ref{main} proves the assertions for $k=2,4$.
	\end{proof}
	
	We now list all failures of the recurrence in Corollary~\ref{E:cutoff}. Let
	$D(n)=T(n+M,k)-T(n,k)-m$. For $k\ge10$ there are exactly
	$2k-8$ orders $n\ge2k$ with $D(n)\ne0$. They are
	\[
	\begin{array}{c|c}
		\text{order or parameters of }n & D(n)\\\hline
		2k\le n\le3k-3 & 2-s+\mathbf1_{\{n\ge2k+a\}}\\
		n=3k+s+1 & -1\\
		1\le t\le s-4,\quad b\in\{0,1\},\quad v=m-1-t &s-3-t\\
		n=k^2-5k+5 & 1
	\end{array}
	\]
	For $t=0$ use $v=n-2k$ up to $n=3k-2$. At the last
	of these orders the correction after the shift is $s-2$,
	and at $n=3k-1$ the linear expression is already active
	with $b=2$. This gives the first row and $D(n)=0$ at
	the two following orders. For $t\ge1$ the term at
	$t=1,b=0,v=s+1$ drops out at the next shift. In all other
	cases a change requires $t+v=m-1$ and $v>s$. At $v\ge s+2$
	the correction increases from one to $v-s$. At $v=s+1$
	it increases by one only when $b=0$. The four rows therefore
	contain $(k-2)+1+2(s-4)+1=2k-8$ orders. For $k=6,8$ the
	exceptional orders are exactly $2k\le n<n_*(k)$ by the rows
	in Section~1.
	
	By Theorem~\ref{main}, $S(h,k)$ in \eqref{E:inv} is the least
	order $n\ge2k$ of a $2$-connected graph with at least $h$ high
	vertices and circumference at most $M$. For $h<M$ the first
	construction in Section~1 already attains order $2k$.
	For even $k\ge6$ and $h\ge M$ we can also find all failures of
	$S(h+m,k)=S(h,k)+M$. By \eqref{E:inv},
	$S(h+m,k)-S(h,k)-M=R(Q+1,u)-R(Q,u)$.
	For $k=6,8$ this difference is always zero. For
	$k=2s\ge10$ and $u=1$, the indicator in \eqref{E:inv} changes
	by $+1$ at $Q=1$ and by $-1$ at $Q=s-3$. For $u=ba+c$ with
	$b\in\{0,1\}$ and $2\le c\le a$, the term $-\min\{Q,a-c\}$
	decreases by one precisely when $1\le Q<a-c$, since $Q=0$
	allows only $u=2a$. In every other case the difference is zero.
	Thus there are $2+2\sum_{c=2}^{a-2}(a-c-1)=(s-4)(s-3)+2$
	failures, the last at $h=k+2+(s-3)m=(k^2-5k+10)/2$.
	
	\subsection{Sharp linear bounds}
	For $k\ge4$ let $U(n,k)$ be the right side of \eqref{known}.
	For odd $k=2s+1\ge7$ the second entry is
	$k+2+ts+\lfloor r/2\rfloor$. For $t\ge2$ its excess over
	\eqref{O:target} is $\lfloor r/2\rfloor-\mathbf1_{\{r\ge s+1\}}$,
	which vanishes precisely at $r=0,1$. For $t=1$, the threshold
	is $M$, so equality holds exactly when $n\le3k-4$. For $k=5$,
	substitution of $n=6+4t+r$ with $0\le r<4$ yields
	$U(n,5)-T(n,5)=\lfloor r/2\rfloor$.
	For even $k=2s\ge6$ we have
	\[
	U(n,k)=T(n,k)\quad\Longleftrightarrow\quad
	2k\le n\le 3k-4\quad\text{or}\quad n=3k .
	\]
	Indeed at $2k\le n\le3k-1$ our threshold is $M$ except
	for the last order, where it is $2k$. For $n\ge3k$, both
	linear expressions exceed $M$, and subtraction gives
	\[
	U(n,k)-T(n,k)=\left\lfloor\frac{t+b+v}{2}\right\rfloor-C(t,b,v).
	\]
	If $C=0$ this vanishes only at $(t,b,v)=(1,0,0)$.
	A positive exchange correction $v-s$ leaves a gap of
	$\lfloor(t+b+2s-v)/2\rfloor\ge1$ since $v\le2s-2$.
	For each remaining unit correction $t+b+v\ge4$, again
	leaving a positive gap. For $k=4$ the two bounds agree only at
	$n=8$ by direct substitution.
	
	We next determine the best additive constants at the exact
	slope. For even $k\ge6$ let
	\[
	A_k=k^2+3k-1,\qquad
	W_k=\begin{cases}
		sm & k=6,8,\\
		(s+1)m & k=10,\\
		s+(m-2)m-M & k\ge12 .
	\end{cases}
	\]
	For every such $k$ we have sharp bounds
	\[
	A_k-W_k\le M T(n,k)-mn\le 2k^2-2k+1\qquad(n\ge2k).
	\]
	For $n\ge3k$ the sharp upper bound improves to $A_k$.
	The upper bound on the full domain is attained at $n=2k$.
	On the restricted domain it is attained whenever $b=v=0$.
	The lower bound is attained at $n=3k+s$ for $k=6,8$, at
	$n=55$ for $k=10$, and at $n=5k-4$ for $k\ge12$.
	
	To verify the bounds, on $2k\le n\le3k-2$ the quantity
	$MT-mn$ decreases from $2k^2-2k+1$ to $k^2+k-1$.
	At $n=3k-1$ it is $k^2+2k-1$. Since $W_k\ge sm>2k$ and
	$2k^2-2k+1>A_k$, it suffices to check $n\ge3k$. Here
	\[
	MT-mn=A_k-W',\qquad W'=sb+mv-MC,\qquad
	C_*=\max\{0,v-s,\mathbf1_{\{b=1,\ v\ge a+\varepsilon\}}\}.
	\]
	When $C=C_*$ we have $0\le W'\le sm$. Indeed for $C=0$ use
	$b=0,v\le s$, or $b=1,v<a+\varepsilon$, or $b=2,v=0$.
	For $C=v-s>0$ we have $W'=s(b+1+2(m-v))\le sm$.
	For the remaining unit term $b=1$ and $a+\varepsilon\le v\le s+1$,
	so $0\le s+mv-M\le sm$. For $k=6,8$ these cases cover
	every $t\ge1$.
	
	Otherwise $t\ge1$, $s\ge5$, $s+1\le v\le m-2$, and $b\le1$.
	For $C=0$ we must have $b=0$, $v=s+1$, so $W'=(s+1)m$.
	For $C=1$ we have
	$0<W'\le s+(m-2)m-M$, with equality at $t=b=1,v=m-2$.
	The latter upper bound exceeds $(s+1)m$ precisely for $s\ge6$,
	since the difference is $(s-6)m+s-1$. At $s=5$ the choice
	$t=2,b=0,v=s+1$ gives the larger value, completing the proof.
	For $k=4$ one has $11\le3T(n,4)-n\le13$, with both ends attained.
	
	Finally we determine the largest increase in one step.
	For every fixed even $k\ge4$,
	\[
	\max_{n\ge2k}\big(T(n+1,k)-T(n,k)\big)=\max\{1,s-3\},\qquad s=k/2 .
	\]
	For $k\ge10$ the maximizing orders are precisely
	$4k-3$ and $5k-4$, together with $55$ at $k=10$.
	For $k=4,6,8$ this follows from the small formulas.
	Let $s\ge5$. The increases through order $3k$ are at most
	one. When $v=m-1$ and $t\ge1$, $C=s-2$, so the change to
	the next value of $b$ adds $a-(s-2)=1$. From $b=2$ to the
	next value of $t$ the increase is $m-2a=1$.
	
	Within fixed $t,b$, an increase greater than one requires
	the exchange term to become available at $v'=v+1=m-t$.
	Its new value is $s-1-t$. For $t\ge3$ this is at most $s-4$.
	For $t=1$ the old correction at $v=m-2$ is one for either
	$b=0$ or $1$. Thus the increase is $s-3$ at $4k-3$ and
	$5k-4$. For $t=2$ the new value is $s-3$, but the old
	correction at $v=m-3$ is positive unless $s=5$ and $b=0$.
	This last choice yields $n=55$.
	\section*{Declarations}
	
	\noindent \textbf{Conflict~of~interest}:
	The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.
	
	\noindent \textbf{Data~availability}:
	Data sharing is not applicable to this paper as no datasets were generated or analyzed during the current study.

	\noindent \textbf{AI~usage}:
	The authors used ChatGPT (OpenAI) to assist with language editing and the refinement of the presentation of the manuscript. The authors carefully reviewed and revised all AI-assisted text and take full responsibility for the content of the manuscript.
	
\end{document}